\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Expanding circles and periodic families in rational billiards},pdfauthor={Xin Zhang}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{convention}[theorem]{Convention}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\SL}{\mathrm{SL}_2(\R)}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\sys}{\operatorname{sys}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\spn}{\operatorname{span}}

\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\hol}{\operatorname{hol}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Va}{V_{\mathrm a}}
\newcommand{\Aa}{A_{\mathrm a}}
\newcommand{\Ta}{T_{\mathrm a}}
\newcommand{\Na}{N_{\mathrm a}}
\newcommand{\Eh}{\widehat{E}}
\newcommand{\Dt}{\widetilde{D}}
\newcommand{\rb}{r_{\mathrm b}}
\newcommand{\eps}{\epsilon}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Kall}{K_{\mathrm{all}}}
\newcommand{\bw}{{\textstyle\bigwedge}}
\newcommand{\ccyl}{c_{\mathrm{cyl}}}
\newcommand{\step}[1]{\smallskip\noindent\emph{#1}}

\title{\bfseries Expanding circles and periodic families\\ in rational billiards}
\author{Xin Zhang}
\date{}

\begin{document}
\maketitle
% ---------- abstract ----------
\begin{abstract}
Let $Q$ be a rational polygon and let $N_Q(R)$ be the number of maximal
families of parallel periodic billiard trajectories in $Q$ of primitive length
at most~$R$. We prove that $N_Q(R)\sim C_QR^2$ as $R\to\infty$, and that
$C_Q=\pi c/\bigl(|G_Q|^2\operatorname{area}(Q)\bigr)$, where $G_Q$ is the
reflection group of $Q$ and $c$ is the cylinder Siegel--Veech constant of the
$\SL$-orbit closure of the unfolding of $Q$ with all vertex images marked. This
is deduced from a counting theorem for individual translation surfaces: on
every translation surface with finitely many marked points, the number of
cylinders of circumference at most $L$ is asymptotic to $\pi cL^2$, where $c$
is the cylinder Siegel--Veech constant of the orbit closure of the surface.
Both statements rest on an equidistribution theorem on moduli space: for every
translation surface $X_0$ of genus at least two, the images of the circle
$\{r_\theta X_0\}$ under the Teichm\"uller geodesic flow become
equidistributed, along all times, with respect to the affine measure on the
$\SL$-orbit closure of~$X_0$. The main step is a rigidity theorem for
horocycle-invariant probability measures whose backward geodesic translates
have uniformly bounded height moments. Its proof compares two conditional
measures on horizontal leaves, and uses the simplicity of the Lyapunov spectrum
of the Kontsevich--Zorich cocycle on the absolute part of the tangent bundle of
an arbitrary affine invariant manifold, for which we give a proof that uses no
symbolic coding. Independently
of the rigidity theorem, we show that these asymptotics admit no rate in
general: there is an L-shaped polygon with no power saving, and for every
prescribed rate tending to zero there are an L-shaped polygon and translation
surfaces of every genus at least two whose counts do not converge at that
rate.
\end{abstract}

{\small\noindent{\textit {Declaration on the use of AI}.} The author used
Astra~6.3 for deep mathematical reasoning and Fable~5.2 to assist with
proof checking and exposition.\par}

% Subject classification: unnumbered footnote on the first page.
\begingroup
\renewcommand{\thefootnote}{}%
\NoHyper
\endNoHyper
\endgroup

\setcounter{tocdepth}{1}
\tableofcontents

% ---------- sec01 ----------
\section{Introduction}\label{sec:intro}

\subsection{Periodic trajectories in rational polygons}\label{ss:billiards}

A billiard trajectory in a polygon $Q\subset\R^2$ is the path of a point
moving in the interior of $Q$ along straight lines at unit speed and reflecting
off the sides according to the law of equal angles; a trajectory that reaches a
vertex stops there. The polygon is \emph{rational} if the group $G_Q$ generated
by the linear parts of the reflections in its sides is finite. For a simply
connected polygon this means that every angle is a rational multiple of~$\pi$.

A periodic trajectory in a rational polygon is never isolated. Outside finitely
many exceptional directions, it belongs to a maximal open band of parallel
periodic trajectories of the same primitive length, bounded by trajectories
through vertices. We call such a band a \emph{periodic family}, and we write
\[
  N_Q(R)=\#\bigl\{\text{periodic families in $Q$ of primitive length at most $R$}\bigr\},
\]
where families are counted up to time shift and reversal of direction. (The
conventions for singular trajectories, non-simply-connected tables and
exceptional directions are fixed in Section~\ref{sec:billiards}.) The basic question about
this function is whether $N_Q(R)/R^2$ converges as $R\to\infty$.

The classical unfolding construction of Fox and Kershner~\cite{FK36} and of
Zemlyakov and Katok~\cite{ZK75} glues $|G_Q|$ reflected copies of $Q$ into a
closed translation surface, the \emph{unfolding} of~$Q$, on which billiard
trajectories become straight lines and periodic families become
\emph{cylinders} of parallel closed geodesics; see~\cite{MT02}. This places the problem in the setting of
translation surfaces and of the action of $\SL$ on their moduli spaces, where
the following is known.

\begin{itemize}[leftmargin=2em]
\item \emph{Quadratic bounds.} Masur proved that every translation surface has
a cylinder~\cite{Ma86} and that the number of cylinders of length at most~$R$
lies between two positive multiples of $R^2$ for large $R$~\cite{Ma88,Ma90}.
Hence $c_1R^2\le N_Q(R)\le c_2R^2$ for every rational polygon.

\item \emph{Lattice surfaces.} Veech~\cite{Ve89} obtained an exact
asymptotic $N(R)\sim cR^2$ for surfaces whose $\SL$-orbit is closed; this covers
for instance billiards in regular polygons.

\item \emph{Almost every surface.} Building on Veech~\cite{Ve98}, Eskin and
Masur~\cite{EMa01} proved that almost every surface in each connected component
of a stratum, with respect to the Masur--Veech measure, satisfies
$N(R)\sim\pi c\,R^2$, where $c$ is the cylinder Siegel--Veech constant of the
component. These constants were computed by Eskin, Masur and
Zorich~\cite{EMZ03}. Nevo, R\"uhr and Weiss~\cite{NRW20}
later obtained a power-saving error term for almost every surface. Since
unfoldings of polygons form a null set in their strata, these results give no
information on any particular billiard table.

\item \emph{Special families.} Exact asymptotics for individual surfaces were
obtained in a few families in which the horocycle-invariant measures can be
classified, often through Ratner's theorems: branched covers of lattice
surfaces~\cite{EMS03,EMM06}, eigenform loci in genus
two~\cite{CW10,Ba10,BSW22}, and, through a weak form of the classification,
invariant subvarieties of rank one and Rel-dimension one~\cite{CWY26}.

\item \emph{All surfaces, on average.} The measure classification of Eskin and
Mirzakhani~\cite{EM18} and the orbit-closure and equidistribution theorems of
Eskin, Mirzakhani and Mohammadi~\cite{EMM15} yield, for every rational polygon,
the \emph{weak asymptotic formula}~\cite[Theorem~2.12]{EMM15}
\begin{equation}\label{eq:weak}
  \lim_{T\to\infty}\frac1T\int_0^T N_Q(e^t)\,e^{-2t}\,dt = C_Q .
\end{equation}
\end{itemize}

It was conjectured in~\cite[Section~1]{EM18} (see
also~\cite[Section~2.6]{EMM15}) that the logarithmic average
in~\eqref{eq:weak} is unnecessary. The authors observe there that this would
follow from a classification of the measures invariant under the horocycle
flow, which at the time was available only in the special families listed
above. The purpose of this paper is to remove the average by a different route,
which requires rigidity only for the horocycle-invariant measures that actually
arise in the counting problem.

\subsection{Statement of results}\label{ss:results}

Throughout, $r_\theta\in\mathrm{SO}(2)$ denotes the counterclockwise rotation
by~$\theta$, and
\[
  a_t=\begin{pmatrix}e^t&0\\0&e^{-t}\end{pmatrix},\qquad
  u_s=\begin{pmatrix}1&s\\0&1\end{pmatrix},\qquad U=\{u_s:s\in\R\},
\]
are the Teichm\"uller geodesic flow and the horocycle flow in $\SL$. Let $X_0$
be a translation surface of area one and genus at least two, and let $\kappa$
be the list of the orders of its zeros. We regard $X_0$ as a point of the
unit-area locus $\cH_1(\kappa)$ of its stratum $\cH(\kappa)$ of abelian
differentials, in which all zeros are recorded and no further points are
marked.
By~\cite[Theorem~2.1]{EMM15} the closure $\cM=\overline{\SL\cdot X_0}$ is an affine
invariant manifold, and it carries a unique ergodic $\SL$-invariant affine
probability measure $\mu$ of full support. (We always regard $\cM$ as the source
of its proper immersion into the stratum; see Section~\ref{ss:notation}.)

\begin{theorem}[Individual circle limit]\label{thm:circle}
For every $X_0$ as above and every bounded continuous function $\varphi$ on
$\cM$,
\[
  \lim_{t\to\infty}\;\frac1{2\pi}\int_0^{2\pi}\varphi(a_tr_\theta X_0)\,d\theta
  \;=\;\int_{\cM}\varphi\,d\mu .
\]
\end{theorem}

Two weaker forms of this statement were known. The Ces\`aro averages over $t$
of the left-hand side converge~\cite[Theorem~2.6]{EMM15}, and the left-hand
side itself converges when $t$ tends to infinity outside an exceptional set of
times of zero upper density~\cite[Corollary~1.3]{Fo21}. The point of
Theorem~\ref{thm:circle} is that the limit exists along all times. The same
holds for arcs.

\begin{corollary}[Arcs]\label{cor:arcs}
Let $X_0$ be as in Theorem~\ref{thm:circle}. Let $\lambda$ be a probability
measure, absolutely continuous with respect to Lebesgue measure, on a circle
arc $\{r_\theta X_0:\theta\in I\}$ or on a bounded horocycle arc
$\{u_sX_0:s\in I\}$. Then $(a_t)_*\lambda\to\mu$ in the weak-$*$ topology as
$t\to\infty$.
\end{corollary}

\subsubsection*{Cylinders on translation surfaces}
The counting results are stated for surfaces with marked points, which are
needed for billiards. By a \emph{marked translation surface} we mean a compact
connected translation surface $X$ of area one together with a nonempty finite
set $\Sigma$ of marked points containing all the zeros of~$X$; the remaining
marked points are regular points of the flat metric. Thus a surface of genus at
least two may be marked at its zeros only, like $X_0$ above, while a torus has
at least one marked point. A \emph{cylinder} of $X$ is a maximal open band of
parallel closed geodesics that avoid~$\Sigma$, and we put
\[
  N_X(L)=\#\bigl\{\text{cylinders of $X$ of circumference at most $L$}\bigr\}.
\]
Each cylinder is counted once, without orientation and whatever its width, and
distinct cylinders in the same direction are counted separately.

The marked surfaces whose marked points have prescribed orders, a regular
marked point having order zero, form a stratum, on which $\SL$ acts. To each
marked surface $X$ we attach an ergodic $\SL$-invariant probability measure
$\mu_X$ whose support is the closure of the orbit $\SL\cdot X$ in this stratum.
\begin{itemize}[leftmargin=2em]
\item If every marked point of $X$ is a zero and $X$ has genus at least two,
then $\mu_X$ is the affine measure on the orbit closure of $X$ considered
above.
\item If $X$ is a torus with one marked point, then $\mu_X$ is the invariant
probability measure on the space $\SL/\mathrm{SL}_2(\Z)$ of such tori.
\item If $X$ has at least two marked points, then $\mu_X$ is the image of the
affine measure on the orbit closure of a cyclic triple cover of $X$ branched
over~$\Sigma$ (Definition~\ref{def:muX}). It does not depend on the cover, it
is affine in period coordinates, and it is the limit of the circle averages
of~$X$ (Proposition~\ref{prop:muX}).
\end{itemize}
Every marked surface falls under one of these cases, and the first and the
third agree when both apply. The \emph{cylinder Siegel--Veech constant}
$\ccyl(\mu_X)\in[0,\infty]$ of $\mu_X$ is defined by
\[
  \pi\,\ccyl(\mu_X)=\int N_Y(1)\,d\mu_X(Y),
\]
so that $\pi\,\ccyl(\mu_X)$ is the mean number of cylinders of circumference
at most one on the surfaces of the orbit closure.

\begin{theorem}[Cylinders on individual translation surfaces]\label{thm:cylinders}
Let $X$ be a marked translation surface. Then $0<\ccyl(\mu_X)<\infty$ and
\[
  N_X(L)\sim\pi\,\ccyl(\mu_X)\,L^2\qquad(L\to\infty).
\]
Moreover, the mean of the counting function is exactly quadratic:
\begin{equation}\label{eq:SVcyl}
  \int N_Y(L)\,d\mu_X(Y)=\pi\,\ccyl(\mu_X)\,L^2\qquad\text{for all }L>0 .
\end{equation}
\end{theorem}

In other words, the number of cylinders on each individual surface is
asymptotic to its mean over the orbit closure of that surface. The
identity~\eqref{eq:SVcyl} is the Siegel--Veech formula~\cite{Ve98}
for~$\mu_X$. For almost every surface of a connected component of a stratum,
$\mu_X$ is the Masur--Veech measure of the component, $\ccyl(\mu_X)$ is the
Siegel--Veech constant computed in~\cite{EMZ03}, and the asymptotic is the
theorem of Eskin and Masur~\cite{EMa01}; our normalization is the one used
there. Theorem~\ref{thm:cylinders} is deduced from Theorem~\ref{thm:circle} in
Sections~\ref{sec:vertices} and~\ref{sec:billiards}. Regular marked points are
removed by passing to a cyclic cover branched over them, and the counting
argument of~\cite{EMa01} is carried out on the cover.

\subsubsection*{Rational billiards and the constant}
Let $Q$ be a rational polygon. Its unfolding has area $A=|G_Q|\,\area(Q)$. We
divide its lengths by $\sqrt A$ and mark the images of all the vertices
of~$Q$, including those that are regular points of the flat metric, because a
billiard trajectory stops when it reaches a vertex. The result is a marked
translation surface, which we denote by~$X_Q$.

\begin{theorem}[Periodic families in rational billiards]\label{thm:billiards}
For every rational polygon $Q$,
\[
  N_Q(R)\sim C_QR^2\quad(R\to\infty),\qquad\text{where}\qquad
  C_Q=\frac{\pi\,\ccyl(\mu_{X_Q})}{|G_Q|^{2}\,\area(Q)} .
\]
In particular $0<C_Q<\infty$.
\end{theorem}

Theorem~\ref{thm:billiards} follows from Theorem~\ref{thm:cylinders} and the
unfolding identity
\begin{equation}\label{eq:unfolding-intro}
  N_Q(R)=\frac1{|G_Q|}\,N_{X_Q}\bigl(R/\sqrt A\bigr)+O_Q(1)
\end{equation}
of Proposition~\ref{prop:unfolding}. Outside finitely many directions, each
periodic family lifts to exactly $|G_Q|$ cylinders of the unfolding. This
accounts for one factor $|G_Q|$ in the denominator of~$C_Q$. The other factor
and the area of~$Q$ come from the normalization of lengths, since
$A=|G_Q|\,\area(Q)$.

\begin{remark}\label{rem:constant}
(1) In Theorem~\ref{thm:billiards}, $Q$ may be any bounded connected open
polygonal domain with finitely many straight edges whose reflections generate a
finite group; the boundary is taken in the intrinsic metric completion, so that
the two banks of a slit are distinct sides. This includes all simple polygons
whose angles are rational multiples of~$\pi$.

(2) A function that converges has the same limit as its logarithmic averages,
so $C_Q$ is also the constant of the weak asymptotic formula~\eqref{eq:weak}.
In~\cite[Section~2.6]{EMM15} that constant is described as the Siegel--Veech
constant of the orbit closure of the unfolding of~$Q$.
Theorem~\ref{thm:billiards} makes the normalization explicit. The measure is
that of the \emph{marked} unfolding: the vertex images that are regular points
cannot be forgotten, since they cut cylinders and change the constant, as the
next two examples show.

(3) For an $a\times b$ rectangle, $|G_Q|=4$ and $X_Q$ is a torus with four
marked points. Here $\ccyl(\mu_{X_Q})=6/\pi^2$, which is twice the constant
$1/(2\zeta(2))=3/\pi^2$ of a torus with one marked point, and
$C_Q=3/(8\pi ab)$; see Lemma~\ref{lem:torus} and Example~\ref{ex:rectangle}.

(4) For the L-shaped tables $Q(a,b)$ considered below, $|G_Q|=4$ and the marked
points of $X_Q$ are a double zero and five regular points, which cut every
cylinder of the underlying surface of genus two into two
(Lemma~\ref{lem:diagonals}). For the table of Theorem~\ref{thm:nopower} the
constant is $C_Q=5/(4\pi)$, that is, $\ccyl(\mu_{X_Q})=20/\pi^2$. This is twice
the cylinder Siegel--Veech constant $10/\pi^2$ of the stratum
$\cH(2)$~\cite[Example~14.7]{EMZ03}.
\end{remark}

\subsubsection*{The rate of convergence}
Theorems~\ref{thm:cylinders} and~\ref{thm:billiards} are qualitative, and this
cannot be improved in general, even for a polygon with six sides. For
$0<a,b<1$ let $Q(a,b)$ be the interior of the L-shaped region
\[
  \bigl([0,1]\times[0,b]\bigr)\cup\bigl([0,a]\times[b,1]\bigr),
\]
rescaled to have area one (Figure~\ref{fig:L}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=3.6]
  \def\a{0.375}\def\b{0.3125}
  \filldraw[fill=blue!6,draw=blue!40!black,thick]
     (0,0)--(1,0)--(1,\b)--(\a,\b)--(\a,1)--(0,1)--cycle;
  \fill[red!70!black] (\a,\b) circle (0.012);
  \node[right] at (\a+0.01,\b+0.05) {\small $(a,b)$};
  \node[below] at (0.5,0) {\small $1$};
  \node[left]  at (0,0.5) {\small $1$};
  \node[above] at (\a/2,1) {\small $a$};
  \node[right] at (1,\b/2) {\small $b$};
\end{tikzpicture}
\caption{The table $Q(a,b)$ before normalization of the area, drawn for
$(a,b)=(3/8,\,5/16)$.}\label{fig:L}
\end{figure}

\begin{theorem}[No power saving]\label{thm:nopower}
There are Liouville numbers $a,b$ with $0<a-\tfrac38<2^{-44}$ and
$0<b-\tfrac5{16}<2^{-44}$ such that $Q=Q(a,b)$ has the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item If $N_Q(R)/R^2$ converges, then its limit is $5/(4\pi)$.
\item For infinitely many positive integers $m$,
\[
  N_Q(2^m)>\Bigl(\frac5{4\pi}+\frac1m\Bigr)4^m .
\]
\end{enumerate}
In particular there are no constants $C$ and $\delta>0$ with
$N_Q(R)=CR^2+O(R^{2-\delta})$.
\end{theorem}

Combined with Theorem~\ref{thm:billiards}, this gives a table with
$N_Q(R)\sim\frac5{4\pi}R^2$ for which
$N_Q(R)-\frac5{4\pi}R^2>R^2/\log_2R$ along an unbounded set of~$R$; this
contrasts with the power saving available for almost every surface~\cite{NRW20}.
The proof of Theorem~\ref{thm:nopower} (Section~\ref{sec:Lshape}) does not use Theorem~\ref{thm:circle}:
part~(i) follows from the weak asymptotics of Athreya, Eskin and
Zorich for right-angled billiards~\cite[Theorem~1.7]{AEZ16}, and part~(ii) is
an explicit construction. The mechanism is geometric. The count $N_Q$ gives
every family weight one, however thin. A small change of the side lengths of a
square-tiled table opens thin cylinders near pairs of saddle connections, and
the arithmetic problem is to show that, for suitable tables, these new families
outweigh the deficit of the old ones.

The rate $1/\log_2R$ in this example plays no special role. No rate of
convergence holds for all tables, or for all translation surfaces of a given
genus, even if the implied constant is allowed to depend on the table or on
the surface.

\begin{theorem}[No prescribed rate]\label{thm:rates}
Let $\rho\colon[1,\infty)\to(0,1]$ be a function with $\rho(R)\to0$ as
$R\to\infty$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item There is an L-shaped table $Q=Q(a,b)$ such that, for every $c\in\R$,
\[
  \limsup_{R\to\infty}\frac{|N_Q(R)/R^2-c|}{\rho(R)}=\infty .
\]
\item For every $g\ge2$ there is a translation surface $Y$ of area one and
genus~$g$, with $g-1$ double zeros and no other marked points, such that, for
every $c\in\R$,
\[
  \limsup_{L\to\infty}\frac{|N_Y(L)/L^2-c|}{\rho(L)}=\infty .
\]
\end{enumerate}
\end{theorem}

The table and the surfaces depend on~$\rho$. Part~(i) is obtained by running
the construction of Theorem~\ref{thm:nopower} with the excess $1/m$ replaced by
a quantity adapted to~$\rho$. The surfaces in part~(ii) are unbranched covers
of the unfolding of that table: an average over the cyclic covers of a given
prime degree shows that, if the counts on all these covers converged at a
given rate, then so would the count on the base
(Lemma~\ref{lem:cycliccover}). Like Theorem~\ref{thm:nopower},
Theorem~\ref{thm:rates} does not use Theorem~\ref{thm:circle}. Together with
Theorems~\ref{thm:cylinders} and~\ref{thm:billiards}, it shows that the
convergence in those theorems can be arbitrarily slow.

\subsubsection*{Rigidity for horocycle-invariant measures}
Theorem~\ref{thm:circle} is derived from a statement about $U$-invariant
measures. For an affine invariant manifold $\cN$ of the ambient stratum, or
$\cN=\emptyset$, let $f_\cN\colon\cH_1(\kappa)\to[1,\infty]$ be the height function
of~\cite[Proposition~2.13]{EMM15}, regularized as in Lemma~\ref{lem:heights}: it is proper
on the complement of $\cN$, infinite exactly on $\cN$, and contracted by circle
averages. Let $\cA_\cM$ consist of $\emptyset$ together with the (countably
many) affine invariant manifolds of the stratum that do not contain the image
of~$\cM$, and let $\sys(X)$ denote the length of the shortest saddle connection
of~$X$.

\begin{theorem}[Backward moment criterion]\label{thm:R}
Let $\nu$ be a $U$-invariant Borel probability measure on $\cM$, and put
$\nu_j=(a_{-j})_*\nu$ for integers $j\ge0$. Suppose that
\[
  \sup_{j\ge0}\int\sys^{-3/2}\,d\nu_j<\infty
  \qquad\text{and}\qquad
  \sup_{j\ge0}\int f_\cN\,d\nu_j<\infty\quad\text{for every }\cN\in\cA_\cM .
\]
Then $\nu=\mu$.
\end{theorem}

We stress that Theorem~\ref{thm:R} does not classify the $U$-invariant measures on $\cM$.
Chaika, Smillie and Weiss~\cite{CSW26} showed that the horocycle flow on strata
exhibits phenomena with no analogue in homogeneous dynamics, including orbits
that are not generic for any measure and an orbit closure of non-integer
Hausdorff dimension; in particular, horocycle orbit closures need not be affine
manifolds. The hypotheses of Theorem~\ref{thm:R}
single out a property that every limit of expanding circles has, because the
backward translate of such a limit is again such a limit, and that suffices
for the applications above.

Since $\nu$ is not assumed invariant under $a_t$, the multiplicative ergodic
theorem is not available for~$\nu$. A substitute is developed in Sections~\ref{sec:uniform}
and~\ref{sec:flags}, and it relies on the following result about the affine measure.
Let $\Va$ be the absolute part of the tangent
bundle of $\cM$, that is, the image of $T\cM$ in absolute cohomology; it is a
symplectic bundle of rank $2n+2$, where $n+1$ is the rank of~$\cM$.

\begin{theorem}[Simplicity]\label{thm:simple}
For every affine invariant manifold $\cM$ as above, the Lyapunov spectrum of the
Kontsevich--Zorich cocycle on $\Va$ with respect to $a_t$ and $\mu$ is simple:
\[
  1>\lambda_1>\lambda_2>\dots>\lambda_n>0>-\lambda_n>\dots>-\lambda_1>-1 .
\]
\end{theorem}

When $\cM$ is a connected component of a stratum, $\Va$ is the whole Hodge
bundle and Theorem~\ref{thm:simple} is the theorem of Avila and
Viana~\cite{AV07}. When $\cM$ is the locus of orientation double covers of a
component of a stratum of quadratic differentials, it is contained
in~\cite[Theorem~12.1]{BDGGS21}. For arbitrary $\cM$ it is due to
Hamenst\"adt~\cite[Corollary~2]{Ha25}, who derives it from the Zariski density
of the monodromy by means of a symbolic coding of the Teichm\"uller flow and
the criterion of Avila and Viana. The proof given in
Section~\ref{sec:simplicity} is of a different nature and is closer to the
boundary theory of Bader and Furman~\cite{BF25}, who announce an application of
their framework to Kontsevich--Zorich cocycles in a sequel. It
combines the computation of the algebraic hull of the cocycle by Eskin, Filip
and Wright~\cite{EFW18}, Filip's theorem that $\Va$ carries no zero
exponents~\cite{Fi17}, and an invariance principle for equivariant families of
measures on projective bundles (Lemma~\ref{lem:invariance}), which is proved by an entropy
argument.

\subsection{Relation to other work}\label{ss:related}

\emph{The conjecture of Eskin, Mirzakhani and Mohammadi.}
Theorem~\ref{thm:billiards} establishes the asymptotic conjectured
in~\cite{EM18,EMM15}, with the counting conventions of
Section~\ref{sec:billiards} and with the constant of the weak asymptotic
formula (Remark~\ref{rem:constant}). Theorem~\ref{thm:cylinders} is the
corresponding statement for translation surfaces.

\emph{Forni's conjecture.} Forni~\cite{Fo21} proved that the push-forwards
under $a_t$ of horocycle arcs and of circle arcs converge to the affine measure
outside an exceptional set of times of zero upper density, and conjectured that
no times need to be excluded~\cite[Conjecture~1.4]{Fo21}.
Theorem~\ref{thm:circle} and Corollary~\ref{cor:arcs} confirm this for circle arcs and for
bounded horocycle arcs. They do not address push-forwards of general
$U$-invariant ergodic measures.

\emph{Eigenform loci and rank-one loci.} For the eigenform loci in $\cH(1,1)$,
Bainbridge, Smillie and Weiss~\cite{BSW22} classified the horocycle-invariant
measures and orbit closures, completing~\cite{CW10}, and proved related
equidistribution results with applications to counting. For invariant
subvarieties of rank one and Rel-dimension one, and for the loci obtained from
them by adding marked points, Chaika, Weiss and Ygouf~\cite{CWY26} classified
the horocycle-invariant ergodic measures that give no mass to the surfaces with
horizontal saddle connections. They deduced that the circle averages of every
surface in such a locus converge to the affine measure of its orbit closure,
and that its saddle connections satisfy an exact quadratic asymptotic.

\emph{The work of Solan.} In lectures since January 2026 and in the
report~\cite{So26}, Solan has announced the equidistribution of expanding
circles for every translation surface, a classification of the
horocycle-invariant ergodic probability measures on strata, and the resulting
quadratic asymptotics for rational billiards. To the best of my knowledge, a complete written proof was not publicly available at the time this manuscript was posted. The argument
outlined in his report follows Ratner's drift method in a conditional form and
uses a ratio ergodic theorem. The proof given here is independent of that
classification and differs from it in scope. We establish rigidity
only for measures with bounded backward moments, and the mechanism is a
comparison between the \emph{number} of return matrices that a singular measure
would have to realize and the \emph{mass} that it can assign to each of them.

\subsection{Outline of the proof}\label{ss:outline}

\subsubsection*{From circles to Theorem \ref{thm:R} (Section \ref{sec:reduction})}
Let $\nu$ be a weak-$*$ limit of the circle measures
$\sigma_t=(a_t)_*\bigl(\tfrac1{2\pi}\int\delta_{r_\theta X_0}\,d\theta\bigr)$ along a sequence $t_i\to\infty$. Three
observations place $\nu$ in the scope of Theorem~\ref{thm:R}. First, the identity
$a_tr_{-se^{-2t}}a_{-t}\to u_s$ shows that $\nu$ is $U$-invariant. Second, the
circle estimates of~\cite[Theorem~2.3]{NRW20} and~\cite[Proposition~2.13]{EMM15}
bound $\int\sys^{-3/2}d\sigma_t$ and $\int f_\cN\,d\sigma_t$ uniformly in large
$t$; here one uses that $X_0\notin\cN$ for $\cN\in\cA_\cM$, because the orbit of
$X_0$ is dense in~$\cM$. Third, for each fixed $j$ the measure $(a_{-j})_*\nu$
is the limit of $\sigma_{t_i-j}$, hence is again a circle limit of the
\emph{same} surface and satisfies the \emph{same} bounds. Thus $\nu$ has bounded
backward moments, and Theorem~\ref{thm:R} gives $\nu=\mu$.

\subsubsection*{Exponents without diagonal invariance (Sections \ref{sec:simplicity}--\ref{sec:flags})}
Let $\nu$ be as in Theorem~\ref{thm:R}. The moment bounds and the classification of
measures invariant under the upper triangular group~\cite{EM18,EMM15} imply that
the backward averages $N^{-1}\sum_{j\le N}\nu_j$ converge to $\mu$
(Lemma~\ref{lem:backavg}). Section~\ref{sec:uniform} upgrades this to exponential estimates: for a point
distributed according to any $\nu_i$, the Kontsevich--Zorich cocycle along a
backward orbit segment of length $N$ has, in each exterior power, growth within
$\epsilon N$ of the value predicted by the exponents of~$\mu$, outside a set of
measure $O_\epsilon(e^{-c_\epsilon N})$, uniformly in~$i$ (Lemma~\ref{lem:growth}). The proof
runs a random walk by $a_1u_s$ with bounded $s$ and identifies its stationary
limits by means of the height functions and of the algebraic hull~\cite{EFW18}.
With Theorem~\ref{thm:simple}, these estimates produce in Section~\ref{sec:flags} a canonical
$U$-equivariant complete flag in the bundle $B\subset\Va$ complementary to the
tautological plane, defined $\nu$-almost everywhere, together with canonical
lifts to $V$ of its first $n$ members, which correspond to the positive
exponents.

\subsubsection*{Horizontal leaves and the induction (Sections \ref{sec:leaves} and \ref{sec:closing})}
In period coordinates a surface in $\cM$ is a pair $Z=(x,y)$ of real cohomology
classes, its \emph{first} and \emph{second rows}, with $\Omega(x,y)=1$; the
horocycle flow is $u_s(x,y)=(x+sy,y)$. The \emph{horizontal leaf} of $Z$
consists of the surfaces with the same second row. Section~\ref{sec:leaves} shows that almost
every leaf is complete and disintegrates $\nu$, after passing to its $U$-ergodic
components on a finite cover, into Radon measures on leaves. By $U$-invariance
these leaf measures are Lebesgue along the line $\R y$, and along the maximal
connected group $S$ of relative-period translations preserving the ergodic
component.

The proof of Theorem~\ref{thm:R} is an induction that enlarges, one direction at a time,
the subspace $W\subset y^{\perp}$ along which the leaf measures are known to be
Lebesgue. The directions are added in the order dictated by the flag: first the
$n$ directions of positive exponent, lifted to $V$ so as to contract in backward
time; then the relative directions not in $S$ (Section~\ref{sec:relative}); and finally the $n$
directions of negative exponent. At each step one considers
the measure induced on the next quotient and the group of translations
preserving it up to a scalar. If this group contains the next direction, the
induced measure is Lebesgue in that direction and the induction advances
(Section~\ref{ss:centered}). There remain a \emph{discrete} alternative and a \emph{mixed}
alternative, in which the group is a line involving both an absolute and a
relative direction; these are excluded in Sections~\ref{sec:matching}--\ref{sec:counting} and in Section~\ref{sec:mixed}
respectively. When $W=y^\perp$ is reached, the leaf measures are flat, and a
short argument using mixing of $a_t$ for $\mu$ shows that $\nu$ dominates a
multiple of $\mu$, whence $\nu=\mu$ (Section~\ref{sec:closing}).

\subsubsection*{Counting return matrices (Sections \ref{sec:matching} and \ref{sec:counting})}
The discrete alternative is excluded by comparing two exponential rates.
Consider a point $Y$ in a fixed box and its backward orbit $a_{-j}Y$, and call
the parallel transport $T$ from $a_{-j}Y$ to $Y$, read in fixed charts, the
\emph{return matrix}.

\begin{itemize}[leftmargin=2em]
\item \emph{Mass.} Because the leaf measures are already Lebesgue along
$W$, the mass of the set of points with a prescribed return matrix at time $j$
is at most $C\exp(-(I_0-\epsilon)j)$, where the \emph{mass exponent} $I_0$ is computed from the Jacobian
of $T$ on the plane $D=\spn(x,W)$ of first rows (Lemma~\ref{lem:incidence}).

\item \emph{Counting.} The number of return matrices that can occur, weighted
appropriately, grows at most like $\exp((R_0+\epsilon)j)$; we call $R_0$ the
\emph{counting exponent}.
\end{itemize}

\noindent If $I_0>R_0$, the number of return matrices grows too slowly to
compensate for the decay of the mass of each, and the two bounds are
incompatible with recurrence to the box, even when some returns are missed
(Lemma~\ref{lem:averaged}). Table~\ref{tab:rates} lists the two exponents at each stage; here $s=\dim S$, $D_*=\dim D$, and
$\Lambda_i=\lambda_1+\dots+\lambda_i$ with $\Lambda_0=0$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcccc@{}}
\toprule
Case & $D_*$ & $I_0\ge$ & $R_0\le$ & gap \\
\midrule
Initial, discrete & $2+s$ & $2+s$ & $s$ & $2$\\
Positive, discrete $(0<\ell<n)$ & $2+\ell+s$ & $D_*+\Lambda_\ell$ & $D_*-\Lambda_\ell$ & $2\Lambda_\ell$\\
Initial, mixed & $3+s$ & $3+s$ & $1+s$ & $2$\\
Positive, mixed $(0<\ell<n)$ & $3+\ell+s$ & $D_*+\Lambda_\ell$ & $D_*-\Lambda_\ell$ & $2\Lambda_\ell$\\
Residual relative $(s<\dim K)$ & $2+n+s$ & $D_*+\Lambda_n$ & $n+s-\Lambda_n$ & $2+2\Lambda_n$\\
Negative, discrete $(1\le k\le n)$ & $2n+2-k+s$ & $D_*+\Lambda_k$ & $D_*-\Lambda_k$ & $2\Lambda_k$\\
\bottomrule
\end{tabular}
\caption{The mass and counting exponents at each stage of the induction. ``Positive'' and
``negative'' refer to the sign of the exponent of the next absolute direction;
the initial cases apply when $n>0$.}\label{tab:rates}
\end{table}

The mass bound is a statement about first rows. The counting bound requires,
in addition, a restriction on the second rows and on the planes $D$ that can
occur, and this is where two measures are compared. Given a point, we draw a
second section of the leaf foliation with nearly the same plane and correct the
point onto it. If the translation group of the induced measure is discrete,
then the two centered measures determine the displacement between the matched
points up to a bounded number of alternatives (Lemma~\ref{lem:forecast}). An entropy estimate
(Lemma~\ref{lem:firstrow}) guarantees that the position of the first row within its section
remains nearly uniform given all the data used in the matching, and a transport
estimate along horocycle chords (Section~\ref{sec:twointerval}) converts the comparison of
individual displacements into a constraint on linear maps. The result is a
forecast for the next plane and row that limits the number of continuations of
a given history (Section~\ref{ss:packing}).

At the very first step the two rates would coincide if the full plane of first
rows were used. The gap is created by retaining, as a coordinate of an enlarged
conditional measure, the diagonal time shift between the two matched centers
(Section~\ref{ss:enlarged} and Lemma~\ref{lem:localsym}); this lowers the counting exponent from $2+s$ to~$s$.

\subsubsection*{Cylinders and billiards (Sections \ref{sec:vertices} and \ref{sec:billiards})}
A vertex of $Q$ with angle $\pi/n$ unfolds to a regular point of $X_Q$ that
nevertheless stops trajectories, so the unfolding must be treated as a surface
with marked points, to which Theorem~\ref{thm:circle} does not apply directly.
Section~\ref{sec:vertices} replaces a surface $X$ with at least two marked
points by a cyclic triple cover $\widetilde X$, totally ramified over the
marked points, which lies in an ordinary stratum. The surface $X$ is recovered
from $\widetilde X$ as the quotient by a canonical group of automorphisms.
This gives a continuous, proper and equivariant map from the orbit closure of
$\widetilde X$ onto that of~$X$, which is linear in period coordinates
(Lemmas~\ref{lem:quotient} and~\ref{lem:qmap}). The measure $\mu_X$ is the
image of the affine measure under this map, and Theorem~\ref{thm:circle} for
$\widetilde X$ shows that the circle averages of $X$ converge to it
(Proposition~\ref{prop:muX}). Section~\ref{sec:billiards} proves that
convergence of circle averages implies the cylinder asymptotic
(Proposition~\ref{prop:counting}), following~\cite{EMa01} and using the bounds
of~\cite{NRW20} for uniform integrability. The argument is carried out on the
cover, where the orbit closure is an immersed manifold. Tori with one marked
point are treated directly (Lemma~\ref{lem:torus}), which completes the proof
of Theorem~\ref{thm:cylinders}, and the unfolding identity
(Proposition~\ref{prop:unfolding}) translates cylinders into periodic families.

\subsubsection*{The L-shaped table (Section \ref{sec:Lshape})}
The unfolding of $Q(a,b)$, with its regular marked points forgotten, lies
in~$\cH(2)$. For rational parameters it is square-tiled up to a diagonal
rescaling, and its cylinder count is given by Veech's formula in terms of the
cusps of its $\mathrm{SL}_2(\Z)$-orbit. A small perturbation preserves all
cylinders up to a given length and, in each one-cylinder direction, opens new
thin cylinders around pairs of saddle loops; at least half of all such pairs
can be realized simultaneously. Using the enumeration of
square-tiled surfaces in $\cH(2)$~\cite{HL06,LR06,Le06} and the behaviour of
the associated generating series near roots of unity, we show that for
arbitrarily large odd $n$ some primitive orbit of $n$-square surfaces has an
augmented count exceeding the value $10/\pi$ forced by~\cite{AEZ16}. A
nested-interval construction then produces a single pair of Liouville
parameters that inherits a definite excess at infinitely many scales. The same
construction, with the excess adapted to a prescribed rate, gives the table of
Theorem~\ref{thm:rates}, and an averaging argument over cyclic covers
(Lemma~\ref{lem:cycliccover}) gives the surfaces of higher genus.

\subsection{Organization of the paper}\label{ss:organization}

Section~\ref{sec:reduction} proves the reduction of Theorem~\ref{thm:circle} and Corollary~\ref{cor:arcs} to
Theorem~\ref{thm:R}. Section~\ref{sec:simplicity} proves Theorem~\ref{thm:simple}. Sections~\ref{sec:uniform}--\ref{sec:twointerval} establish
the uniform growth estimates, the canonical flags and the two-interval estimate
on horocycle chords. Section~\ref{sec:leaves} constructs the leaf measures and sets up the
induction; Sections~\ref{sec:matching} and~\ref{sec:counting} contain the matching and counting arguments;
Sections~\ref{sec:mixed} and~\ref{sec:relative} treat the mixed case and the relative directions; and
Section~\ref{sec:closing} completes the proof of Theorem~\ref{thm:R}.
Sections~\ref{sec:vertices} and~\ref{sec:billiards} deduce
Theorem~\ref{thm:cylinders} from Theorem~\ref{thm:circle}, and then
Theorem~\ref{thm:billiards} by unfolding; they may be read directly after this
introduction, assuming Theorem~\ref{thm:circle}. Section~\ref{sec:Lshape},
which proves Theorems~\ref{thm:nopower} and~\ref{thm:rates}, depends only on
the counting conventions of Section~\ref{sec:billiards}.

The results we use from the literature are: the orbit closure, height function
and countability theorems of~\cite[Theorem~2.1, Propositions~2.13
and~2.16]{EMM15}; the classification of measures invariant under the upper
triangular group~\cite{EM18}, in the form~\cite[Theorem~1.3]{EMM15}; the
algebraic hull and the nonvanishing of exponents on the tangent
bundle~\cite{EFW18,Fi17}; the structure of the Hodge
norm~\cite{Fo02,Fi16a,Fi16b}; the counting reduction of~\cite{EMa01}; and the
circle and counting bounds of~\cite{NRW20}.

\subsection{Notation and standing conventions}\label{ss:notation}

We collect the notation that is used without further comment from Section~\ref{sec:reduction}
onwards.

\subsubsection*{Groups}
We write $G=\SL$, and $a_t$, $u_s$, $r_\theta$, $U$ are as in
Section~\ref{ss:results}. The lower unipotent with off-diagonal entry $b$ is
$\bar u_b$.

\subsubsection*{Orbit closures}
An affine invariant manifold is the image of a proper immersion of an orbifold
into a stratum~\cite[Definitions~1.1--1.2]{EMM15}. By $\cM$ we mean the source
of this immersion, the \emph{intrinsic} orbit closure, and $\mu$ is the affine
probability measure on its unit-area locus. Local computations are carried out
on a finite manifold cover of $\cM$ given by a normal torsion-free level
structure with labelled zeros; measures on $\cM$ are lifted to it by counting
sheets with orbifold multiplicity. Statements that require ergodicity or
irreducibility are always applied to $\mu$ on $\cM$ itself.

\subsubsection*{Period coordinates}
Let $S$ be the underlying topological surface and $\Sigma$ the set of zeros. In
a marked chart, a surface is determined by its period class in
$H^1(S,\Sigma;\C)=H^1(S,\Sigma;\R)\otimes\R^2$, which we write as a pair of
\emph{rows} $Z=(x,y)$, the real and imaginary parts. The group $G$ acts on the
pair by matrix multiplication; in particular $a_t(x,y)=(e^tx,e^{-t}y)$ and
$u_s(x,y)=(x+sy,y)$. We denote by
\[
  V\subset H^1(S,\Sigma;\R)
\]
the real tangent space of $\cM$ in such a chart, so that $\cM$ is locally the
set of pairs of rows in $V$, and by
\[
  \pi\colon V\to H^1(S;\R),\qquad \Va=\pi(V),\qquad K=\ker\pi,\qquad r=\dim K,
\]
the projection to absolute cohomology, the absolute part of the tangent space
and the relative kernel. The intersection form $\Omega$ is symplectic on~$\Va$
\cite{AEM17}, and we use the same letter for its pullback to~$V$. The
\emph{rank} of $\cM$ is $n+1=\tfrac12\dim\Va$. Unit area means $\Omega(x,y)=1$.
At $Z=(x,y)$ the \emph{tautological plane} is $\spn(\pi x,\pi y)$ and the
\emph{balanced space} is its symplectic complement
\[
  B_Z=\spn(\pi x,\pi y)^{\perp}\subset\Va,\qquad\dim B_Z=2n.
\]
The kernel $K$ is fixed in the labelled frames.

\subsubsection*{The cocycle and its exponents}
For $g\in G$ we write $A(g,Z)\colon V_Z\to V_{gZ}$ for parallel transport along
the action (the Kontsevich--Zorich cocycle on the tangent bundle), and
$\Aa(g,Z)$ for the induced map on~$\Va$. These maps preserve $\Omega$ and carry
the tautological plane and the balanced space at $Z$ to those at~$gZ$. With respect to $a_t$ and $\mu$, the exponents on the
tautological plane are $\pm1$, the exponents on $K$ vanish, and the exponents on
$B$ are
\[
  \lambda_1>\dots>\lambda_n>0>\lambda_{n+1}>\dots>\lambda_{2n},\qquad
  \lambda_{2n+1-i}=-\lambda_i,
\]
by Theorem~\ref{thm:simple}. We put $\Lambda_i=\lambda_1+\dots+\lambda_i$ and
$\Lambda_0=0$, so that $\Lambda_{2n-i}=\Lambda_i$.

\subsubsection*{Norms}
Unless a flat chart norm is specified, norms on absolute cohomology are Hodge
norms. The tautological plane and $B$ are Hodge-orthogonal, symplectic,
flat-invariant summands of $\Va$~\cite{Fi16a,Fi16b,EFW18}. In detail,
by~\cite[Theorem~1.3]{Fi16a} the Hodge star maps the flat subbundle $\Va$, which
has full symplectic monodromy~\cite[Corollary~1.7]{Fi17} and is therefore
irreducible, to a flat subbundle. This image contains the tautological plane at
every point; since the period rows of nearby points span $\Va$, it contains
$\Va$, and it equals $\Va$ by dimension. The pair $(\pi x,\pi y)$ is Hodge-orthonormal in area
one, and its orthogonal complement is stable under the Hodge star. In
particular
\[
  \bigl\|\Aa(a_t,Z)|_{B}\bigr\|\le e^{|t|}\qquad\text{and}\qquad
  \bigl\|\Aa(a_t,Z)|_{B}^{-1}\bigr\|\le e^{|t|}.
\]
On compact sets all comparisons between flat and Hodge norms are uniform.

\subsubsection*{Further notation}
The length of the shortest saddle connection of $X$ is $\sys(X)$. The
regularized height functions $f_\cN$ and the family $\cA_\cM$ are those of
Section~\ref{ss:results} and Lemma~\ref{lem:heights}. Along a horocycle component, $S\subset K$
denotes the connected group of relative translations stabilizing the ergodic
component under consideration, $s=\dim S$, and $Q=K\ominus S$ is its
orthogonal complement in fixed Euclidean coordinates (Section~\ref{sec:leaves}). The letter
$s$ is also used for the horocycle parameter in $u_s$, and $Q$ for the polygon
in Sections~\ref{sec:intro} and \ref{sec:vertices}--\ref{sec:Lshape}; the meaning is always clear from the context.
Constants $C,c>0$ may change from line to line, and $A\ll B$ means $A\le CB$.

% ---------- sec02 ----------
\section{Backward moments, circle limits and ergodic components}\label{sec:reduction}

In this section we fix the height functions, restate Theorem~\ref{thm:R}, and
deduce Theorem~\ref{thm:circle} and Corollary~\ref{cor:arcs} from it. We then
set up the objects used in the proof of Theorem~\ref{thm:R}, which occupies
Sections~\ref{sec:simplicity}--\ref{sec:closing}.

\subsection{Regularized heights}\label{ss:heights}

We use the ambient area-one stratum and the immersion of $\cM$ into it. For each
affine locus $\cN$ not containing the image of $\cM$, and also for
$\cN=\emptyset$, let $f$ be the height function
of~\cite[Proposition~2.13]{EMM15}. Throughout the paper we use its lower
semicontinuous regularization
\begin{equation}\label{eq:regularization}
  f_\cN(x)=\sup_{O\ni x}\ \inf_{z\in O}f(z),
\end{equation}
where $O$ ranges over the open neighborhoods of~$x$. Heights on covers and on
intrinsic branches are pulled back after regularization.

\begin{lemma}[Regularized heights]\label{lem:heights}
The functions $f_\cN$ are lower semicontinuous, with compact finite sublevel
sets disjoint from $\cN$. They satisfy all three estimates
of~\cite[Proposition~2.13]{EMM15} with the same constants.
\end{lemma}

\begin{proof}
The compactness assertion of the cited proposition concerns the closure of a
sublevel set. We have $1\le f_\cN\le f$ and
$\{f_\cN\le L\}\subset\overline{\{f\le L+1\}}$. The left set is closed by
definition, so compactness and avoidance of $\cN$ follow. In particular the
locus where $f_\cN$ is infinite is exactly~$\cN$. The regularization commutes
with pullback by a homeomorphism and with multiplication by a positive
constant, which gives rotation invariance and both local distortion bounds.

For the contraction estimate, let $x\notin\cN$ and choose $x_i\to x$ with
$f(x_i)\to f_\cN(x)<\infty$. Write $A_t$ for the average over the circle of
radius $t$ with respect to normalized angular measure. For every $t$ in the
range of the contraction estimate, lower semicontinuity and Fatou's lemma give
\[
  A_tf_\cN(x)\le\liminf_{i\to\infty}A_tf(x_i)\le c\,f_\cN(x)+b .
\]
This last step is needed because a minorant alone need not satisfy a drift
inequality with its own value on the right.
\end{proof}

\subsection{The backward moment criterion}\label{ss:criterion}

For convenience we restate Theorem~\ref{thm:R}. Recall that $\sys$ is the length
of the shortest saddle connection, and that $\cA_\cM$ consists of the empty set
together with all affine invariant loci in the ambient area-one stratum that do
not contain the image of~$\cM$.

\begin{theorem}[Theorem~\ref{thm:R}]\label{thm:R2}
Let $\nu$ be a $U$-invariant probability measure on the intrinsic area-one
affine orbit closure $\cM$, and put $\nu_j=(a_{-j})_*\nu$. Suppose that, for
integers $j\ge0$,
\begin{equation}\label{eq:moments}
  \sup_j\int\sys^{-3/2}\,d\nu_j<\infty,\qquad
  \sup_j\int f_\cN\,d\nu_j<\infty\quad(\cN\in\cA_\cM),
\end{equation}
with the heights fixed in Section~\ref{ss:heights}. Each height may have its
own finite bound. Then $\nu=\mu$.
\end{theorem}

The proof runs through Section~\ref{sec:closing}. The moment conditions are
imposed on the initial measure~$\nu$; no separate uniform bounds on its ergodic
components are assumed.

\begin{lemma}[Backward averages]\label{lem:backavg}
Let $\rho$ be $\nu$ or any $U$-invariant probability measure dominated by a
constant multiple of~$\nu$, and put $\rho_s=(a_{-s})_*\rho$ for real $s\ge0$.
Then
\begin{equation}\label{eq:sysmoment}
  \sup_{s\ge0}\int(\sys Y)^{-3/2}\,d\rho_s(Y)<\infty,
\end{equation}
\begin{equation}\label{eq:backavg}
  \frac1N\sum_{j=1}^{N}\rho_j\longrightarrow\mu,\qquad
  \frac1S\int_0^S\rho_s\,ds\longrightarrow\mu .
\end{equation}
The same assertions hold for projections of invariant restrictions of the
uniform finite lift, normalized to mass one.
\end{lemma}

\begin{proof}
The bounds~\eqref{eq:moments} extend to all real $s\ge0$ by bounded distortion
over one unit of time, using the linear distortion of lengths and finitely many
applications of the local height comparison. Domination preserves these
bounds. Tightness follows from the height for the empty locus and properness
of the immersion.

Every limit $\zeta$ of the continuous averages is invariant under $U$ and under
the positive diagonal group, by normalization of $U$ and translation of the
averaging interval. Lower semicontinuity gives finite integrals of all the
heights $f_\cN$ separately, so $\zeta$ gives no mass to the corresponding
countable union of loci. This also excludes the multiple-branch locus, by the
argument of Section~\ref{ss:setup} below.

To allow either convention for the triangular group, put
$\zeta^+=(\zeta+(-I)_*\zeta)/2$. This measure still avoids the same loci.
Apply~\cite[Theorem~1.3]{EMM15} to the ergodic components, for the triangular
group, of its projection to the ambient stratum. Almost every component is
affine and supported inside the projected orbit closure. A proper component
would give full mass to the excluded union. Hence the projection is the affine
measure, and the lift is unique off the branch locus. Thus $\zeta^+=\mu$. Since
$\zeta\le2\mu$ and $\mu$ is $U$-ergodic, $\zeta=\mu$.

Finally, a limit $\tau$ of the discrete averages is $a_1$-invariant, and its
average under $a_{-s}$ for $0\le s\le1$ is $\mu$, by interpolation with a
vanishing endpoint error. Every integrand is $a_1$-invariant, so extremality
gives equality for almost every $s$, and continuity gives equality for every
$s$. Both ergodicity statements follow from the Mautner phenomenon. The
projection of a normalized restriction has the asserted domination.
\end{proof}

\subsection{From rigidity to circles}\label{ss:circles}

\begin{proof}[Proof of Theorem~\ref{thm:circle} assuming Theorem~\ref{thm:R}]
By~\cite[Theorem~2.3]{NRW20} the circle measures have uniformly bounded inverse
systole moment of order $3/2$ for large times, which gives tightness. Let $\nu$
be a limit of circle measures of $X_0$ along times $t_i\to\infty$. For every
fixed integer $j$, the backward translate $(a_{-j})_*\nu$ is a circle limit of
the same starting surface at the times $t_i-j\to\infty$. For each
$\cN\in\cA_\cM$ the starting surface lies outside $\cN$, because its orbit is
dense. Lemma~\ref{lem:heights} and the circle inequality bound the height
integrals on all such limits by the same constant, independently of~$j$. The
same passage to the limit applies to the systole moment. The shift of angle by
$-se^{-2t_i}$ preserves normalized angular measure, and
\[
  a_{t_i}\,r_{-se^{-2t_i}}\,a_{-t_i}\longrightarrow u_s ,
\]
so every limit is $U$-invariant. Theorem~\ref{thm:R} therefore gives $\nu=\mu$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:arcs} assuming Theorem~\ref{thm:circle}]
Let $I$ be a proper circle interval. Every limit of the push-forwards of the
uniform measure on $I$ is dominated by $(2\pi/|I|)\mu$, and the same domination
before taking limits gives tightness. The small angle shift now costs at most
$2|s|e^{-2t}/|I|$ in the integral of a test function bounded by one. Thus the
limit is $U$-invariant, and it equals $\mu$ by ergodicity. Approximation in
$L^1$ by step functions gives all integrable angular weights.

For horocycle arcs, write $\bar u_b=\begin{psmallmatrix}1&0\\b&1\end{psmallmatrix}$
and use the exact identity
\[
  a_tu_s=\bar u_{e^{-2t}s/(1+s^2)}\;a_{\log\sqrt{1+s^2}}\;a_t\,r_{-\arctan s}.
\]
For a compactly supported continuous test function, translations by elements
tending to the identity change the function uniformly by $o(1)$, by compactness
of the enlarged support. Drop the first factor and approximate the second
uniformly by a step function in $s$. On each interval change variables to
$-\arctan s$, apply the weighted circle assertion, and use the diagonal
invariance of~$\mu$. Vague convergence to a probability measure implies weak
convergence.
\end{proof}

\subsection{Setup for the proof of Theorem~\ref{thm:R}}\label{ss:setup}

\subsubsection*{The finite cover and labels}
For local markings we take a normal torsion-free finite level structure with the
zeros labelled. We use the \emph{uniform lift} of $\nu$ to the corresponding
finite cover, which counts the sheets with orbifold multiplicity, and invariant
restrictions of that lift. Paths in the group lift by continuation, and a full
rotation by $2\pi$ returns the original marking.

\begin{definition}[Labels]\label{def:label}
The \emph{label} of a point of the cover is the $U$-ergodic probability measure
$\eta$ on the cover for which the point is generic in positive time. A label is
\emph{exceptional} if its projection to $\cM$ differs from~$\mu$.
\end{definition}

The projection of an ergodic label is ergodic. To prove
Theorem~\ref{thm:R} it suffices to exclude positive invariant restrictions on
which the projected label differs from~$\mu$. Section~\ref{ss:indiv}
establishes the backward averages needed for these labels. We write $\rho$ also
for a normalized invariant restriction of the uniform lift, and we retain its
original ergodic labels on subsequent restrictions.

\subsubsection*{The intrinsic branch}
The orbit of $X_0$ is dense on the intrinsic branch, and statements downstairs
can first be made in the ambient stratum. The intrinsic immersion is
proper~\cite[Definitions~1.1--1.2]{EMM15}. Its multiple-branch set can be
discarded on every limit considered here. Indeed, this set is closed,
invariant, and locally a finite union of proper intersections in the period
charts. The affine orbit closure of each of its points lies in it and is proper
in $\cM$. Thus countability and the avoidance estimates exclude it. We use the
same exhaustion if several intrinsic charts are needed. The uniform finite lift
mentioned above is taken after this identification.

\subsubsection*{Stabilizers}
In local uniformizing charts, a stabilizer of a generic point of the intrinsic
branch acts trivially on its period tangent space. In fact, a stabilizer
element whose fixed set is proper on that branch imposes a proper linear
condition. Off these locally finite exceptional sets an element fixes the
varying rows, which span the row tangent space. We use this generic chart
observation only for statements over the affine measure. The local calculations
for singular probability measures are performed on the finite cover.
% ---------- sec03 ----------
\section{Simplicity by transport on a repeated Lyapunov block}\label{sec:simplicity}

This section proves Theorem~\ref{thm:simple}. The argument is direct and
concerns only the affine probability measure~$\mu$. Recall that $\Va$ is the
absolute part of the tangent bundle and $B$ is the symplectic complement of the
tautological plane in $\Va$. Put $G=\SL$ and write $A(g,X)$ for the cocycle
on~$B$. We use three facts.

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{fact:hull} The $G$-algebraic hull on $B$ is $\Sp(B)$,
by~\cite[Theorem~1.2(1)]{EFW18}, projecting the stabilizer of the tautological
plane to its complementary factor.

\item\label{fact:nonzero} There are no zero exponents on $\Va$,
by~\cite[Corollary~1.7]{Fi17}. The exponents on $B$ lie strictly between
$-1$ and $1$. Indeed, equality in the one-step Hodge energy distortion on an
absolute vector requires its harmonic form to have only one component in flat
coordinates; closedness and co-closedness then make it tautological. Integrate
the strictly smaller logarithmic norm on $B$ and use symplecticity.

\item\label{fact:bounded} The Hodge operator norms of $A(g,X)$ and of its
inverse are uniformly bounded for $g$ in a compact subset of $G$. This follows
from the Hodge bound along $a_t$ and the isometric action of rotations.
\end{enumerate}

\begin{theorem}[Theorem~\ref{thm:simple}]\label{thm:simple2}
The Lyapunov spectrum on $\Va$ for $a_t$ and $\mu$ is simple.
\end{theorem}

\subsection{An invariance lemma}\label{ss:invariance}

The following argument concerns a probability space with a measure-preserving
diagonal flow $d_t$ and a measure-preserving one-parameter group $h_s$
satisfying
\[
  d_th_sd_{-t}=h_{e^{2t}s}.
\]
Let $\mathcal Q$ be a measurable finite-dimensional Euclidean bundle over this
space and $D$ a linear cocycle on $\mathcal Q$ for these actions. All
equivariances are understood almost everywhere for each fixed group element.
We write $\cond(T)=\|T\|\,\|T^{-1}\|$.

\begin{lemma}[Invariance]\label{lem:invariance}
Assume that $\cond D(h_s,X)$ is uniformly bounded for $0\le s\le1$ and that
$\log\cond D(d_t,X)=o(t)$ almost surely as $t\to+\infty$. Then any measurable
family of probability measures $\nu_X$ on $\PP(\mathcal Q_X)$ that is
equivariant under $d_t$ is equivariant under $h_s$.
\end{lemma}

\begin{proof}
Fix measurable orthonormal frames. Independently sample $X$ from the base
measure and $s$ uniformly on $[0,1)$. Conditional on $(X,s)$, draw $v$ in
$\PP(\mathcal Q_X)$ from
\[
  D(h_s,X)^{-1}_*\,\nu_{h_sX}.
\]
It suffices to prove that $v$ and $s$ are conditionally independent given $X$.
Indeed, if the displayed measure is essentially constant in $s$, comparing it at
two independent parameters $s,s'$ and changing base to $h_sX$ gives equivariance
for almost every difference $s'-s$ in $(-1,1)$. The parameters of equivariance
form a subgroup, hence give all of~$\R$.

\step{The information carried by one block of digits.}
If independence fails, there are a positive integer $b$ and a finite Borel
partition $\cD$ of projective space such that
\[
  c=I\bigl(\lfloor2^bs\rfloor\,;\,\cD(v)\mid X\bigr)>0 .
\]
Here $I$ is conditional mutual information in bits, and $\cD(v)$ is the cell
of~$v$. The partition can be chosen with boundary null for the unconditional
distribution of $v$ in our frames, since a countable generating family of balls
with null boundary and the dyadic intervals detect conditional independence.

For an integer $j\ge0$ put
\[
  p=2^{-j}\lfloor2^js\rfloor,\qquad r=2^j(s-p),\qquad t_j=\tfrac12\,j\log2,
\]
and
\[
  X_j=d_{t_j}h_pX,\qquad v_j=D(d_{t_j}h_p,X)\,v .
\]
Conditional on the prefix $p$, the triple $(X_j,r,v_j)$ has the original
distribution of $(X,s,v)$. Indeed, $X_j$ has the base distribution
independently of $r$, and $h_rd_{t_j}h_p=d_{t_j}h_s$; the cocycle identity and
$d_t$-equivariance give the asserted conditional distribution of the direction.
Since $X\mapsto X_j$ is invertible given $p$, the next block of $b$ digits
$J_j=\lfloor2^br\rfloor$ satisfies
\[
  I\bigl(J_j\,;\,\cD(v_j)\mid X,p\bigr)=c .
\]

\step{Prediction from a coarse cell.}
For $\eps>0$, record only a cell $W_N$ of $v$ of diameter $e^{-\eps N}$, using a
fixed projective net in the frames. Its entropy is at most
$C_{\mathcal Q}\,\eps N+O_{\mathcal Q}(1)$. Replace $v$ by a representative of
the cell and transport it by $D(d_{t_j}h_p,X)$. This predicts $\cD(v_j)$ from
$(X,p,W_N)$ with error probability $o(1)$, uniformly for $0\le j\le N$. In
detail, the projective Lipschitz constant is bounded by a universal multiple of
the condition number. For every $j$, the point $h_pX$ has the original base
distribution. Thus the probability that the logarithm of the diagonal condition
number exceeds $\eps N/2$ is bounded by
\[
  \Pr\Bigl(\max_{0\le k\le N}\log\cond D(d_{t_k},X)>\eps N/2\Bigr)=o(1).
\]
This estimate is for each prediction separately; no simultaneous control along
the changing prefixes is needed. The remaining error is bounded by the mass of a
shrinking neighborhood of the partition boundary under the common distribution
of~$v_j$.

\step{Conclusion.}
For a finite alphabet, a prediction of error $\delta$ leaves conditional entropy
at most $H_2(\delta)+\delta\log_2|\cD|$, by first revealing whether it was
correct. Therefore $I(J_j;W_N\mid X,p)\ge c-o(1)$. The chain rule for
$j=0,b,2b,\dots$ with $j+b\le N$ gives
\[
  C_{\mathcal Q}\,\eps N+O_{\mathcal Q}(1)\ \ge\ H(W_N\mid X)\ \ge\
  \lfloor N/b\rfloor\,\bigl(c-o(1)\bigr).
\]
Taking $\eps$ sufficiently small gives a contradiction and proves the lemma.
\end{proof}

\subsection{Two projections of a single probability measure}\label{ss:twoproj}

Suppose that a positive exponent $\lambda$ on $B$ has multiplicity $k>1$. Let
$E^\alpha$ denote the Oseledets summand of exponent $\alpha$ on $B$, and set
\[
  H=\bigoplus_{\alpha>\lambda}E^\alpha,\qquad
  L=\bigoplus_{\alpha\ge\lambda}E^\alpha,\qquad
  H'=\bigoplus_{\alpha<-\lambda}E^\alpha,\qquad
  L'=\bigoplus_{\alpha\le-\lambda}E^\alpha .
\]
The pairs $F=(H,L)$ and $F'=(H',L')$ are isotropic flags. The symplectic pairing
is perfect between $H$ and $H'$ and between $L$ and $L'$, since only opposite
exponents pair nontrivially. In particular
\[
  \cU=L/H,\qquad \cV=(H')^{\perp}/(L')^{\perp}=(L'/H')^{*}
\]
are both naturally identified with $E^\lambda$ by projection. The identification
\[
  T(F,F')\colon\cU\longrightarrow\cV
\]
is rational on the transverse flag pairs: subtract from a representative in $L$
the unique element of $H$ making it orthogonal to $H'$, then pair with $L'/H'$.

Choose a measurable $a_t$-equivariant family of probability measures on
$\PP(E^\lambda)$ over $\mu$, also equivariant under $-I$. For existence,
trivialize measurably, average any probability kernel along $[0,T]$ under the
diagonal flow, and take a weak-$*$ limit in the dual of
$L^1(\mu,C(\R\mathrm P^{k-1}))$. Positivity and the fixed marginal give a
probability kernel by disintegration, and translation of the averaging interval
gives invariance, since each fixed cocycle map acts by pullback on this test
space. Average also over the commuting central involution. Denote the two
projections of this family by $\kappa_X$ on $\PP(\cU_X)$ and $\beta_X$ on
$\PP(\cV_X)$. In particular,
\begin{equation}\label{eq:star}
  T(F_X,F'_X)_*\,\kappa_X=\beta_X .
\end{equation}

The backward growth filtration $F$ is equivariant under upper unipotents, by
conjugation into a bounded set in backward time and the Hodge bound. The forward
filtration $F'$ is equivariant under lower unipotents, by the same argument in
forward time. These statements concern the flags, not the individual Oseledets
summands. The induced quotient cocycles on $\cU$ and $\cV$ have uniformly
bounded norm and inverse for the corresponding bounded unipotent parameters,
using subspace and quotient Hodge norms. Each quotient has just one diagonal
exponent, by the multiplicative ergodic theorem for invariant filtrations, so
its condition number grows subexponentially in either time direction. Apply
Lemma~\ref{lem:invariance} to $\cU$ with $d_t=a_t$ and the upper unipotent
group, and to $\cV$ with $d_t=a_{-t}$ and the lower unipotent group. We
conclude:

\begin{lemma}\label{lem:triangular}
The decorated flags $(F,\kappa)$ and $(F',\beta)$ are equivariant under the full
upper and lower triangular groups, respectively, including the center.
\end{lemma}

\subsection{Flags on one group orbit}\label{ss:orbitflags}

For almost every fixed $X$, evaluate the two decorated flags at $gX$ and pull
them back by $A(g,X)^{-1}$, using the induced maps on quotients. With the Haar
measure class on $g\in G$, they are measurable functions $(F_\xi,\kappa_\xi)$
and $(F'_\eta,\beta_\eta)$ of the respective left triangular cosets alone.
Indeed, Fubini's theorem gives almost-everywhere constancy on almost every
coset, by Lemma~\ref{lem:triangular}. The two cosets give the two projective
rows of $g$ in appropriate order. Their joint measure class is the product
Lebesgue class off the diagonal, by smooth local coordinates. Hence
\eqref{eq:star} holds for almost every independent pair $(\xi,\eta)$.

\begin{lemma}[Zariski density of the flags]\label{lem:zariski}
Each of the two distributions of undecorated flags is Zariski dense in the full
variety of isotropic flags of its dimensions.
\end{lemma}

\begin{proof}
In symplectic frames use the Pl\"ucker and Segre embeddings of this flag
variety. For each degree take the space of homogeneous polynomials vanishing at
the pulled-back flag for Haar-almost every~$g$. This is a measurable subspace,
obtained as the kernel of the Gram matrix of unit-normalized evaluations
integrated against a probability measure equivalent to Haar measure. It is
$G$-equivariant, by right translation in $g$ and the cocycle identity.

The precise tensor argument, which will be used again in
Sections~\ref{sec:uniform} and~\ref{sec:relative}, is as follows. Use ambient
tensors of $\Va$ here, and of $V$ for the relative version. Exterior powers and
symmetric powers are realized by alternation and symmetrization, using duals
for equations. For example, for flags of dimensions $h$ and $h+k$, the
degree-$d$ equations lie in the $d$th symmetric power of the dual of
$\bw^h\Va\otimes\bw^{h+k}\Va$. The dimension $p$ of the kernel is constant by
ergodicity. If $p>0$, its determinant line in the $p$th exterior power of the
equation space is an invariant measurable tensor line. The hull preserves this
line by~\cite[Definition~2.2]{EFW18}, and so preserves the kernel itself, which
is recovered by wedging with a generator of the line. The case $p=0$ is
immediate. An area-one equivariant construction extends to the cone by flat
identification along positive rays. The constructions use intrinsic flags and
hence pull back to labelled frames without a choice of a component of a flag
over a point.

The common zero set on the flag variety is nonempty and invariant under
$\Sp(B)$, by~\cite[Theorem~1.2]{EFW18}. This group is transitive, so every
equation in the kernel vanishes on the whole variety. Intersect the resulting
conull sets over all degrees.

In applying the hull computation, pull the intrinsic tensor line back to the
labelled affine locus of~\cite[Section~3.1]{EFW18}. The resulting stabilizer
inclusion is intrinsic and so descends. Thus the hull input concerns only the
affine measure. On an auxiliary finite cover, any lift of that measure assigns
mass zero to the preimage of every null exceptional set downstairs.
\end{proof}

\subsection{The obstruction on four flags}\label{ss:fourflags}

Fix a typical transverse pair $(F_0,F_0')$, by Fubini's theorem. For almost
every other pair $(F,F')$ the projective action of
\begin{equation}\label{eq:fourflags}
  T(F_0,F')^{-1}\,T(F,F')\,T(F,F_0')^{-1}\,T(F_0,F_0')
\end{equation}
preserves the fixed probability measure $\kappa_0$ on $\PP(L_0/H_0)$, by four
applications of~\eqref{eq:star}. The Zariski closure of the group of these
projective transformations therefore contains the values of the rational
expression~\eqref{eq:fourflags} at every pair in its domain. Indeed, the
independent distributions are Zariski dense in the product, by
Lemma~\ref{lem:zariski} and by applying polynomial vanishing in one variable at
a time. This step only extends membership in the Zariski closure, not
invariance of the probability measure.

Choose dual symplectic blocks so that $L_0=H_0\oplus P$ and
$L_0'=H_0'\oplus P'$, with $P,P'$ dual $k$-planes orthogonal to $H_0+H_0'$. Keep
$H_0,H_0'$ fixed and replace $P,P'$ by the graphs $\{(x,Sx)\}$ and $\{(Ty,y)\}$
in $P\oplus P'$, for symmetric $k\times k$ matrices $S,T$. In these coordinates
the three unchanged pairings are the identity and the fourth is $x^t(I-ST)y$.
Thus the closure contains the projective classes of $I-ST$, up to transpose,
whenever this matrix is invertible. Taking $S=I$ gives all invertible symmetric
matrices. These generate $\GL_k(\R)$, by polar decomposition and the generation
of the orthogonal group by reflections.

\begin{lemma}\label{lem:noinvariant}
For $k>1$, a projectively Zariski dense subgroup of $\PGL_k(\R)$ cannot preserve
a probability measure on projective space.
\end{lemma}

\begin{proof}
If a proper projective subspace has positive mass, choose the least such
dimension and then a subspace of maximal mass. Distinct subspaces of that
dimension intersect in null sets, so the maximizers form a nonempty finite
invariant family, contradicting density. Otherwise, suppose first that the
subgroup is unbounded. An unbounded sequence in the projective group, normalized
to norm one and passed to a subsequence, has a nonzero singular limit. Off its
null kernel the images converge into a proper projective subspace, contradicting
invariance by dominated convergence. Finally, a relatively compact subgroup
preserves a positive definite form up to scale, by averaging
determinant-normalized lifts, again contradicting density.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:simple}]
By the preceding discussion and Lemma~\ref{lem:noinvariant}, no positive
exponent on $B$ is repeated. Symplecticity, the nonvanishing of exponents
\ref{fact:nonzero} and the gap between the exponents on $B$ and the
tautological exponents $\pm1$ complete the proof.
\end{proof}
% ---------- sec04 ----------
\section{Uniform exponential estimates from stationary limits}\label{sec:uniform}

Let $\rho$ be a $U$-invariant probability measure on the intrinsic area-one
affine orbit closure $\cM$, or on its finite cover. Set $\rho_i=(a_{-i})_*\rho$
for $i\ge0$. We require
\begin{equation}\label{eq:heightbound}
  \sup_{i\ge0}\int f_\cN\,d\rho_i<\infty
\end{equation}
with the regularized heights of Lemma~\ref{lem:heights}, for the empty locus and
for every locus $\cN\in\cA_\cM$. This holds under the hypotheses of
Theorem~\ref{thm:R}, and for every normalized restriction used below, by
domination on projection. It holds also for $\mu$, by~\eqref{eq:backavg} and
lower semicontinuity. We use the intrinsic affine probability measure $\mu$
downstairs, forgetting finite level structures.

Let $2n=\dim B$, with decreasing exponents $\lambda_j$ of $\mu$ counted with
multiplicities, and $\Lambda_l=\sum_{j\le l}\lambda_j$. Volumes are Hodge
volumes. The following observation about the affine measure is the only fact
about exterior representations that we need.

\subsection{No simple wedge in the common lower space}\label{ss:nowedge}

Write $A_l=\bw^l\Aa$ on $\bw^lB$, and let $L_l(X)$ be the sum of the forward
Oseledets spaces of this bundle strictly below the top exponent $\Lambda_l$.
Define
\[
  I_l(X)=\bigl\{v:\ A_l(u_s,X)v\in L_l(u_sX)\ \text{for a.e. }s\in\R\bigr\}.
\]

\begin{lemma}\label{lem:nowedge}
For $\mu$-almost every $X$ and every $1\le l\le2n$, the space $I_l(X)$ contains
no nonzero simple wedge.
\end{lemma}

\begin{proof}
Write $P^-$ for the lower triangular group, including the center. The subspace
$L_l$ is equivariant under $P^-$ by its forward characterization, since
$a_jpa_{-j}$ stays bounded for fixed $p\in P^-$, with bounded Hodge distortion.
Fubini's theorem on the full-measure cell $P^-U$ shows that $I_l$ is also the
essential intersection obtained by replacing $u_s$ by Haar-almost every
$g\in\SL$. It is measurable, as the kernel of the mean of the orthogonal
projections onto the complements of the pulled-back lower spaces, with respect
to a probability measure equivalent to Haar measure. Right translation shows
equivariance. The determinant-line argument in the proof of
Lemma~\ref{lem:zariski} and~\cite[Theorem~1.2]{EFW18} therefore give invariance
of $I_l(X)$ under the full symplectic group of~$B_X$.

Suppose first that $1\le l\le n$. Fix a typical $X$ and a good $g$ with
$A_l(g,X)I_l(X)\subset L_l(gX)$. This inclusion is simultaneous on the
subspace, by using a basis; in particular there is no need to evaluate a
Haar-almost-everywhere assertion at the identity. At $gX$ choose $l$ independent
vectors from the bottom Oseledets blocks in order, counting multiplicity, and
taking only the required number in the last block. All of them contract in
forward time, by fact~\ref{fact:nonzero} of Section~\ref{sec:simplicity}. Their
span is isotropic by invariance of the symplectic form, and their wedge has
exponent $-\Lambda_l$. In particular this argument needs no simplicity within
the blocks. The determinant pairing induced by $\Omega$ between this wedge and
any element of $L_l(gX)$ vanishes, because it is invariant and its absolute
value is bounded by the product of the two transported norms, which tends to
zero. Pulling back shows that $I_l(X)$ is annihilated by one nonzero isotropic
$l$-wedge. By symplectic invariance it is annihilated by every isotropic
$l$-wedge.

But every $l$-plane has nonzero determinant pairing with some isotropic
$l$-plane. In a symplectic basis put the given plane in the form of pairs
$e_i,f_i$ and unused singles $e_j$. Test each pair against $e_i+e_h$, $f_i-f_h$
with a distinct fresh index $h$, and each single against $f_j$. The fresh
indices exist because $l\le n$, and the resulting test plane is isotropic with
nonsingular pairing. This proves the assertion for $l\le n$.

For $l>n$ contract with the symplectic volume and identify covectors with
vectors by $\Omega$. The resulting equivariant isometry from degree $l$ to
degree $2n-l$ takes a simple wedge to a wedge of its symplectic perpendicular;
the isometry property is verified in compatible orthonormal frames. It takes
the lower space to the lower space, since $\Lambda_l=\Lambda_{2n-l}$. In degree
$2n$ the lower space is zero.
\end{proof}

\subsection{The growth lemma}\label{ss:growth}

\begin{lemma}[Uniform growth]\label{lem:growth}
Let $1\le l\le2n$, $\eps>0$, $i\ge0$, and let $N\ge1$ be an integer. If
$Y\sim\rho_i$, then
\begin{equation}\label{eq:growth-op}
  \Bigl|\log\bigl\|\bw^l\Aa(a_{-N},Y)|_{\bw^lB}\bigr\|-N\Lambda_l\Bigr|\le\eps N .
\end{equation}
For any $U$-invariant lift of $\rho_i$ to $l$-planes $F\subset B$,
\begin{equation}\label{eq:growth-jac}
  \bigl|\log\Jac\bigl(\Aa(a_{-N},Y)|_F\bigr)+N\Lambda_l\bigr|\le\eps N .
\end{equation}
Each assertion holds outside a set of probability $C_\eps e^{-c_\eps N}$, with
constants independent of $i$, $N$ and the lift, for fixed $\rho$ and its height
bounds. On nested equivariant flags, subtraction gives the corresponding
quotient estimates.

We also use the following forward estimate. Given $X\sim\rho_{i+N}$, choose any
$l$-plane in $B_X$ before an independent uniform shear $s\in[-1,1]$. Then the
logarithmic Jacobian of $a_Nu_s$ on that plane is within $\eps N$ of
$N\Lambda_l$, with the same type of exceptional probability, uniformly in the
distribution of the initial plane.
\end{lemma}

\begin{proof}
\step{A bounded walk.} On the bundle of $l$-planes apply independent steps
$a_1u_s$ with $s$ uniform on $[-2,2]$. Denote this transition operator by $P$.
Total variation denotes the supremum over events. For each $i,N$ start with any
probability measure over $\rho_{i+N}$. The initial plane may depend arbitrarily
on the base point and on $i,N$; it is chosen before the independent steps. The
product after $j$ steps in chronological order, acting on the left, is
\[
  a_ju_{R_j},\qquad R_j=s_1+e^{-2}s_2+\dots+e^{-2(j-1)}s_j .
\]
It satisfies $|R_j|\le R_*=2/(1-e^{-2})$. For $j\ge1$ the density of $R_j$ is at
most $1/4$ and equals $1/4$ on $[-1,1]$, by conditioning on all but the first
summand and using $R_*-2<1$. Translation by $\eta$ changes its distribution by
at most $|\eta|/4$ in total variation. The base point at step $j\le N$ has
distribution $\rho_{i+N-j}$, by $U$-invariance of the base measure. No
invariance of the initial plane distribution has been used.

\step{Occupation away from proper loci.} For any one height $f=f_\cN$ and any
$\delta>0$ there is $L<\infty$ with
\begin{equation}\label{eq:occupation}
  \PP\bigl\{\#\{0\le j<N:\ f(Z_j)>L\}>\delta N\bigr\}\le Ce^{-cN},
\end{equation}
where $Z_j$ denotes the state of the walk. To see this, let $r=\tan\phi$ with
$|r|\le R_*$ and $|\phi|<\pi/2$. Then
\[
  a_mu_r\,(a_mr_{-\phi})^{-1}=
  \begin{pmatrix}\sec\phi&0\\ e^{-2m}\sin\phi&\cos\phi\end{pmatrix}
\]
lies in a fixed compact set. By the local height distortion, iterated a bounded
number of times, and the bounded angular density, we obtain
\[
  P^mf(X)\le C_*\int f(a_mr_\theta X)\,\frac{d\theta}{2\pi}\qquad(m\ge1).
\]
Choose the contraction constant in~\cite[Proposition~2.13(b)]{EMM15} below
$1/(4C_*)$ and then fix an integer $m$ sufficiently large. Thus
$P^mf\le f/4+B_0$. Put $J=f+D$ with $\log(1+\xi)<\delta\log2/2$, $\xi>0$ and
$D\ge1+B_0/\xi$. Then $P^mJ/J\le1+\xi$, and this ratio is at most $1/2$ on
$\{f>L\}$, where $L=4B_0+2D$. The heights are finite almost surely at the
observed times. In one residue class modulo $m$ with $b$ observations, let
$K_b$ count the high ones. Iterating conditional expectations, and taking a
last extra transition of length $m$ beyond the observations, gives
\[
  \EE\bigl[J(Z_{\mathrm{end}})\,2^{K_b}(1+\xi)^{-(b-K_b)}\bigr]\le
  \EE J(Z_{\mathrm{start}}).
\]
The right side is bounded uniformly by~\eqref{eq:heightbound}: the first
observation in each nonempty class has index below~$N$. The extra transition
uses only the pointwise drift, with new independent steps, and requires no
measure at a negative index. Since $J\ge1$, the event $\{K_b>\delta b\}$ has
exponentially small probability in~$b$. Summing over the fixed residue classes
proves~\eqref{eq:occupation}.

\step{Empirical measures conditioned on a deviation.} Write $S_N$ for the sum of
the logarithmic volume increments on the transported plane, and $D_1(Z_j)$ for
the one-step conditional mean. Both the increments and $D_1$ are uniformly
bounded, by compact-step Hodge distortion, and $D_1$ is continuous. If a uniform
exponential deviation bound from $\Lambda_l$ for $S_N/N$ fails at tolerance
$\eps$, then along a sequence $N\to\infty$ of starting distributions there are
one-sided deviations $E_N$ of a fixed sign with $\log(1/\Pr(E_N))=o(N)$.
Consider the probability measures
\[
  \nu_N=\EE\Bigl[\,N^{-1}\sum_{j<N}\delta_{Z_j}\ \Bigm|\ E_N\Bigr].
\]
For each fixed $\delta$ and height, \eqref{eq:occupation} bounds
$\nu_N\{f>L\}$ by $\delta+o(1)$, by dividing the exceptional probability by
$\Pr(E_N)$. The height for the empty locus, properness of the intrinsic
immersion and compactness of the plane fibers give tightness. For each other
locus its height is infinite there and $\{f>L\}$ is open, so every limit gives
that locus mass at most~$\delta$. Let $\delta$ tend to zero separately for each
height; countability of the loci suffices.

The limit $\nu$ along any converging subsequence is stationary. Indeed, both
$h(Z_{j+1})-Ph(Z_j)$, for bounded continuous $h$, and the volume increment
minus $D_1(Z_j)$ are bounded martingale differences under the original
distribution of the walk. For a sum $M_N$ of either type,
$\EE e^{\pm tM_N}\le e^{Ct^2N}$ by conditional convexity for bounded centered
variables. Hence
\[
  \frac{\bigl|\EE[M_N\mid E_N]\bigr|}{N}\le Ct+\frac{\log(1/\Pr(E_N))}{Nt}.
\]
Take first $N\to\infty$ and then $t\downarrow0$. Telescoping and the Feller
property give $\nu P=\nu$. The conditional mean of $S_N/N$ tends along this
subsequence to $\nu(D_1)$. In particular, independence after conditioning was
never used.

\step{Identification on the Grassmannian.} Left multiplication of the $j$-step
product by $u_t$ translates $R_j$ by $e^{-2j}t$. By stationarity the distance
between $(u_t)_*\nu$ and $\nu$ is at most $e^{-2j}|t|/4$ in total variation,
for every $j$. Thus $\nu$ is $U$-invariant, and the one-step formula makes it
$a_1$-invariant too. Average over one unit of diagonal time and over the
central sign. By the classification, countability and the avoidance of proper
loci, this average projects to~$\mu$. The original base measure also projects
to $\mu$, by $a_1$-ergodicity and continuity, as in the proof of
Lemma~\ref{lem:backavg}. These conclusions concern the projection downstairs,
which is sufficient for all the following tests.

At an affine-regular point a simple wedge of the plane either has forward rate
$\Lambda_l$ or lies in $L_l$. The latter event has an $a_1$-invariant indicator
$H$ in $L^2(\nu)$. It is also $U$-invariant modulo $\nu$, since
\[
  \|H\circ u_s-H\|_2=\|H\circ u_{e^{-2j}s}-H\|_2\longrightarrow0 .
\]
Strong continuity here follows by approximation by continuous compactly
supported functions. If the event had positive mass, Fubini's theorem would put
the corresponding simple wedge, for almost every such pair $(X,F)$, in
$I_l(X)$. This contradicts Lemma~\ref{lem:nowedge}. Hence the diagonal
logarithmic volume has integral $\Lambda_l$, by telescoping and bounded
convergence. The logarithmic volume under $u_s$ has mean zero after averaging
in $s$, by the change of variables $(Z,s)\mapsto(u_sZ,-s)$ and invariance.
Consequently $\nu(D_1)=\Lambda_l$, contradicting the one-sided deviation. This
proves exponential concentration for the forward walk on every initial plane
distribution described above.

\step{Return to the deterministic segment.} Use a measurable orthonormal frame
upstairs and apply the walk estimate to the finitely many coordinate
$l$-planes, which give an orthonormal exterior basis. The logarithmic operator
norm of the product lies between their maximal logarithmic volume and that
maximum plus $\tfrac12\log\binom{2n}{l}$. The inverse product has the same
exterior norm, by symplecticity in compatible norms. At the endpoint, the
backward diagonal transport is the inverse product followed by $u_{R_N}$. The
latter has uniformly bounded logarithmic distortion. As the base endpoint has
distribution $\rho_i$, this proves~\eqref{eq:growth-op} after reducing the
tolerance and adjusting constants.

For~\eqref{eq:growth-jac}, start the walk with the given terminal flag
distribution pushed back by $a_{-N}$. This initial distribution is
$U$-invariant, because the diagonal group normalizes~$U$. Thus the endpoint
distribution, including its plane, is exactly the prescribed one. The inverse
logarithmic volume on that plane is the negative of the forward logarithmic
volume. The same bounded shear error proves~\eqref{eq:growth-jac}. This last
transfer requires invariance of the plane distribution.

The forward assertion with a single uniform shear in $[-1,1]$ in the product
$a_Nu_s$ holds because its distribution is dominated by twice that of the walk.
\end{proof}

\begin{remark}[Scope of the random estimate]\label{rem:scope}
It would be false in general to infer the deterministic estimate on arbitrary
prescribed terminal planes. For instance, over the affine measure the bottom
line has backward rate $+\lambda_1$ in the balanced space, opposite to the rate
for a $U$-invariant line. There is also an algebraic reason for using planes.
In dimension four the inverse symplectic tensor in the second exterior power is
invariant and has rate zero, which is below $\Lambda_2$. This tensor is not a
simple wedge.
\end{remark}

\subsection{Individual backward averages}\label{ss:indiv}

\begin{proposition}[Individual backward averages]\label{prop:indiv}
Let $h\in C_c(\cM)$ be real, read downstairs. For $Y\sim\rho_i$ and $\eps>0$,
\[
  \PP\Bigl\{\Bigl|\,N^{-1}\sum_{j=1}^{N}h(a_{-j}Y)-\mu(h)\Bigr|\ge\eps\Bigr\}
  \le Ce^{-cN},
\]
uniformly in~$i$. Thus the backward empirical measures converge downstairs to
$\mu$ almost surely.
\end{proposition}

\begin{proof}
For a bounded continuous function of the base point, the walk argument in the
proof of Lemma~\ref{lem:growth} gives exponential concentration about its
affine mean. Indeed, conditioning on a deviation of subexponential probability
again gives a tight sequence of mean occupation measures. Its limits are
stationary, avoid the proper loci and project to $\mu$ by the argument above,
which contradicts a one-sided deviation. This argument also applies when
$n=0$, using the walk on the base.

Start the walk at $X\sim\rho_{i+N}$. Then $X_k=a_ku_{R_k}X$, and $Y=X_N$ has
distribution $\rho_i$ by $U$-invariance. The points to be tested are
\[
  a_{-(N-k)}Y=u_{T_{k,N}}X_k,\qquad
  T_{k,N}=\sum_{r=1}^{N-k}e^{-2(r-1)}s_{k+r}\qquad(0\le k<N).
\]
Already $T_{N-1,N}=s_N$, so discarding this shear throughout the sum would have
no small-error justification.

Fix $b_0$ so large that truncating $T_{k,N}$ to its first $b_0$ summands changes
$h$ by at most $\eps/4$ when $k\le N-b_0$. Indeed, the omitted size is at most
$R_*e^{-2b_0}$, and $\|h\circ u_t-h\|_\infty\to0$ as $t\to0$ by compact
support. Write $T_k$ for the truncation. Conditional on the first $k$ steps, the
mean of $h(u_{T_k}X_k)$ is
\[
  h_0(X_k),\qquad h_0(x)=\EE\,h(u_{R_{b_0}}x).
\]
For each residue class of $k$ modulo $b_0$, the differences
$h(u_{T_k}X_k)-h_0(X_k)$ form bounded martingale differences, since each term is
known by the start of the next block. The probability that the absolute sum
over all classes exceeds $\eps N/4$ is $O(e^{-cN})$, by the bounded exponential
estimate in each class at threshold $\eps N/(4b_0)$ and a union bound. The
final incomplete terms cost at most $2b_0\|h\|_\infty$.

Now $h_0$ is bounded and continuous, and it has integral $\mu(h)$ under every
stationary base measure avoiding the proper loci, by $U$-invariance of~$\mu$.
Apply the concentration just proved to $h_0$ with tolerance $\eps/4$. Adding
the three errors and absorbing bounded $N$ in the constant gives the assertion.
For the almost sure statement use summability and a countable
convergence-determining family of test functions; the limiting measure has mass
one.
\end{proof}

\begin{corollary}[Backward genericity of labels]\label{cor:labels}
For the uniform lift of Section~\ref{ss:setup}, almost every point of almost
every label is backward generic downstairs: its backward empirical measures
converge to~$\mu$. Consequently the projected backward averages of almost every
label converge to $\mu$ along all real times.
\end{corollary}

\begin{proof}
The first assertion follows from Proposition~\ref{prop:indiv} by
disintegration. For continuous time use the test function
$\int_0^1h(a_t\,\cdot\,)\,dt$ and a bounded endpoint error. The second assertion
follows by dominated convergence.
\end{proof}

We emphasize that Corollary~\ref{cor:labels} gives no uniform control over
arbitrary conditional labels, or over the two conditional profiles in the
matching argument of Section~\ref{sec:matching}.
% ---------- sec05 ----------
\section{Transport of the flags}\label{sec:flags}

Throughout this section $\rho$ is as in Section~\ref{sec:uniform}, and we use
the following notation for a backward orbit segment.

\begin{convention}\label{conv:segment}
We write $Y=(X,Y_2)$ for a terminal point and
\[
  Z_j=a_{-j}Y=(x,y),\qquad T=A(a_j,Z_j),\qquad d=e^{-j},
\]
where $T$ is read in two marked charts. Thus $X=Tx/d$ and $Y_2=dTy$. Components
along the tautological plane refer to the flat rows, including their relative
coordinates. We use Hodge norms in absolute cohomology and independent
Euclidean norms on the labelled kernel.
\end{convention}

\subsection{Relative norms}\label{ss:relnorms}

For estimates one can work in the entire relative bundle. We use the harmonic
splitting obtained by integrating the harmonic representative over relative
paths. In this splitting the transport is triangular:
\[
  (v,z)\longmapsto(\Aa v,\ z+Cv).
\]
For the tangent subbundle the relative kernel is the fixed subspace $K$ of the
full kernel. In compact charts the estimates for the ambient bundle restrict to
the tangent bundle, with comparisons uniform on compact sets.

\begin{lemma}[Shear bound]\label{lem:shear}
Put $r_Z=\min(1,\sys Z)/100$. For $g\in\SL$,
\begin{equation}\label{eq:shear}
  \|C(g,Z)\|\ll\|g\|\,\bigl(r_Z^{-1}+r_{gZ}^{-1}\bigr)\,r_{gZ}^{-1}.
\end{equation}
Consequently, between two compact sets the whole relative transport and its
inverse for diagonal time $\pm h$ are $O(e^h)$; for bounded $g$ the norm of $C$
is $O(r_Z^{-2})$; and the one-step logarithmic norms and inverse logarithmic
norms have uniform exponential tails under the measures~$\rho_s$.
\end{lemma}

\begin{proof}
There are disjoint embedded cone disks of radius $10r_Z$ at the zeros, and
embedded flat disks of radius $r_Z$ at distance at least $2r_Z$ from them.
Indeed, an essential loop shorter than the systole would give a closed geodesic
meeting a zero, or a regular closed geodesic with a cylinder boundary containing
a saddle connection no longer than the loop. In the universal cover the cone
disks develop without identifications, by uniqueness of geodesics in the
nonpositively curved metric, up to meeting another lifted zero. The distance
between distinct lifted zeros is bounded below by the systole. Packing disjoint
small disks along a minimizing geodesic bounds the diameter by $O(r_Z^{-1})$.

A harmonic form of unit Hodge norm has flat sup norm $O(r_Z^{-1})$ outside the
disks of radius $2r_Z$, by the mean value estimate. In a cone disk of radius
$10r_Z$ use the conformal root coordinate. The primitive of the form normalized
at the zero is bounded on the concentric disk of radius $5r_Z$ by interior
harmonic estimates, since energy is conformally invariant in dimension two.
Subtract the differential of this primitive times a smooth radial cutoff equal
to one up to radius $2r_Z$ and zero from radius $5r_Z$, with gradient
$O(r_Z^{-1})$. This preserves the relative periods, since the function
subtracted has value zero at each marked point. The new representative has sup
norm $O(r_Z^{-1})$ everywhere.

Evaluate the difference between the transported representative and the
corresponding representative of its new absolute class on paths joining one
zero to the others at $gZ$. Their lengths are $O(r_{gZ}^{-1})$, their preimage
lengths are $O(\|g\|r_{gZ}^{-1})$, and the transported absolute class has Hodge
norm at most $\|g\|$. This gives~\eqref{eq:shear} and the compact endpoint
assertion. For bounded $g$ it gives $O(r_Z^{-2})$ by comparison of systoles, so
that the one-step logarithmic norms have uniform exponential tails
by~\eqref{eq:sysmoment}.
\end{proof}

\subsection{Canonical flags}\label{ss:canonical}

\begin{proposition}[Canonical flags and lifts]\label{prop:flags}
There are measurable planes $F_i\subset B$ of dimension $i$, $0\le i\le2n$,
defined $\rho$-almost everywhere, forming a $U$-equivariant flag with the
following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item Any $U$-invariant lift of $\rho$ to complete flags of $B$ equals
$(F_i)$ almost surely, and $F_i^{\perp_B}=F_{2n-i}$. The flags at negative times
are the flat transports of these flags.
\item The backward volume on $F_i$ over time $j$ is $\exp(-j\Lambda_i+o(j))$,
and the backward operator norm on $F_i$ is at most $\exp(-j\lambda_i+o(j))$,
almost surely. The corresponding estimates with any fixed positive slack have
exponentially small exceptional probabilities, uniformly over the earlier
measures~$\rho_s$.
\item Put $E_i=F_i$ for $i\le n$; in particular $E_n$ is Lagrangian. For
$n>0$ every $v\in E_n$ has a unique lift to $V$ that decays in backward time.
These lifts form $U$-equivariant planes $\Eh_i\subset V$ over $E_i$.
\end{enumerate}
\end{proposition}

\begin{proof}
Obtain a $U$-invariant measure on complete flags of $B$ over $\rho$ by averaging
over intervals and using compactness of the fibers. By Lemma~\ref{lem:growth}
the plane of dimension $i$ in any such lift has backward volume
$\exp(-j\Lambda_i+o(j))$ almost surely. The singular values $s_i$ of backward
transport in increasing order satisfy $\log s_i=-j\lambda_i+o(j)$, by the same
lemma and symplectic duality. In a singular basis the angle of the $i$th wedge
to the least expanded wedge tends to zero for $0<i<2n$, since the next singular
value of the exterior map is larger by a factor
$\exp((\lambda_i-\lambda_{i+1})j+o(j))$, and $\lambda_i>\lambda_{i+1}$ by
Theorem~\ref{thm:simple}. Consequently any two lifts coupled over the same
point agree almost surely. Denote the resulting measurable planes by $F_i$, and
put $F_0=0$. Uniqueness also gives $F_i^{\perp_B}=F_{2n-i}$, by taking the
orthogonal flag, and shows that the flags at negative times are the flat
transports of these flags. On $F_i$ the backward operator norm is at most
$\exp(-j\lambda_i+o(j))$, by dividing the volume by the least $(i-1)$-volume.
This proves (i) and~(ii).

For (iii), let $n>0$. The backward decaying lift of $v\in E_n$ has ambient
kernel coordinate
\begin{equation}\label{eq:liftseries}
  -\sum_{l\ge0}C(a_{-1},Z_l)\,\Aa(a_{-l},Y)\,v ,
\end{equation}
because the kernel is fixed. For $0<\beta<\lambda_n/2$, under each earlier
measure the shear and absolute flag estimates give
\[
  \|C(a_{-1},Z_{j+l})\|\le e^{\beta l},\qquad
  \|\Aa(a_{-l},Z_j)|_{E_n}\|\le e^{-(\lambda_n-\beta)l}
\]
simultaneously for $l\ge L$, outside mass $O(e^{-cL})$, uniformly in~$j$. The
operator tail of the series started at $Z_j$ is therefore
$O(e^{-(\lambda_n-2\beta)L})$. The entire lift has norm at most
$C_\xi e^{\xi L}$ outside mass $O_\xi(e^{-c_\xi L})$, for any $\xi>0$: cut the
sum after $\lfloor\xi L/3\rfloor$ terms, bounding each earlier shear and
absolute prefix by $e^{\xi L/3}$ by the shear tails and Hodge distortion,
respectively.

The lift belongs to $V$ even if the harmonic splitting does not preserve~$V$.
At arbitrarily late compact returns, which exist by
Corollary~\ref{cor:labels}, lift the decaying absolute vector into $V$ by
uniformly bounded local right inverses. Its difference from the transported
series lift belongs to the kernel and tends to zero. Transporting back fixes
this difference, proving membership by closedness. Backward contraction
characterizes the lifts over $E_i$, so they are $U$-equivariant, by conjugation
to bounded steps and the almost sure subexponential systole loss
from~\eqref{eq:sysmoment}.
\end{proof}

Time reversal over $\mu$ gives the lower-unipotent-equivariant forward
contracting lift, which we denote by~$\Eh^-$.

\begin{convention}\label{conv:empirical}
Throughout, an \emph{empirical limit} is a limit of averaged measures.
Restrictions have limits dominated by these same limits when their original
mass is retained. More generally a fixed domination constant passes to limits,
by testing nonnegative continuous functions.
\end{convention}

\subsection{Exterior norms in the relative extension}\label{ss:extrel}

Here and below $\pi^{-1}B$ denotes the preimage in~$V$. There is an exact way to
work with the actual number of relative coordinates even if the ambient harmonic
splitting does not preserve~$V$. Let $\Kall$ be the full relative kernel. In
that splitting the map
\[
  J_Z\colon V_Z\longrightarrow V_{\mathrm a,Z}\oplus K,\qquad
  (v,z)\longmapsto(v,\pr_Kz)
\]
is an isomorphism. Its kernel is zero, since a vector of $V$ with $v=0$ already
has $z\in K$, and the dimensions agree. The projection in $\Kall$ is orthogonal
in a fixed labelled Euclidean norm and commutes with kernel transport. The
induced cocycle is exactly
\[
  J_{gZ}\,A(g,Z)\,J_Z^{-1}=
  \begin{pmatrix}\Aa(g,Z)&0\\ \pr_KC(g,Z)&I_K\end{pmatrix}.
\]
The norm obtained from $J_Z$, which we call the \emph{$J$ norm}, is equivalent
to the ambient norm on compact sets. We need no bound for $J_Z^{-1}$ off compact
sets.

Let $r=\dim K$ and set
\[
  M_i=\max_{\substack{0\le b\le2n\\ 0\le i-b\le r}}\Lambda_b\qquad(0\le i\le2n+r).
\]

\begin{lemma}[Relative exterior norms]\label{lem:extrel}
Assume \eqref{eq:sysmoment} and \eqref{eq:heightbound}. In the $J$ norms, the
logarithmic exterior operator norm of the transport on $\pi^{-1}B$ in degree $i$
over a segment of length $j$ differs from $jM_i$ by at most $\eps j$, outside
probability $C_\eps e^{-c_\eps j}$. This holds in either direction for the
segment from $Z_{p+j}$ to $Z_p$, uniformly in $p\ge0$. The same estimate holds,
with changed constants and arbitrarily small extra slack, on compact endpoint
restrictions in the original norms.
\end{lemma}

\begin{proof}
Split the exterior power according to the number $b$ of absolute slots. The
diagonal blocks are $\bw^b\Aa|_B$ tensored with the identity on $\bw^{i-b}K$.
Off-diagonal blocks can only decrease $b$. For any $\gamma>0$, simultaneously on
all integer subintervals of length $t\le j$ and in all these degrees, the
absolute logarithmic exterior norms differ from $t\Lambda_b$ by at most
$\gamma j$, outside exponentially small probability in~$j$. For lengths larger
than a sufficiently small fixed multiple of $j$, use Lemma~\ref{lem:growth}, the
equality of inverse exterior operator norms and a union bound over $O(j^2)$
intervals. For shorter lengths use Hodge distortion. In degree zero the norm is
one. All one-step logarithmic exterior norms of the extension and of its
inverse are at most $\gamma j$, with the same type of exception, by
Lemma~\ref{lem:shear}.

A term in the block expansion of a long product uses at most $i$ off-diagonal
steps and at most $i+1$ diagonal segments. The logarithmic norm of this term is
at most $jM_i+(2i+1)\gamma j$, using $M_i\ge0$. There are at most $C_i(1+j)^i$
terms, by the time choices and the decreasing slot counts. This gives the upper
estimate by taking $\gamma$ small. For the lower estimate compress to a diagonal
block attaining the maximum. It is the product of just its diagonal factors,
since a lost absolute slot cannot return. This proves the assertion, including
when $B$ or $K$ is zero.
\end{proof}

We record several consequences.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $M_1<1$ when $\pi^{-1}B$ is nonzero. Thus $dT$ on $\pi^{-1}B$ tends to
zero in probability at compact hits.

\item Under the affine measure, the one-step logarithmic bounds imply the
multiplicative ergodic theorem in both relative norms. Their growth rates agree
at regular points, by recurrence to a compact set where the norms are uniformly
equivalent. The triangular cocycle adds precisely $r$ zero exponents. In
particular $M_i$ is the sum of the largest $i$ exponents on the preimage
of~$B$. The finite segment estimates of Lemma~\ref{lem:extrel} did not use
invariance of the singular base measure under diagonal time.

\item The same exterior estimate applies to the preimage of $B$ in the entire
relative bundle with its harmonic splitting: simply use $\Kall$ instead of $K$
in the block proof and in the maximum. In degree one the resulting exponent is
strictly below one whenever this space is nonzero.
\end{enumerate}

\begin{lemma}[Contraction on $y^\perp$]\label{lem:yperp}
Uniformly in $j$ there are constants $C,c,\delta>0$ such that, at $Z_j=(x,y)$,
\begin{equation}\label{eq:yperp}
  e^{-l}\,\bigl\|A(a_{-l},Z_j)|_{y^\perp}\bigr\|\le Ce^{-\delta l}\qquad(l\ge1)
\end{equation}
in the ambient harmonic norm, outside mass $Ce^{-cl}$ for each integer~$l$.
Summation gives the simultaneous assertion for all sufficiently large $l$
almost surely, and uniform control after arbitrarily small loss.
\end{lemma}

\begin{proof}
At $Z_j$ the space $y^\perp\subset V$ lies in the sum of the preimage of $B$ in
the entire relative bundle and $\R y$. The actual row $y$ has harmonic norm one
and transports backwards to $e^{-l}$ times the new second row. Apply
consequence~(3) above.
\end{proof}

\subsection{What is constant on a horizontal component}\label{ss:constant}

At a fixed second row $y$ it is convenient to retain the planes
\[
  P_i^{\mathrm a}=\R\pi y+F_i\quad(0\le i\le2n),\qquad
  P_i^{\mathrm r}=\R y+\Eh_i\quad(0\le i\le n).
\]
They encode the flags modulo the second row. We use globally marked periods on a
connected marked cover. A \emph{component} means a connected component of the
fiber of the second row on this cover.

\begin{lemma}[Comparison in the second row]\label{lem:secondrow}
There is a conull set on which the planes $P_i^{\mathrm a}$ and $P_i^{\mathrm r}$
agree for every two centers on a common component. More generally, they agree
if a diagonal move first brings the second center onto that component. The
comparison is by flat transport, with arbitrary finite diagonal time.
\end{lemma}

\begin{proof}
Work on a countable compact exhaustion and take the almost sure bounds above,
simultaneously for rational positive slacks, at all large integer returns to
each compact set. Include \eqref{eq:yperp} and backward genericity. These are
restrictions on single points, so the argument also applies to singular
couplings.

Let the second center be $a_sZ'$ with $Z'$ on the component of $Z$. Join $Z$ to
$Z'$ there by a path. Its developed displacements form a bounded subset
of~$y^\perp$. At arbitrarily late backward integer returns $l$ of $Z$ to one
compact set, \eqref{eq:yperp} sends the whole path inside one enlarged return
chart with the same flat matrix $T=A(a_{-l},Z)$. Indeed, its developed
first-row displacements are $e^{-l}Tw$ and its second row is fixed. By local
inversion, a first exit would still lie inside the chart. A finite chart cover
gives a uniform margin, with the appropriate sheet chosen at each return.
Applying $a_s$ at that end also keeps the endpoints in a compact set, depending
on~$s$. Thus the estimates at the second original center apply with the same
matrix in the common marking, up to bounded endpoint comparisons. No regularity
at $Z'$ is required.

For $k=i+1$ let $\Gamma_h$ be the sum of the first $h$ entries of
\[
  1,\ \lambda_1,\dots,\lambda_n,\ \underbrace{0,\dots,0}_{r'},\
  \lambda_{n+1},\dots,\lambda_{2n},\ -1,
\]
with $r'=0$ in the absolute calculation and $r'=\dim K$ in the relative one, and
$\Gamma_0=0$. Let $m_h$ be the least $h$-volume of $T$, in fixed starting and
compact return norms. Then
\[
  m_h\ge e^{-\Gamma_hl-o(l)}\quad(h=k-1,k,k+1),\qquad
  \Jac\bigl(T|_{P_i^{\mathrm a,\mathrm r}}\bigr)\le e^{-\Gamma_kl+o(l)}
\]
on both planes of the indicated type. The first bound follows by taking the
inverse exterior norm, splitting off the actual row pair with factors
$e^{\pm l}$ and using the preceding balanced estimates. The second follows by
adjoining the contracting row to the flag. At the return the lift contributes
at most $e^{o(l)}$ by the slope estimate, and all compact endpoint splittings
are uniformly conditioned.

For $i=0$ the claim is immediate. Otherwise
$2\Gamma_k-\Gamma_{k-1}-\Gamma_{k+1}>0$. Since the second smallest singular
value of $\bw^kT$ is $m_{k-1}m_{k+1}/m_k$, the two unit wedges approach the same
least singular line. Their starting planes therefore coincide.
\end{proof}

On a convex slice at fixed $y$ the projected flags are thus measurable functions
of $y$ almost surely, by disintegration. The actual representatives are
recovered by $v\mapsto v-\Omega(x,v)y$ and its absolute analogue. They can
still depend on the first row.

\subsection{The last quotient}\label{ss:lastquotient}

Fix $1\le k\le2n$ and let
\[
  F=F_k,\qquad G=F_{k-1},\qquad P=F^\perp\ \text{in }\Va .
\]
On each earlier patch choose a flat Euclidean norm on $F/G$ by the orthogonal
representative in~$F$. At the terminal end use the norm of the projected
quotient $\bar F/\bar G$ in $(\pi Y_2)^\perp/\R\pi Y_2$ in a fixed flat chart.
This latter norm depends only on the second row and the projected flags. It is
uniformly comparable to the ordinary quotient norm on compact boxes. Outside the
working terminal chart use a measurable bounded comparison with Hodge norms.
With subscripts $j$ at the earlier end (so that $F_j,G_j$, in this time-indexed
notation, have dimensions $k$ and $k-1$), put
\begin{equation}\label{eq:bj}
  b_j=\bigl\|\Ta\colon F_j/G_j\longrightarrow F_Y/G_Y\bigr\|,\qquad D_j=d\,b_j .
\end{equation}
Then $\log b_j=\lambda_kj+o_{\PP}(j)$ on compact hits, and both $D_j$ and
$d/b_j$ tend to zero.

Fix an earlier unit quotient frame $v_j$, and let $q_j$ be the multiple of the
pullback of the chosen terminal orthogonal representative whose earlier
quotient is~$v_j$. Thus $q_j\in v_j+G_j$, and $\Ta q_j$ is a signed multiple
$\pm b_j$ of the terminal representative. The terminal choice is fixed for each
$Y$ independently of $j$, using the actual $F_Y$ to lift from the projected
quotient.

\subsection{Transport to an intermediate time}\label{ss:prefix}

There is a direct bound on a pulled-back terminal splitting at every prefix of
its path. In this subsection an earlier point is $Z_j=a_{-j}Y$, and $T_l$
denotes transport from $Z_j$ to $Z_{j-l}$, $0\le l\le j$. We use two exact
sequences $0\to B_0\to B_*\to B_1\to0$ of flatly transported spaces:
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
 & $B_0$ & $B_*$ & $B_1$ & $\chi$\\
\midrule
absolute & $G$ & $F$ & $F/G$ & $\lambda_k$\\
relative & $\pi^{-1}(E_n+\R\pi y)$ & $y^\perp\subset V$ & $E_n^*$ & $-\lambda_n$\\
\bottomrule
\end{tabular}
\end{center}
The first row is for $k\ge2$ and the second for $n>0$. All preimages in the
second row are in the tangent space. The quotient there is pairing with $E_n$,
with the dual Hodge norm; the exact sequence exists since $E_n$ is Lagrangian
in~$B$. Relative spaces carry the $J$ metric of Section~\ref{ss:extrel}. There
is a continuous right inverse of norm one in the given flag and metric data,
the \emph{reference inverse} $\sigma$: in the relative case take the Hodge
minimum norm absolute inverse and zero kernel coordinate in~$J$. This
convention is important when the harmonic representative itself is not tangent.
The quotient maps have norm at most one.

\begin{lemma}[Prefix estimate]\label{lem:prefix}
Take a terminal right inverse $\sigma_*$ of norm at most $M$ in the indicated
metrics. With bars denoting quotient actions, put
\[
  S^{[j]}=T_j^{-1}\,\sigma_*\,\bar T_j .
\]
There are $p>0$ and $C_M<\infty$ such that
\begin{equation}\label{eq:prefix-moment}
  \sup_{j\ge0}\EE_\rho\,\|S^{[j]}\|^p\le C_M .
\end{equation}
For every $\eps>0$ and $1\le R\le j$,
\begin{equation}\label{eq:prefix}
  \PP_\rho\bigl\{\|T_RS^{[j]}\|>e^{(\chi+\eps)R}\bigr\}\le
  C_{\eps,M}\,e^{-c_\eps R}.
\end{equation}
The estimates are uniform over bounded terminal choices. One may impose a
terminal cutoff by replacing the inverse off the cutoff by the reference
inverse; no moment of the uncut choice is assumed.
\end{lemma}

\begin{proof}
Telescope the splittings $T_l^{-1}\sigma_{j-l}\bar T_l$, using $\sigma_*$ for
the very last choice. At $j=0$ use the given bound directly. Writing $\tau_l$
for the next one-step transport, each increment has norm at most
\[
  \Delta_l=\bigl\|T_l^{-1}|_{B_0}\bigr\|\ \|\bar T_l\|\
  \bigl\|\tau_l^{-1}\sigma_{j-l-1}\bar\tau_l-\sigma_{j-l}\bigr\|,
  \qquad0\le l<j,
\]
because the last difference takes values in~$B_0$. We claim that for some fixed
$a,b>0$,
\begin{equation}\label{eq:Deltal}
  \PP_\rho\{\Delta_l>C_Me^{-al}\}\le C_Me^{-bl}.
\end{equation}
In the absolute case the exponents bounding the first two factors are
$-\lambda_{k-1}$ and $\lambda_k$, up to arbitrary slack, by
Proposition~\ref{prop:flags}. In the relative case they are zero and
$-\lambda_n$, up to arbitrary slack. For the latter bound take the dual of the
backward map on~$E_n$. For the former, use the triangular formula in $J$: while
moving backwards $l$ steps, all prefixes on $E_n$ have norm at most
$e^{\eta l}$ except on exponentially small mass (for short prefixes of length
at most $\eta l$ use the Hodge bound, and for the rest sum the uniform backward
contraction estimates); the $y$ component contracts and is harmonic; and each
one-step shear in this interval has norm at most $e^{\eta l}$ with the same
type of exception. The kernel sum thus costs at most $C(1+l)e^{2\eta l}$, with
$\eta>0$ arbitrarily small. The last factor in $\Delta_l$ has uniform
exponential logarithmic tails by the one-step estimate, including at the final
step. This proves~\eqref{eq:Deltal}.

The bad events contribute small fractional moments. For some $p_0>0$ and
$A<\infty$ we have $\EE\Delta_l^{p_0}\le C_Me^{Al}$. Indeed, an inverse on a
segment of length $l$ has $J$ norm at most $Cr_{Z_{j-l}}^{-2}e^{3l}$ by
Lemma~\ref{lem:shear}, quotient norms are at most $e^l$, and the single step has
the same polynomial bound in the corresponding inverse systole; use
Cauchy--Schwarz and \eqref{eq:sysmoment} with $p_0$ sufficiently small. On the
bad event, H\"older's inequality bounds the $p$-moment by a constant times
$\exp((Ap/p_0-b(1-p/p_0))l)$. Choose $0<p\le1$ with $p<p_0$ making this exponent
negative. The good event contributes at most $C_M^pe^{-apl}$. Subadditivity of
the $p$th power and summation prove~\eqref{eq:prefix-moment}.

For a cut at $R$ there is an exact identity
\[
  T_RS^{[j]}=S^{[j-R]}\bar T_R ,
\]
where the shorter pullback has the same endpoint choice and starts at
$Z_{j-R}$. The quotient factor is at most $e^{(\chi+\eps/2)R}$, with
exponential exceptions. The other factor exceeds $e^{\eps R/2}$ with
probability at most $C_Me^{-p\eps R/2}$, by~\eqref{eq:prefix-moment}. No
independence at the cut was used.
\end{proof}

\begin{corollary}\label{cor:qj}
On compact terminal hits the chosen representative gives a splitting of bounded
Hodge norm. In the absolute case, $q_j$ is tight on compact earlier hits, and
for every $\eps>0$
\[
  \|T_Rq_j\|\ll e^{(\lambda_k+\eps)R}
\]
outside exponentially small mass in $R\le j$. For $k=1$ the splitting is unique.
Moreover, on restrictions of arbitrarily high probability,
\begin{equation}\label{eq:FYGY}
  b_j\,\bigl\|\Ta^{-1}|_{F_Y}\bigr\|\ll1,\qquad
  b_j\,\bigl\|\Ta^{-1}|_{G_Y}\bigr\|=o(1)\qquad(j\to\infty).
\end{equation}
These probability bounds precede conditioning on any particular matrix.
\end{corollary}

\begin{proof}
The first assertions follow from Lemma~\ref{lem:prefix}. For
\eqref{eq:FYGY}, the backward norm on $G_Y$ is at most
$\exp(-j\lambda_{k-1}+o_{\PP}(j))$ for $k>1$, by the volume bound divided by the
least $(k-2)$-volume. Use the gap $\lambda_{k-1}>\lambda_k$ for the second
estimate, and adjoin the fixed terminal representative for the first.
\end{proof}
% ---------- sec06 ----------
\section{A two-interval estimate on horocycle chords}\label{sec:twointerval}

We use the forward estimate of Lemma~\ref{lem:growth} twice, choosing the input
before the shear on each interval. All norms in this section are Hodge norms.
Put
\[
  2\le k\le2n,\qquad l=k-1,\qquad F=F_k,\qquad G=F_l,\qquad
  \gamma=\lambda_1-\lambda_k,\qquad g=\lambda_l-\lambda_k .
\]
Thus $\gamma<2$ and $g>0$. On the horocycle chord starting at $Z$ we use flat
transport by $u_s$ to regard $F$ and $G$ as fixed. Define
\[
  T_r(s)=\Aa(a_ru_s,Z)|_B,\qquad T_r^{[b]}(s)=\bw^bT_r(s).
\]
Fix a \emph{loss exponent} $D_{\mathrm{loss}}$ with $\gamma<D_{\mathrm{loss}}<2$,
and write $R=Lm$ for an integer $L\ge2$ fixed independently of $m$ and~$j$. The
choice of a sufficiently large $L$ will enter only in the upper bound used in
Section~\ref{ss:compare}.

\begin{proposition}[Two-interval estimate]\label{prop:twointerval}
Let $j\ge R$ and $Z\sim\rho_j$. Except on a set of mass $Ce^{-cm}$, the
following holds simultaneously for all affine inputs $W(s)=v+sw$ in $\bw^lF$
with $\|v\|+\|w\|=1$:
\begin{equation}\label{eq:twointerval}
  \Bigl|\bigl\{s\in[-1,1]:\ \|T_R^{[l]}(s)W(s)\|<
  e^{\Lambda_lR-D_{\mathrm{loss}}m}\bigr\}\Bigr|\le Ce^{-cm}.
\end{equation}
Here bars on parameter sets denote length. The constants may depend on $L$,
$D_{\mathrm{loss}}$, $k$ and the original height bounds. For fixed $m$ the
conclusion, with the same weak upper bound on length, is closed under
convergence of the starting point and its $k$-plane.
\end{proposition}

\begin{proof}
First let the normalized pencil be any measurable function of the starting
flagged point. Choose independently $b$ uniform on $[-2,2]$ and $t$ uniform on
$[-1,1]$, and put $s=b+e^{-2m}t$. Its density is $1/4$ on $[-1,1]$. We have
\[
  a_Ru_s=a_{R-m}\,u_t\,a_m\,u_b .
\]
For $0<r\le1/4$ the set of $b$ with $\|v+bw\|\le r$ has diameter at most $8r$.
In fact one such $b$ gives $1\le r+3\|w\|$, and subtraction at two such
parameters gives the bound. Discard the parameters with
$\|W(b)\|\le e^{-\eps m}$.

\step{The first interval.} The distribution of $u_bZ$, with its flag, is the
original flagged distribution~$\rho_j$. Over the next $m$ units of time the
$k$-volume on $F$ is at least $e^{(\Lambda_k-\eps)m}$ and the operator norm on
$B$ is at most $e^{(\lambda_1+\eps)m}$, outside mass $O(e^{-c_\eps m})$: use the
inverse estimates at $\rho_{j-m}$, flag equivariance and symplecticity. The
least $(k-1)$-volume on $F$ is the $k$-volume divided by the largest
singular value on~$F$. Including the bounded initial shear we get
\[
  \mathsf V=T_m^{[l]}(b)\,W(b),\qquad
  \|\mathsf V\|\gg e^{(\Lambda_l-\gamma-3\eps)m}.
\]

\step{The second interval.} Crucially, $\mathsf V$ is simple and is chosen
before~$t$. The intermediate base point has distribution $\rho_{j-m}$. Apply the
single-shear forward estimate of Lemma~\ref{lem:growth} with length $R-m$,
starting there with the plane of~$\mathsf V$. (Define an arbitrary auxiliary
plane on a zero input, and use the unrestricted distribution before subtracting
any exceptions.) Thus, with exponential exceptions,
\[
  \|T_R^{[l]}(s)W(b)\|\ge e^{(\Lambda_l-\eps)(R-m)}\|\mathsf V\|\gg
  e^{\Lambda_lR-\gamma m-\eps(R+2m)} .
\]
There is no independence requirement between $\mathsf V$ and the intermediate
base point. Using $W(s)$ at that stage would introduce a dependence on~$t$.

\step{The difference.} For the difference $W(s)-W(b)$ use the full exterior
operator bound at $u_sZ$, again by invariance of the base measure and the
inverse estimate at $\rho_{j-R}$. The error is at most
$Ce^{(\Lambda_l+\eps)R-2m}$. Choose
\[
  \eps(L+2)<\tfrac13\min\bigl(D_{\mathrm{loss}}-\gamma,\ 2-D_{\mathrm{loss}}\bigr).
\]
This proves the integrated bound for the tested pencil.

\step{Simultaneity.} In measurable orthonormal frames take a countable dense
family of normalized pairs $(v,w)$. At fixed $Z$ the exceptional length is lower
semicontinuous in the pair, by strict inequality and Fatou's lemma. For any
finite initial list the maximizing index, with ties decided in order, is a
measurable choice made before both shears. The integrated bound is uniform in
that list. Monotone convergence and Markov's inequality give the asserted
simultaneous bound, after reducing~$c$.

\step{Closedness.} In local continuous frames for the varying plane, the same
Fatou argument applies also in the center and the plane, since a finite cocycle
transport is continuous in bundle charts. One can work on local covers to deal
with orbifold points.
\end{proof}
% ---------- sec07 ----------
\section{Horizontal disintegration and the relative stabilizer}\label{sec:leaves}

We work on the smooth finite cover for the horizontal calculations. We use a
countable atlas and, for disintegration, a connected marked covering with
globally defined period rows, for example a universal cover. Measures are
lifted by counting sheets. Deck matrices form a countable system. Local charts
below are restrictions of conical period charts, and we use compact inner
patches with room for the enlargement described next.

\begin{convention}[Continuation rule]\label{conv:continuation}
If a straight segment, or another prescribed path, in a starting chart has
developed images strictly inside the enlarged terminal chart with the original
flat matrix, then it stays in that chart with this matrix. Otherwise, follow
the path to its first exit, using the inverse chart on the closed inner region.
This also works in the cone when straight interpolation leaves the area-one
locus.
\end{convention}

\subsection{Complete leaves}\label{ss:complete}

In the marked cover the row tangent space is the same vector space $V$
throughout, by flatness. Recall that a \emph{component} is a connected
component of a fiber of the second row.

\begin{lemma}[Complete leaves]\label{lem:complete}
For almost every point $p=(x,y)$ of the marked cover there is an injective local
homeomorphism
\[
  \Phi\colon y^\perp\longrightarrow\{\text{fiber of the second row through }p\},
  \qquad\Phi(0)=p,
\]
whose developed rows are exactly $(x+w,y)$, and whose image is the component
of~$p$. The set of points with this property is a Borel union of entire
components, and the evaluation map $(p,w)\mapsto\Phi_p(w)$ on it is Borel.
\end{lemma}

We call such components \emph{complete}.

\begin{proof}
Fix a center $p=(x,y)$ satisfying \eqref{eq:yperp} eventually and having
arbitrarily late compact returns downstairs. These conditions hold almost
surely, by summability on a compact exhaustion and uniform tightness. Choose a
sequence of integer returns $l\to\infty$ to a single compact set, and lift its
finitely many return charts to the corresponding sheets. Their margins in the
local flat norms are uniform.

For any fixed $R$, take one such return so late that for all $w\in y^\perp$ of
norm less than $R$ the displaced first row at the return, in its chart,
\[
  x_l+e^{-l}A(a_{-l},p)\,w ,
\]
is inside that margin. The second row is unchanged and the area remains one.
Invert the local chart there and apply the lifted forward flow for time~$l$.
This gives a continuous map $\Phi_R$ of the whole open ball, taking zero to
$p$, whose developed rows are exactly $(x+w,y)$; use inverse paths of the
diagonal isotopy for the two lifts. Any two such maps agree on the smaller
ball, since coincidence is closed by the Hausdorff property, open by local
injectivity of periods, and holds at zero. Gluing over integer radii gives an
injective local homeomorphism $\Phi$ into the fiber.

Its image is closed in the fiber as well. If $\Phi(w_m)\to p'$, continuity of
periods forces $w_m\to x(p')-x$, so continuity of $\Phi$ gives
$p'=\Phi(x(p')-x)$. Connectedness now identifies the image with exactly the
component of~$p$. This last argument uses convergence of the points first;
periods alone cannot separate different sheets.

For measurability, the domain of straight continuation through time one in
$(p,w)$, $w\in y(p)^\perp$, is open with continuous endpoint, by covering a
successful path by finitely many inverse charts. Requiring this domain to
contain the whole closed ball of radius $m$ over $p$ is an open condition
in~$p$, by compactness in a local trivialization. Intersect over positive
integers~$m$. Conversely, continuation of all these segments gives the same
global inverse by the open and closed argument. Thus completeness defines a
Borel union of entire components, and the evaluation map on it is Borel. No
genericity assumption on the translated point is needed for existence.
\end{proof}

\subsection{Relative translations and the stabilizer}\label{ss:stabilizer}

Write $R_w$ for translation of the first row by $w\in K$. On complete fibers
this is a genuine action, commuting with $U$ and satisfying
\[
  a_sR_wa_{-s}=R_{e^sw}.
\]
These identities follow by continuation of horizontal paths. The maps $R_w$
preserve the complete locus. The action is continuous in the parameter, and
locally continuous in the surface for each finite path on its domain, by finite
chart continuation. The uniform lift of $\mu$ is invariant under $R_w$, since
this partial flow has full domain almost surely and preserves affine volume in
marked charts, with inverse~$R_{-w}$.

From now on we discard the labels that project to the affine measure.

\begin{lemma}[No diagonal stabilizer]\label{lem:nodiag}
For almost every remaining label $\eta$, the stabilizer of $\eta$ among the maps
$a_qR_w$ contains no element with $q\ne0$.
\end{lemma}

\begin{proof}
Such an element is conjugate by a fixed relative translation to~$a_q$. Thus
$\eta=(R_v)_*\eta_0$ with $\eta_0$ periodic under~$a_q$. At negative times
tending to infinity the difference from the orbit of $\eta_0$ tends weakly to
zero on compact test functions: write times modulo the period and apply
dominated convergence along any convergent sequence of remainders, since the
relative translation shrinks. By Corollary~\ref{cor:labels} the projected
period average is~$\mu$. All its phases are $U$-invariant, so extremality and
continuity give this projection at each phase, including that of~$\eta_0$.
Hence $\eta_0$ is dominated by the degree times the uniform lift of $\mu$.
Invariance of the lift under $R_v$ gives the same domination for~$\eta$. Its
projection is absolutely continuous with respect to $\mu$ and $U$-invariant,
contradicting exceptionality.
\end{proof}

\begin{definition}[Relative stabilizer]\label{def:S}
For a label $\eta$, let $S=S(\eta)$ be the identity component of the closed
subgroup of $K$ stabilizing $\eta$ by relative translation. Set $s=\dim S$ and
$Q=K\ominus S$, the orthogonal complement in fixed Euclidean coordinates.
\end{definition}

The stabilizer modulo $S$ is discrete, hence countable. The closed group is
measurable in the label, by testing translations on a countable
convergence-determining family and minimizing on compact sets. Its vector part
is obtained by requiring all rational multiples to belong. We may always
restrict to one positive set of labels of fixed~$s$.

\begin{lemma}[Generic pairs]\label{lem:genericpair}
If two positive-time generic points of the same label are related by $a_qR_z$,
then this element stabilizes the label. In particular $q=0$, by
Lemma~\ref{lem:nodiag}. This holds also for parameters chosen after the pair.
\end{lemma}

\begin{proof}
For any such fixed parameter, the map is continuous on an open domain of full
measure containing the complete leaves, and it conjugates $U$ to itself with a
constant change of time. Apply the mapping theorem to the empirical measures at
the first point.
\end{proof}

\begin{lemma}[A finite list of relative displacements]\label{lem:finite-list}
Take a compact set of generic points with their exceptional labels $\eta$ and
planes $S(\eta)$. Suppose that paired points have the same label, and that a
parameter $(q,z)$ lies in a fixed compact set with $z\in Q$. Assume that, as the
comparison errors tend to zero, every limiting pair satisfies $Y'=a_qR_zY$ in
limiting coordinates. Then for every $\zeta>0$, at sufficiently small errors
and for each fixed label, all possible parameters are within $\zeta$ of a list
of at most $M_0$ pairs $(0,z_i)$ with $z_i\in Q$. The bound $M_0$ is independent
of~$\zeta$.
\end{lemma}

\begin{proof}
Every limiting pair has $q=0$ and a stabilizing translation, by
Lemma~\ref{lem:genericpair}. The stabilizers in $Q$ have a uniform positive
separation on the compact set of labels and planes. Otherwise, subtract to
obtain nonzero stabilizers tending to zero, and pass to convergent labels,
planes and unit directions. Integer multiples of the small translations approach
every fixed multiple of the limiting direction in the limiting~$Q$. These
multiples stabilize the limiting label, by joint continuity at its complete
points, which form a set of full measure. More explicitly, apply the mapping
theorem to the distributions of the point and parameter, extending the action
measurably outside its open domain. This contradicts discreteness in that
complement.

Thus a fixed compact ball contains at most $M_0$ such periods per label. If the
asserted approximation failed at errors tending to zero, first use compactness
to make $|q|<\zeta/2$, then select $M_0+1$ relative parameters at mutual
distances at least $\zeta/2$ at a common label in each experiment. Passing to
limits simultaneously contradicts the bound. The approximating list may consist
of actual sampled displacements, which need not be periods of the label at
finite time.
\end{proof}

\subsection{The measure on a complete component}\label{ss:component}

Use a countable atlas upstairs with convex horizontal slices. At a fixed second
row, label a component by the first chart meeting it. A chart slice lies in only
one component, and two nonempty slices belong to the same component exactly
when they are joined by a finite chain of intersecting slices; indeed, the union
of each chain class is open and so is its complement. For each chart overlap,
the set of second rows that it meets is open, by the submersion in period
coordinates. Thus the component index is Borel, by countable unions over
chains. We write
\[
  b=(y,\ \eta,\ \text{component index}),
\]
retaining the label on the finite cover. A complete component is closed in the
marked space, since the fiber is closed and components are closed in the fiber.

Let $m$ be the counting lift of the measure, and choose a strictly positive
Borel weight $w$ with $\int w\,dm=1$; this is possible by a countable partition
into sets of finite mass, and the counting lift is finite on compact sets by
finite covering with injective patches. Disintegrate $wm$ over $b$, with
transverse probability measure $\beta$ and conditional probability
measures~$p_b$. Then
\begin{equation}\label{eq:leafmeasures}
  m=\int m_b\,d\beta(b),\qquad m_b=w^{-1}p_b .
\end{equation}
For almost every $b$, the measure $m_b$ is finite on each set of a compact
exhaustion with interiors covering the marked space, by integrating the
formula. Thus $m_b$ is Radon, also on the full developed component, by
Lemma~\ref{lem:complete}. This does not assert full support.

\begin{lemma}[Independence of the weight]\label{lem:weight}
For a second weight $\tilde w$ the transverse measure changes by the density
$c(b)=\int\tilde w\,dm_b\in(0,\infty)$ almost everywhere, and the new
unweighted conditional measure is $m_b/c(b)$. The same holds for a Borel
isomorphism taking the measure to a new measure and the partition bijectively
to a new partition. In particular it applies to deck changes and to diagonal
transport at integer times, retaining the original label. The latter takes
complete components to complete components.
\end{lemma}

\begin{proof}
The first assertion follows from uniqueness of disintegration. For an
isomorphism, first transport the weight. Diagonal transport acts invertibly and
linearly on the developed rows.
\end{proof}

\subsubsection*{Data constant on components}
Lemma~\ref{lem:secondrow} makes the entire projected flag and the projected
positive lifts constant on the regular part of each component. They can be
included in $b$ without changing the conditional measures: disintegrate the
tuple in its Grassmannians, where its conditional distribution is a point mass,
and take the measurable atom.

\subsubsection*{Nested partitions}
At subsequent steps the larger cosets and the old cosets are Borel partitions
in these coordinates, using orthogonal projection onto the complement of the
appropriate direction space. Apply the weight argument to each partition. More
explicitly, for nested partitions disintegrate the finer transverse measure
over the coarser one using the same $wm$. The conditional probability measures
compose by uniqueness, and integrating $w^{-1}$ gives the same composition for
the unweighted kernels, by monotone convergence. This gives consistent rays on
entire cosets.

\subsubsection*{Choice of versions}
Choose one Borel version at each conditioning value. Discard the null sets for
all integer times, marked changes and finitely many induction stages
simultaneously. Two retained centers with the same larger-coset data now use
the same version, even if their joint distribution is singular relative to the
conditional product. An assertion merely for almost every independent pair
would not suffice for the diagonal coupling of a nonatomic measure.

\begin{lemma}[Genuine invariance]\label{lem:genuine}
For almost every $b$, the measure $m_b$ is invariant under translation of the
first row by every element of $\R y+S$.
\end{lemma}

\begin{proof}
Genuine invariance differs from invariance of rays. For rational horocycle
times, and for rational linear combinations of a measurable basis of $S(\eta)$,
the translations preserve $m$ and fix $b$ almost surely. Indeed, disintegrate
first by $\eta$ downstairs. Each prescribed translation there preserves that
measure and has a bijective lift on the sheets by continuation, with inverse
the opposite translation. For a lifted translation $\tau$ and $h\in C_c$
upstairs with $h\ge0$, use the unweighted identity over every Borel base set
$A$:
\[
  \int_Am_b(h\circ\tau)\,d\beta(b)=\int_Am_b(h)\,d\beta(b).
\]
Hence $\tau_*m_b=m_b$ simultaneously for the countably many choices, by a
countable determining family. The pushed measures are Radon, since each
translation is a homeomorphism on the closed component. Continuity on compact
test functions there gives invariance under the full group $\R y+S$.
\end{proof}

\begin{remark}
Retaining $p_b$ instead of $m_b$ in Lemma~\ref{lem:genuine} would be wrong,
even on the real line with Lebesgue measure and weight $e^{-|t|}/2$.
\end{remark}

\subsection{The successive sections}\label{ss:sections}

\emph{Flat volume} along a subspace means that, given the coset in the complete
component, the restriction of the leaf measure is proportional to Lebesgue
measure on that whole coset.

\subsubsection*{The positive stages}
For $0\le\ell<n$, take
\[
  k=2n-\ell,\qquad F=F_k,\qquad G=F_{k-1}.
\]
The hypothesis at this step is flat volume along
\begin{equation}\label{eq:WDP}
  W=\spn(y,\Eh_\ell,S),\qquad D=\spn(x,W),\qquad P=\pi D=F^\perp .
\end{equation}
The property holds for $\ell=0$, by Lemma~\ref{lem:genuine}. Disintegrate over
the larger cosets parallel to
\[
  W^+=\spn(y,\Eh_{\ell+1},K).
\]
All these parallel spaces are fixed on the component, since we include~$y$. On
the larger coset we have the product of volume in $W$ and a Radon measure on
$W^+/W$. Recover the latter measure using a compact bump function of integral
one in the $W$ coordinate; this avoids pushing infinite free volume onto a
compact set. Use the direct sum
\begin{equation}\label{eq:quotient}
  W^+/W=\bigl(\Eh_{\ell+1}/\Eh_\ell\bigr)\oplus Q\simeq\R\oplus Q .
\end{equation}
The scalar is given by pairing the displacement with a unit representative of
$F/G$; indeed the dual line of $F/G$ is $E_{\ell+1}/E_\ell$, by symplecticity.
The $Q$ coordinate uses the actual lifted planes, so the positive lift has zero
$Q$ coordinate. On this larger coset the actual positive spaces through
$\ell+1$ are fixed, by isotropy. The absolute normal $F$ itself can vary by
multiples of $\pi y$. This does not affect the pairing with displacements,
which annihilate~$y$. The pairing on the two quotient lines is perfect. In a
compact set of adapted flags, the absolute value of the pairing of unit quotient
vectors has a positive minimum, by continuity.

\subsubsection*{The neutral stage}
At $\ell=n$ the section hypothesis is \eqref{eq:WDP} with $\ell=n$. We will
prove in Section~\ref{sec:relative} that it forces $S=K$.

\subsubsection*{The negative stages}
Thereafter we use $k=n,n-1,\dots,1$, and
\[
  D=\pi^{-1}F^\perp,\qquad W=D\cap y^\perp,\qquad W^+=\pi^{-1}G^\perp\cap y^\perp .
\]
At $k=n$ this agrees with the previous hypothesis, since $E_n$ is Lagrangian.
Here $W^+/W$ is just the scalar line, again using the pairing with $F/G$. In
fact, in a splitting $s_y$ of $(\pi y)^\perp/\R\pi y$ the actual $F$ consists of
the vectors $s_yf-\Omega(x,s_yf)\pi y$ for $f\in\bar F$, and the analogous
formula holds for~$G$. Fixing the first $k-1$ offsets is therefore exactly
fixing the larger coset. These conventions also describe the scalar in
\eqref{eq:quotient} after fixing the larger coset.

\subsubsection*{Plaque labels}
In both cases the actual $F,G$ are fixed on the old section, as the offsets on
them are fixed. The plane $D$ records that section at fixed $y$ by
\begin{equation}\label{eq:section}
  x\in D,\qquad\Omega(x,y)=1 .
\end{equation}
It contains $y$ and is a graph over $P$ modulo~$S$. The projected data, $y$,
$\eta$, the marked component and $D$ determine the old coset. Thus all these
data may be retained without changing the section volume.

\begin{definition}[Plaque label]\label{def:plaque}
The \emph{plaque label} $a$ of a point consists of its projected flag data, its
second row $y$, its label $\eta$, its marked component, and the plane~$D$.
\end{definition}

Statements in a particular box use the unique marked lift of that box. Older
labels at shared hits are unchanged on translating $x$ in the current section,
because the entire coset transports into a single coset in the same marked
component, with the same change of frames along the two paths. Equivalently, in
a convex chart one needs only the section and the data constant on it.

\subsection{Centered measures and exact scales}\label{ss:centered}

At almost every center $x$ denote by $\theta_x$ the measure on $W^+/W$ centered
at the coset of $W$ through $x$, defined up to a scalar, in the coordinates
of~\eqref{eq:quotient}. It is fixed on the old section, so it is a function of
the plaque label~$a$. At another center of the same larger coset the measure is
its translate, when expressed in the same units. To implement these operations
measurably, normalize by a nonnegative continuous compactly supported test
function strictly positive near zero. The origin is in the support almost
surely. The normalized measures lie in a standard Borel space with the vague
topology. Translation, and invertible linear push-forward followed by
renormalization, are continuous wherever the new denominator is positive. We
can use orthonormal frames of $Q$ selected from the label and work with
ordinary Euclidean Radon measures.

\begin{lemma}[Transport rule]\label{lem:transportrule}
A transport from time $-j$ to time zero changes the scalar and the kernel
coordinates of \eqref{eq:quotient} respectively by
\begin{equation}\label{eq:transportrule}
  (t,z)\longmapsto\bigl(\pm e^{j}b_j^{-1}\,t,\ e^{j}z\bigr),
\end{equation}
and the centered measures are transported accordingly, up to a scalar. This
holds also in charts whose norms on $F/G$ depend on the actual center.
\end{lemma}

\begin{proof}
Pairing is preserved by flat transport, the terminal unit pulls back to a
representative with quotient norm $b_j^{-1}$, and the lifted splitting
in~\eqref{eq:quotient} is transported without a shear. The first row receives
the common factor~$e^{j}$. Dividing out free volume contributes only a scalar.
\end{proof}

In comparisons on a common larger coset we always use the terminal convention
depending only on the projected flags and the second row.

\begin{definition}\label{def:Jx}
Let $J_x$ be the closed subgroup of translations of $W^+/W$ preserving the
centered measure $\theta_x$ up to a positive scalar.
\end{definition}

Closedness follows by testing on compactly supported functions, or by observing
that the ray of a nonzero measure is closed away from the zero measure. The
group $J_x$ is measurable and independent of the recentering in common units.

\begin{lemma}\label{lem:JQ}
The intersection $J_x\cap Q$ is discrete.
\end{lemma}

\begin{proof}
For each translation in that intersection, take two generic points separated
by it in the conditional measure times free volume, which is possible because
it preserves the measure class there. Lemma~\ref{lem:genericpair} then puts the
translation in the relative stabilizer modulo~$S$. Generic points here can be
chosen after the parameter, by taking a conull set on the entire larger coset
first.
\end{proof}

\begin{lemma}[Passing to a new family of sections]\label{lem:newsections}
Suppose that the uncentered quotient measure on $W^+/W$ is genuinely invariant
under translations along a line, depending measurably on the base data. Then
the leaf measures have flat volume along the sections enlarged by that line.
\end{lemma}

\begin{proof}
Keep as base $b$ the label, component, second row and larger coset. In a
measurable orthogonal splitting of the quotient write $z=(u,v)$, with $u$ along
the line of genuine translation invariance. This line depends only on $b$, since
translation of a measure does not change its translation group. For the
uncentered quotient measure $\zeta_b$ put
\[
  \zeta_b'(A)=\int1_A(v)\,\phi(u)\,d\zeta_b(u,v),\qquad
  0\le\phi\in C_c(\R),\quad\int\phi\,du=1 .
\]
For a relatively compact Borel set $A$, the measure
$I\mapsto\zeta_b(I\times A)$ is locally finite and invariant on the line, hence
equals $\zeta_b'(A)\,du$. Rectangles give the product identity. Combined with
the old free volume this gives volume on the enlarged sections at fixed
$(b,v)$, with any constant linear Jacobian absorbed transversely. The proof
applies to a mixed line as well. The new coset inside its component determines
the containing larger coset, so these are exactly the section conditional
measures. Restricting by a set of whole labels changes only the base marginal.
At earlier integer times the same identity follows by the linear push-forward
on each coset. The line can vary with $b$ without requiring any intersection of
conull sets indexed by individual lines.
\end{proof}

\begin{corollary}[Trichotomy]\label{cor:trichotomy}
The identity component of $J_x$ is zero, the scalar line, or a line with both
projections in \eqref{eq:quotient} nonzero. These alternatives are invariant
under horocycles, hence can be treated on whole sets of ergodic labels.
\end{corollary}

\begin{proof}
This follows from Lemma~\ref{lem:JQ}, together with equivariance of the
coordinates and of the disintegrations. Recall also that a closed discrete
subgroup of a Euclidean space is countable.
\end{proof}

We refer to the three alternatives as the \emph{discrete}, \emph{scalar} and
\emph{mixed} cases.

\begin{lemma}[A translation line carries length]\label{lem:length}
If the identity component of $J_x$ is a line, then the centered measure is
genuinely invariant under this line, whether or not the line has a relative
component.
\end{lemma}

\begin{proof}
For a connected line the image multiplier is exponential, by continuity. We
show that it is trivial. At time $-j$ let $L_j$ be the absolute logarithmic
multiplier per unit of Euclidean quotient length in a flat chart. It is
constant on the larger coset, by recentering. For an inner box with horizontal
margin greater than $\delta$ in its outer box, the full coset disintegration
gives
\begin{equation}\label{eq:multbound}
  \rho_j(\text{inner},\ L_j\ge B)\le e^{-\delta B}\,\rho_j(\text{outer}).
\end{equation}
Indeed, translate by $\delta$ times the shortest representative of the unit
class, with the sign that increases mass. This stays in the outer chart. The
free directions do not affect the multiplier.

If $L_0\ge c>0$ on positive mass in a terminal box, pull back a shortest unit
representative $v\in Y_2^\perp$. The earlier class of $dT^{-1}v$ has the same
logarithmic multiplier, and its length tends to zero in probability at compact
hits, by~\eqref{eq:yperp}. Cover a compact set of sufficiently high earlier
mass by finitely many inner boxes, using tightness. For each fixed $B$ the sum
of the left sides of~\eqref{eq:multbound} then stays bounded below at late
times. Letting $B$ grow contradicts~\eqref{eq:multbound}.
\end{proof}

By Lemmas~\ref{lem:length} and~\ref{lem:newsections}, a pure scalar line
advances the induction immediately. Section~\ref{sec:mixed} treats a mixed
line, and Sections~\ref{sec:matching}--\ref{sec:counting} the discrete case.

\subsection{A conditional measure including diagonal time}\label{ss:enlarged}

Suppose now that $J_x$ is discrete. Two nearby sections will be compared after
dividing the first row by a number close to one. At their terminal points this
division can leave a diagonal time shift. We keep time as a coordinate of the
conditional measure. This allows the two scalar units to vary independently.

Fix an exceptional ergodic label $\eta$ for which the preceding almost sure
conclusions hold. Write $\tilde\eta_j$ for the counting lift of
$(a_{-j})_*\eta$. Work first in one global marked frame. Normalize the second
row by applying $a_{-h}$, where $h=-\log\|y\|$. Record the normalized row, its
marked horizontal component and the normalized $W^+$-coset. By
Lemma~\ref{lem:secondrow} the spaces $W$, $W^+$ and the splitting of $W^+/W$
are common to the regular centers over the normalized component. They are
measurable in these data, by the point mass argument of
Section~\ref{ss:component}. There is no typicality requirement on the point
used as origin. In the normalized coset take the point $Z_0$ of least first-row
norm. With $H_w$ denoting addition of $w$ to the first row, the coordinates are
\[
  a_h\,H_{tv+z+Mu}\,Z_0,\qquad z\in Q,\qquad M\,\R^{\dim W}=W ,
\]
where $v$ represents a generator of the scalar summand. Use the same weighted
disintegration as above, removing the weight before making any local cuts.
Slicing first at $h$ and then at $(t,z)$ gives precisely the previous cosets.
Hence the unweighted conditional measure is
\begin{equation}\label{eq:Theta}
  du\,d\Theta(h,t,z).
\end{equation}
Extract $\Theta$ by a bump function of unit integral in~$u$. Compact coordinate
boxes have compact image, by the complete parametrization, so this gives a
Radon measure up to scale. All volume factors depending on $h$ stay
in~$\Theta$.

At a center $(h_0,t_0,z_0,u_0)$ use the generator $cv+Mw$ with $c\ne0$ and the
free basis $MN$. Substitution gives the change of coordinates
\begin{equation}\label{eq:recenter}
\begin{aligned}
  h'&=h-h_0,\qquad t'=e^{h_0}(t-t_0)/c,\qquad z'=e^{h_0}(z-z_0),\\
  u'&=N^{-1}\bigl(e^{h_0}(u-u_0)-t'w\bigr).
\end{aligned}
\end{equation}
Only a constant Jacobian comes from~$u$. Use one version on each fiber and take
the common conull set for the countably many deck maps and integer transports.
In the original marked frame the measure at index $j$ just shifts $h$ by~$-j$.
Thus \eqref{eq:recenter} compares any two retained centers on a fiber, without
choosing conditional versions separately at uncountably many times.

\begin{lemma}[Local symmetries of the enlarged conditional measure]\label{lem:localsym}
For almost every center, use its centered ray $\Theta$ from~\eqref{eq:Theta}.
In the group
\[
  \cG=\bigl\{(h,t,z)\mapsto(h+r,\ at+b,\ e^{-r}z+w):\ a\ne0\bigr\},
\]
every element sufficiently close to the identity that preserves this ray fixes
the origin.
\end{lemma}

\begin{proof}
The ray stabilizer is a closed subgroup, by testing on compactly supported
functions. By the closed subgroup theorem it suffices to show that its Lie
algebra has zero value at the center. Put $f_p(L)=\int_0^Le^{pv}\,dv$. Within
this proof $B$ and $D$ denote constant coefficients. A vector field
$(r,\ \alpha t+B,\ -rz+D)$ has flow
\[
  g_L(h,t,z)=\bigl(h+rL,\ e^{\alpha L}t+f_\alpha(L)B,\
  e^{-rL}z+f_{-r}(L)D\bigr).
\]

\step{Structure of the algebra.} The projection of the algebra to $(r,\alpha)$
is injective. A nonzero field in its kernel would give translations by a line
at almost every fixed $h$, by disintegration at rational parameters and
closure. This contradicts discreteness of~$J_x$.

The algebra is measurable in the ray. Test invariance of the flows at rational
parameters by cross multiplication on a countable determining family of
compactly supported test functions. The resulting equations are continuous in
the coefficients. Minimizing a summable series of bounded violations on closed
rational balls detects intersection with these balls, giving a measurable basis
by nested balls and linear algebra. The projected space is unchanged
by~\eqref{eq:recenter} and by deck changes. Since $U$ acts within the free
directions, it is constant almost surely, by ergodicity of~$\eta$. Choose a
basis using $(0,1)$ if present and $(1,\alpha)$ if possible, taking $\alpha=0$
in dimension two. Each vector has a unique lift, hence its field is
equivariant.

\step{The spatial components.} In a marked chart take the generator $v$ of unit
quotient norm in its scalar summand with shortest representative, using the
same frame on the whole enlarged fiber. The two spatial components of the field
at the moving origin are, by~\eqref{eq:recenter},
\[
  \xi_j=e^{h}(B+\alpha t),\qquad\zeta_j=e^{h}(D-rz).
\]
Under transport they transform by $e^{-j}A(a_{-j})$ on the quotient. In
particular $\zeta_j=e^{-j}\zeta_0$, and $|\xi_j|$ decays exponentially at
compact returns, by~\eqref{eq:yperp}. In compact endpoint frames we also have
\begin{equation}\label{eq:xi0}
  |\xi_0|\le Ce^{2j}|\xi_j| .
\end{equation}
Indeed, the scalar class is transported as a class, and the norm of the inverse
on a quotient is bounded by that on the full space.

Lift $g_L$ fixing $u$ in one frame chosen for the entire enlarged fiber. A
change of chart can add a translation in the free coordinate depending on the
quotient point. This preserves $du$ and leaves the quotient field unchanged.
Put $P_L=a_{-rL}\,g_L$. For integer $L$ with $j+rL\ge0$ and a measurable source
set $E$ in an injective sheet, we have
\begin{equation}\label{eq:PL}
  \tilde\eta_{j+rL}(P_LE)=\int_Ee^{\chi L}\,d\tilde\eta_j,\qquad
  \xi_{j+rL}(P_LZ)=e^{\alpha L}\xi_j(Z).
\end{equation}
Here $\chi$ is the logarithmic image multiplier at parameter one on each fiber.
Indeed, $g_L$ fixes the fiber data and preserves the ray, so integrate
\eqref{eq:Theta} and undo the time change. The second formula follows by
substitution, in the same chart at the restored row. This lift is injective,
since $g_L$ preserves the fiber data and undoing time is bijective. The
multiplier is unchanged under recentering or transport. The horizontal
displacement is
\[
  f_\alpha(L)\,\xi_j\,v+f_{-r}(L)\,\zeta_j .
\]

\step{The multiplier is trivial.} By the projected backward averages of $\eta$
and properness of the finite cover, any event of positive mass at index zero
has images with mass bounded below in some inner sheet along a subsequence of
late returns. This lower bound is independent of a subsequently fixed~$L$. At
such returns the displacement for fixed $L$ tends to zero in probability on the
sheet. If $\chi$ had one sign bounded away from zero on the event, a large
fixed $L$ of suitable sign would send more than unit mass into the enlarged
injective sheet, by~\eqref{eq:PL}. Thus $\chi=0$.

\step{The field with $r=0$, $\alpha=1$.} If $\xi_0\ne0$ on positive mass, bound
$\|\zeta_0\|$ there and retain a fixed positive mass of late hits with
$0<|\xi_j|\le1$. Take $L=-4j$. The displacement is at most
$|\xi_j|+4je^{-j}\|\zeta_0\|$ and fits in the margin after vanishing loss. The
image in the same measure has $0<|\xi_j|\le e^{-4j}$. Project and return this
image to index zero. It projects injectively from the sheet, and the diagonal
map is bijective. Restrict the endpoints to a fixed compact set at cost less
than half this mass. By~\eqref{eq:xi0} and a finite atlas, the fixed probability
measure $\eta$ would give mass bounded below to
$\{0<|\xi_0|\le Ce^{-2j}\}$, which is impossible. Hence $\xi_0=0$ almost
surely. For each rational $L$ the flow at index zero now acts at the given
center by $R_{L\zeta_0}$. It preserves the measure class by~\eqref{eq:Theta}.
Lemma~\ref{lem:genericpair} for all rational $L$ gives $\zeta_0\in S\cap Q=0$.

\step{A field with $r=1$, $\alpha\ge0$.} Here $\xi_0\ne0$ almost surely.
Otherwise $g_1$ at a generic center with $\xi_0=0$ gives another generic point
related by $a_1R_z$, which was excluded in Lemma~\ref{lem:genericpair}. Take
$L=J-j$ with $J$ large and fixed. The displacement is at most
$j|\xi_j|+e^{-J}\|\zeta_0\|$. Truncate $\zeta_0$ first, select the inner sheet
and then choose $J$ to fit its margin. A fixed positive mass reaches one sheet
of $\tilde\eta_J$ with $0<|\xi_J|\le|\xi_j|\to0$, which is again impossible.

\step{A field with $r=1$, $\alpha<0$.} Fix a late $j$ and positive inner mass
where $|\xi_j|/|\alpha|+\|\zeta_j\|$ is smaller than the margin. For all
positive integers $L$ the images under $P_L$ remain in the same enlarged sheet
and converge in fiber coordinates to $(h,-B/\alpha,D,u)$. Choose a compact
subset of positive mass on which this limit map is continuous. Its image is
null for the affine measure. Indeed, at a fixed second row in a convex sheet
the sources have a common component and parallel $W,W^+$. In each $W^+$-coset
the field coefficients are fixed, so the image occupies just one $W$-coset.
Fubini's theorem within the row and then across rows gives the claim. The
compact image remains null on projection. By~\eqref{eq:PL} the measure at index
$j+L$ dominates the image of the restricted measure. Averaging nonnegative
compactly supported test functions over $L$ and using bounded convergence would
force $\mu$ to dominate a nonzero measure on that null compact set. This last
argument requires the label $\eta$ to have been fixed first.

\step{Conclusion.} Only fields vanishing at the origin remain. Their
exponentials generate a neighborhood of the identity in the stabilizer, as
required.
\end{proof}
% ---------- sec08 ----------
\section{Matching sections and predicting their displacement}\label{sec:matching}

Suppose that $J_x$ is discrete on the restriction under consideration. For
$1\le k\le2n$ write
\[
  D_*=\dim D=2n+2-k+s,\qquad\Lambda=\Lambda_k .
\]
We use the same matching rule at every step, including $k=2n$. The second rows
need only lie in a common small chart. We retain their relative diagonal time
in the comparison of conditional measures.

\subsection{The matching experiment}\label{ss:experiment}

\subsubsection*{Boxes and averages}
Use small compact inner boxes strictly inside enlarged conical charts at both
ends, and finite patches for the Grassmannians, including that of $G$, with
continuous local choices of complements. Averages in $j$ mean equal weights for
$1\le j\le N$, where $N$ tends to infinity after all fixed parameters. On the
earlier box use the \emph{outer label measure} for the full sections meeting a
fixed inner region, with enough margin that their conditional densities on the
outer sections are uniformly bounded above and below. This is just normalized
restriction of section volume. Keep the outer mass in all integrals. Thus the
finite label measure has mass at most one in a box, and only the individual
section volumes are normalized. We never use the distribution of labels
conditional on success of a return for the resampling. Compact and growth
restrictions are imposed on the source by taking submeasures.

\subsubsection*{The matching rule}
Let $W_j=-\log D_j$, with $D_j$ as in~\eqref{eq:bj}. We shall select a
deterministic integer $m_j$ on the source trajectory with
\[
  0\le W_j-m_j<2 .
\]
Its definition, in~\eqref{eq:mj} below, uses only a fixed observation patch and
the cutoff~$N$. At a prescribed integer $m$, match to an independent draw of an
earlier plaque label $a'$ from the conditional outer label measure with the
same exact $\eta$, the same working patches and
\begin{itemize}[leftmargin=2em]
\item the same cell of the plane $P=F^\perp$, of side comparable to $ce^{-m}$
in smooth local coordinates;
\item if $Q\ne0$, the same cell of the graph $D/S$ over $P$ into $Q$, at side
$c_{\mathrm r}d$. This occurs only in the positive stages.
\end{itemize}
Use dyadic plane cells by rounding the depths. The kernel for each prescribed
integer preserves the outer label measure. Only the source selects the integer
$m=m_j$. The widths $c,c_{\mathrm r}$ are small and fixed. Choices of compact
restrictions for estimates with bounded constants can be made before these
widths. When $Q=0$ all $Q$ terms and meshes disappear. The next argument
concerns arbitrary kernels of the labels at the selected integer. We work with
subprobability measures, without renormalizing small events. The letter $h$
denotes a later block length.

\subsubsection*{The joint measure at one visit}
Fix $j$, $N$ and one chart patch. Denote by $\cA$ the standard Borel space of
plaque data $a$ in~\eqref{eq:section}; one may take the ambient product of row,
component, probability, plane and frame spaces, and define unused values
arbitrarily. For an outer section $\Sigma_a$ write $\ell_a$ for normalized flat
section volume. Its normalizing volume lies between two positive patch
constants. Disintegrating the restriction of $\rho_j$ to the outer sections
gives
\[
  d\mathfrak m_j(a,x)=L_j(da)\,\ell_a(dx).
\]
The restrictions defining which outer sections to use here are saturated by
sections. In particular the measure $L_j$ includes their original masses. Write
$\psi_m(a)$ for the tuple consisting of $\eta$, the common patch indices and
the matching bins at the prescribed integer~$m$. With
$\sigma_m=(\psi_m)_*L_j$, choose conditional probability measures
$\kappa_{m,v}$ and put $K_m(a,\cdot)=\kappa_{m,\psi_m(a)}$. A zero outer mass
needs no kernel. For positive mass one has the symmetric identity
\[
  L_j(da)\,K_m(a,da')=\int\kappa_{m,v}(da)\,\kappa_{m,v}(da')\,d\sigma_m(v).
\]
In particular both marginals equal~$L_j$. Conditional support on the exact
fiber follows by a countable separating class of the target.

At a source $\omega=(a,x)$ the trajectory, hence its history, is determined by
transport to time zero. Extend the depth arbitrarily outside hits. With
$u(\omega)\in[0,1]$ the density of the retained source within the hit event
$H_j$ (defined in Section~\ref{ss:firstrow}), the \emph{experiment} is the
measure
\begin{equation}\label{eq:experiment}
  \sum_{m\in\Z}1_{H_j}(\omega)\,u(\omega)\,1_{\{m_j(\omega)=m\}}\,
  \mathfrak m_j(d\omega)\,K_m(a,da').
\end{equation}
The corrected partner row is computed after this draw. Further restrictions of
the joint measure have density at most one. Such losses are charged to the
joint experiment. No identity of marginals is asserted for the kernel at the
random depth. Kernels for all integer indices and patches of the experiment are
chosen before any witness selection. Along a sequence of parameter choices only
countably many such versions are needed.

\begin{convention}[Small averaged loss]\label{conv:loss}
A requirement that a conclusion hold \emph{outside arbitrarily small averaged
loss} means the following. Fix a loss budget, take the retained compact
restrictions, and make the upper limit as $N\to\infty$ of the mean discarded
mass at most that budget. A positive failure would give a limiting submeasure
of positive total mass. The averaged estimates on $q_j$ will only be used for
these dominated experiments.
\end{convention}

\subsection{A finite estimate for the first row}\label{ss:firstrow}

Use one fixed patch at a time. Within it write the old
section~\eqref{eq:section} in affine coordinates
\[
  x=x_*(a)+L\,\mathsf U(a)\,z,\qquad z\in I=[0,1)^p,\qquad p=\dim D-1,
\]
with $L>0$ fixed and $\mathsf U(a)$ an isometric frame of $D\cap y^\perp$. All
frame choices and $x_*(a)$ are functions of the plaque label~$a$. A \emph{hit}
$H_j$ requires that the earlier label belongs to the patch and $z\in I$. The
entire closed cube has a fixed margin inside the chart. Given the label at a
hit, $z$ is uniform on~$I$.

Here is one implementation. Use a small ball of inner centers and project its
center in the first-row coordinates orthogonally onto the affine section.
Center a cube there in a local orthonormal frame, with side several times the
inner diameter. For sections meeting the ball its closed cube lies in a fixed
larger region, by making the ball small. Use a still larger region for the outer
sections in the partner kernel. Thus any inner point is covered and all the
cubes have room for continuation. A finite family suffices on the retained
compact sets, using frame patches of compact closure. Treat overlaps separately
until taking submeasures. Neither a good-growth test, nor a condition on the
terminal point, nor a matching cell enters the hit rule.

Subdivide $I$ into $N^p$ equal cubes and call the cell at a hit $C_j$. Write
$\mathrm{Unif}_N$ for the uniform probability measure on this finite set. Put
\[
  b=\lceil B_*\log(N+2)\rceil,
\]
with $B_*$ a sufficiently large fixed constant. Work separately on the indices
in each residue class modulo $b$, from largest to smallest. Let $J$ be the
first hit of the class, when there is one. At each hit define
\begin{equation}\label{eq:mj}
  m_j=\lfloor W_J\rfloor+\lfloor W_j-W_J\rfloor .
\end{equation}
There is no rounding approximation in this rule. In particular the bound
$0\le W_j-m_j<2$ follows by adding two fractional parts. The first term costs
only logarithmically many bits per class. The second term will be known from
the past and the current plaque label, before the current cell.

\begin{lemma}[Finite first-row estimate]\label{lem:firstrow}
Start with the original terminal probability measure~$\rho$. At a hit draw any
data $R_j$ by a probability kernel depending only on $(a,j,N,m_j)$. The kernel
may vary arbitrarily with~$N$. Let $\cL_{H_j}$ denote the distribution
restricted to $H_j$, with the original mass, and write $V_j=(a,j,m_j,R_j)$.
With total variation defined by a supremum over events,
\begin{equation}\label{eq:firstrow}
  \frac1N\sum_{j\le N}\bigl\|\cL_{H_j}(C_j,V_j)-
  \mathrm{Unif}_N\otimes\cL_{H_j}(V_j)\bigr\|_{\TV}\ll\frac{\log(N+2)}{\sqrt N}.
\end{equation}
Neither the terminal point nor the pulled-back representative $q_j$ is supplied
to the kernel.
\end{lemma}

\begin{proof}
In each class reveal the hit indicator, then on a hit the exact current label
and the transition matrix from the preceding hit, if there is one. Denote the
history up to this point by~$\cF_j$. Finally reveal $C_j$ and continue, using
dummy values on misses. Do not reveal any of the integers $m_i$, terminal
conditions or partner draws. By multiplication of the revealed matrices one
knows $T_{J,j}=\Aa(a_{J-j},Z_J)$ at the current hit. The norms at both earlier
ends use the local frames of this same patch. Multiplicativity of
one-dimensional norms gives
\begin{equation}\label{eq:WjWJ}
  W_j-W_J=j-J+\log\bigl\|T_{J,j}\colon F_J/G_J\longrightarrow F_j/G_j\bigr\| .
\end{equation}
Indeed $b_J=b_j\|T_{J,j}\|$ on the quotient lines. This cancels the terminal
norm before any information estimate. In particular the difference
in~\eqref{eq:WjWJ} is $\cF_j$-measurable.

\step{Comparison with the history alone.} Represent a history by its record
$f_j$ in a standard Borel space. On $H_j$ keep the label and replace $z$ by an
independent uniform $\tilde z\in I$. Transport this new earlier point forward
to time zero, and compute its whole history $\tilde f_j$ afresh. The two
trajectories are exchangeable for the restricted measure. This follows by
disintegration at this single hit, before imposing any conditions on other
hits. In particular both trajectories satisfy the almost sure transport
identities. The cell $\tilde C_j$ is independent of the original trajectory
under the normalized hit distribution. Hence
\[
  \bigl\|\cL_{H_j}(C_j,f_j)-\mathrm{Unif}_N\otimes\cL_{H_j}(f_j)\bigr\|_{\TV}
  \le\Pr(H_j,\ f_j\ne\tilde f_j).
\]
The coupling compares $(\tilde C_j,\tilde f_j)$ with $(\tilde C_j,f_j)$.

Fix an older index $j+l$ in the class. First consider a hit there by the
original trajectory. The segment between the two current points is in one
section and has uniformly bounded length. Outside mass $Ce^{-cl}$,
\eqref{eq:yperp} sends the whole segment at time $-(j+l)$ to within
$Ce^{-\delta l}$ of that older point in the enlarged chart. This applies for
large $b$, by the fixed chart margin and continuation. At both ends of the
segment the old label is identical, including the original ergodic label and
all transported data constant on that section. This uses the section transport
of Section~\ref{sec:leaves} and the fact that both endpoints are genuine
samples in the conull set. The matrix between that hit and the present hit is
also unchanged. A changed hit or a changed old cell therefore requires
proximity to a face of the old grid, including the faces of~$I$. Its mass is
$O(Ne^{-\delta l})$, by uniform section volume at the older hit. Here one
bounds the joint event by the unrestricted older marginal, discarding the
current hit condition. For a hit by the replacement alone use exchangeability
and the very same bound. All transition matrices between shared hits agree, by
composing the matrices to the present. We get
\[
  \Pr(H_j,\ f_j\ne\tilde f_j)\ll\sum_{l\ge b}\bigl(e^{-cl}+Ne^{-\delta l}\bigr)
  \ll N^{-2},
\]
by fixing $B_*>\max(2/c,3/\delta)$. The estimate is uniform in~$j$.

\step{One extra finite record per class.} Put $\mathsf B=\lfloor W_J\rfloor$,
with a dummy value for an empty class. Hodge distortion, compact comparison at
a hit and the terminal norm convention give $|W_J|\le2N+O(1)$. Thus
$H(\mathsf B)=O(\log(N+2))$. It is immaterial that the index $J$ is random. In a
single class the chain rule gives
\[
  \sum_{j\text{ in class}}I(C_j;\mathsf B\mid\cF_j)\le H(\mathsf B).
\]
Indeed, the terms are successive decreases of the conditional entropy of the
finite record. All intervening observations, including exact real data, give
nonnegative additional decreases. A miss contributes zero. The conditional
Pinsker inequality and Cauchy--Schwarz show that the mean cost of replacing the
joint conditional distribution of $(C_j,\mathsf B)$ given $\cF_j$ by the
product of its conditional marginals is at most
\[
  \Bigl(\frac{\sum_{\text{classes}}H(\mathsf B)}{2N}\Bigr)^{1/2}\ll
  \sqrt{\frac{b\log(N+2)}{N}} .
\]
Here entropy is in natural units. In that product distribution replace $C_j$ by
an independent $\mathrm{Unif}_N$ variable, at mean cost $O(N^{-2})$ on hits by
the history comparison; indeed, adjoining the conditional distribution of
$\mathsf B$ given the history cannot increase total variation. Since $m_j$ is a
function of $(f_j,\mathsf B)$, adjoining the kernel data and forgetting the
history proves~\eqref{eq:firstrow}.
\end{proof}

\subsection{A linear correction before radial normalization}\label{ss:correction}

Use a common small second-row patch. Write $P'$ as the graph of
$H\colon P\to\Na$ for a fixed smooth absolute complement $\Na$ on the patch,
and $D'$ as the graph of
\begin{equation}\label{eq:h0}
  h_0=H+\Delta\colon D\longrightarrow\Na\oplus Q,\qquad
  \|H\|\ll cD_j,\qquad\|\Delta\|\ll c_{\mathrm r}d+cD_j .
\end{equation}
A smooth flat splitting is understood, $H$ factors through $\pi$, and both maps
kill~$S$. For instance, in coordinates $\mathsf L\colon P\to Q$ one has
$\Delta=\mathsf L'(I+H)-\mathsf L$. When $Q\ne0$ we have $b_j\to0$, so the frame
error $O(cD_j)$ is negligible compared with $c_{\mathrm r}d$. Work on the
compact bounds of~\eqref{eq:FYGY}, on compact lifted flag bounds, and on the
growth estimates already proved, with arbitrarily small loss.

Choose a projection $P_Y$ on $V$ with kernel $TD$ and image in $Y_2^\perp$,
fixing~$Q$: use $Q$ plus the orthogonal complement of $Q+(TD\cap Y_2^\perp)$
inside $Y_2^\perp$, in a fixed terminal chart. The projection is uniformly
bounded, by transversality on the retained patches. In particular it depends on
$T$, $D$, $y$ and the fixed kernel data, and is independent of the first row in
the section.

\begin{lemma}\label{lem:PYT}
For unit inputs,
\begin{equation}\label{eq:PYT}
  b_j\,\|P_YT\|\ll1 .
\end{equation}
Moreover, when $S\ne K$, the operator $b_jT$ modulo $TD$ has image in the
terminal lifted next line up to $o(1)$, with zero limiting $Q$ component
in~\eqref{eq:quotient}.
\end{lemma}

\begin{proof}
When $S=K$ this follows by pairing against $F_Y$ and~\eqref{eq:FYGY}, since
$TD=\pi^{-1}F_Y^\perp$. When $S\ne K$, write $\ell=2n-k<n$. Remove the
tautological components, which are killed. The induced operator on the preimage
of $B$ modulo $\Eh_{\ell+1}$ has norm bounded by
\[
  \frac{\bigl\|\bw^{\ell+2}T|_{\bw^{\ell+2}\pi^{-1}B}\bigr\|}
       {\Jac\bigl(T|_{\Eh_{\ell+1}}\bigr)}
  \le\exp\bigl((\max(\lambda_{\ell+2},0)+o_{\PP}(1))\,j\bigr)=o_{\PP}(1/b_j).
\]
Indeed, wedge a unit perpendicular with a unit volume basis of the lifted
plane, and use the forward exterior bound of Lemma~\ref{lem:extrel} and the
backward volume on the absolute flag, with the compact slope comparisons. The
remaining component in $\Eh_{\ell+1,Y}$ modulo $\Eh_{\ell,Y}$ is controlled by
pairing with a bounded terminal representative of $F_Y/G_Y$,
using~\eqref{eq:FYGY}.
\end{proof}

Set $R_T=T^{-1}P_YT$ and let $\pi_D$ be the projection onto $D$ along
$\Na\oplus Q$. Then $\|TR_Th_0\|\ll(c+c_{\mathrm r})d$, and $\|R_Th_0\|=o(1)$
by~\eqref{eq:yperp} at the terminal source, since $P_Y$ fixes~$Q$. Solve
\begin{equation}\label{eq:v0}
  v_0=R_T\,h_0\,\pi_D(x+v_0),\qquad x'=\frac{x+v_0}{\Omega(x+v_0,y')} .
\end{equation}
The operator to invert is within $o(1)$ of the identity. Thus $v_0=o(1)$, and
$x+v_0\in D'$ because $R_T$ is the identity modulo~$D$. At fixed labels and
matrix this is a linear map differing from inclusion by $o(1)$, before radial
division. For precision write
\[
  M=(I-R_Th_0\pi_D)^{-1}|_D,\qquad\ell=\Omega(\cdot,y)|_D,\qquad
  \ell'=\Omega(\cdot,y')|_{D'} .
\]
The map is $x\mapsto Mx/\ell'(Mx)$ and its inverse is
$x'\mapsto M^{-1}x'/\ell(M^{-1}x')$. The section Jacobian is
\[
  \frac{|\det_{D,D'}M|\ \|\ell'\|}{\|\ell\|\ |\ell'(Mx)|^{D_*}} .
\]
Indeed, the cone parametrization $(t,x)\mapsto tx$ has volume element
$t^{D_*-1}\,dt\,d\cH^{D_*-1}(x)/\|\ell\|$ for $t>0$, and the new radius is
$t\,\ell'(Mx)$. The inverse Jacobian is uniformly bounded, since both linear
functionals are bounded above and away from zero in norm and the radial
denominator stays close to one on the chosen patches. The image lies inside the
outer section. At the terminal end the developed pair is
\begin{equation}\label{eq:terminalpair}
  X'=\frac{X+w}{\Omega(x+v_0,y')},\qquad Y_2'=dTy',\qquad
  w=d^{-1}P_YTh_0x+o(1).
\end{equation}
The actual displacement before division is $d^{-1}Tv_0$. It has norm
$O(c+c_{\mathrm r})$ and pairs to zero with~$Y_2$. Since
$dTy'=\Omega(x,y')Y_2+o(1)$ by the forward subunit bound, the computed endpoints
lie strictly inside the enlarged chart when patch sizes and constants are
small. Interpolate in the two conical charts. Along the segment the area is
positive and the developed image remains in the terminal chart, so the matrix
at the actual partner is~$T$, by Convention~\ref{conv:continuation}.

\subsection{The depth at the partner}\label{ss:depth}

We need only $b_j'\asymp b_j$ with uniform constants on fixed small patches.
Put $\mathsf L=\R\pi Y_2$, $\mathsf L'=\R\pi Y_2'$ and write $F'=(I+H_*)F$ for
the graph over $F$ in a bounded complement. Then $\|H_*\|\ll c\,d\,b_j$. Use the
flat Euclidean quotient conventions of Section~\ref{ss:lastquotient}. Put
\[
  p=\Ta q_j/b_j,\qquad\gamma=b_j\,\|\Ta^{-1}|_{G_Y}\|,\qquad
  \sigma=d^2+d\,\|\Ta|_B\| .
\]
We have $\dist(q_j,G)=\dist(p,G_Y+\mathsf L)=1$, and $\|p\|+\|q_j\|$ is bounded
on retained sources. When $G_Y\ne0$ its angle with $\mathsf L$ is bounded away
from zero, by the bounded terminal tautological frame. Write $\gap$ for the
norm of the difference of orthogonal projections.

\begin{lemma}[Depth comparison]\label{lem:depth}
On the retained sources,
\[
  \bigl|b_j'/b_j-1\bigr|\ll\gap(G',G)+\|H_*\|+\gamma+c\sigma+
  \gap(\mathsf L',\mathsf L),
\]
with zero for the terms involving the zero plane when $k=1$. In particular
$b_j'\asymp b_j$ on a fixed small common row patch at late visits.
\end{lemma}

\begin{proof}
Take the initial $G$ patches small relative to the fixed bound on $\|q_j\|$.
Then $(I+H_*)^{-1}G'$ consists of the vectors $g+\ell(g)q_j$ for $g\in G$, with
$\ell$ a bounded linear functional, by uniform transversality. For $u=\Ta g$
the corresponding vector of $\Ta G'$ is
\[
  u+\Ta H_*g+\ell(g)\bigl(\Ta q_j+\Ta H_*q_j\bigr).
\]
The added terms are $O(\gamma\|u\|)$, because $\|g\|\le\gamma\|u\|/b_j$ and
$\|\Ta\|\ll d^{-1}$. It follows that
\[
  \gap(\Ta G',G_Y)\ll\gamma .
\] Also
$e=\Ta H_*q_j/b_j$ has norm $O(c)$ and distance $O(c\sigma)$ to~$\mathsf L$.
Indeed, its input first-row component contracts by $d$, the second-row
component maps into $\mathsf L$, and the remaining component uses the balanced
operator bound. The exact ratio is
\[
  \frac{b_j'}{b_j}=
  \frac{\dist\bigl(p+e,\ \Ta G'+\mathsf L'\bigr)}
       {\dist\bigl((I+H_*)q_j,\ G'\bigr)} .
\]
The angle bound controls the perturbation of the sum of the two subspaces in
the numerator. The denominator differs from one by $O(\gap(G',G)+\|H_*\|)$ and
stays bounded below. This proves the inequality. Since
$\gap(\mathsf L',\mathsf L)\ll\|y'-y\|$ by $d\|\Ta\|\ll1$, a fixed small common
row patch already suffices for bounded comparison, using~\eqref{eq:FYGY} and
the subunit balanced bound at late visits. This uses no limiting assertion
about the distribution of the partner.
\end{proof}

\begin{lemma}[Domination of the corrected partner]\label{lem:domination}
In the experiment~\eqref{eq:experiment} impose the compact, margin and operator
bounds used for the correction above. Let $\lambda_j'$ be the image under
$(a,x,a')\mapsto(a',x')$. Then
\[
  \lambda_j'\le C_1\bigl(2\lceil C_2\rceil+1\bigr)\,\mathfrak m_j .
\]
Here $C_1$ bounds the inverse section Jacobian times the ratio of the two
normalizing volumes, and $C_2$ bounds $|m+\log(db_j')|$ on the good pairs. Both
are uniform in~$N$. For a single kernel with no adaptive depth the factor in
parentheses is unnecessary.
\end{lemma}

\begin{proof}
Fix the earlier and terminal marked charts throughout. On the earlier chart the
time-$j$ map with target in the terminal chart has a countable Borel partition
by the transport matrix. Indeed, the charts trivialize the marked local system.
Transport along the indicated flow path is locally constant as a matrix in
these trivializations, and the possible matrices come from the countable deck
system. If charts overlap, use separate chart pairs and sum their bounds. In
particular there is no arbitrary change of terminal marking within a pair.

Fix $a,a',m$. For the sources in the branch $T$ let $\Phi_T$ be the projective
section map above. It is one-to-one, by the displayed inverse. The images of the
retained domains for distinct $T$ are disjoint. In fact, for a point in the
image, the interpolation following~\eqref{eq:terminalpair} gives an actual
trajectory of length $j$ starting at $(x',y')$ and ending in the chosen terminal
chart with matrix~$T$. The same earlier partner point in a second image would
give the same path with the same two trivializations, hence the same transport.
This uses the whole interpolation inside the chart margins. Merely having the
same developed periods would not imply this assertion.

Write $\mathsf D_{m,T}(a,a')$ for the retained source domain on this branch,
including the hit and the chosen depth. Densities can be bounded by one. Use
Borel versions on the conull sets just described. The branch images can be
tested by the explicit inverse on its domain, so their indicators are jointly
measurable. The change of variables at fixed $a,a',m$ gives a density relative
to $\ell_{a'}$ bounded by
\[
  C_1\sum_T1_{\Phi_T(\mathsf D_{m,T}(a,a'))}(x'),
\]
which is at most~$C_1$. This first bound suffices to pull back any exceptional
partner set of zero section volume. Conversely, stationarity at fixed $m$
removes all exceptional partner labels. We can thus use the genuine flags and
the comparison $b_j'\asymp b_j$ of Lemma~\ref{lem:depth} before imposing a
partner-depth restriction. Since $0\le W_j-m<2$,
\[
  \bigl|m+\log(db_j')\bigr|\le2+\bigl|\log(b_j'/b_j)\bigr|\le C_2 .
\]
Here $b_j'$ is computed on the actual partner orbit in the fixed frames. Define
\[
  g_m(a',x')=1_{\{|m+\log(db_j'(a',x'))|\le C_2\}},
\]
extended by zero outside the terminal chart condition. It is independent of the
source once the partner is specified. The density bound is now $C_1g_m$. Using
the second marginal of $L_jK_m$ at each prescribed integer, for every
nonnegative measurable $f$ we obtain
\[
  \lambda_j'(f)\le C_1\sum_m\int L_j(da')\int g_m(a',x')\,f(a',x')\,
  d\ell_{a'}(x')\le C_1\bigl(2\lceil C_2\rceil+1\bigr)\,\mathfrak m_j(f).
\]
All sums pass through the integral by positivity. In the single-kernel cases of
Sections~\ref{sec:mixed} and~\ref{sec:relative} use the first bound alone.
Transport to time zero also gives this domination for the actual terminal graph
data, by composition of test functions.
\end{proof}

\begin{remark}[Transferring exceptional sets]\label{rem:transfer}
For a retained marginal $\xi_{j,N}\le C\rho_j$, let $\Psi_j$ denote data
computed from the point and its path to time zero. For every nonnegative Borel
$f$,
\[
  \frac1N\sum_{j\le N}\xi_{j,N}(f\circ\Psi_j)\le
  \frac CN\sum_{j\le N}\rho_j(f\circ\Psi_j).
\]
If a test uses the original trajectory at the partner, recompute it from the
corrected partner itself. This is legitimate by the fixed-chart continuation
and Lemma~\ref{lem:domination}. There is no assertion for the joint
distribution given a particular matrix or depth.
\end{remark}

\subsection{Comparing the two centered measures}\label{ss:compare}

We first record the rule for charging a set of cells to the unrestricted
experiment. We will apply it only after estimating the cells that contain a
possible failure.

\begin{lemma}[Occupied cells on a fixed fiber]\label{lem:cells}
Let $\nu_N$ be the averaged, unrestricted cube-hit distribution of
Lemma~\ref{lem:firstrow}, $\lambda_N$ its marginal on $V_j$ (including~$j$),
and $e_N$ the error in~\eqref{eq:firstrow}. For a measurable event $\cB_N$ let
$I(v)$ consist of the cells having positive conditional mass of this event
given $V_j=v$. Then
\[
  \nu_N(\cB_N)\le\int\frac{\#I(v)}{N^p}\,d\lambda_N(v)+e_N .
\]
The event may test the corrected partner, the matrix and the terminal points.
\end{lemma}

\begin{proof}
The grid is finite, so the relation $C_j\in I(V_j)$ is measurable. It holds
almost surely on the event. Apply~\eqref{eq:firstrow} to this relation. For
almost every $v$ the conditional probability measure is supported on the actual
fiber, by countable separation of the data space. Each cell in $I(v)$ then has
an actual witness satisfying any previously imposed conull conditions.
\end{proof}

The \emph{forecast} is an estimate on the two graph increments $H$ and $\Delta$
of~\eqref{eq:h0}. For $c,c_{\mathrm r}>0$ and a tolerance $\tau>0$ the desired
tests are
\begin{equation}\label{eq:tests}
\begin{aligned}
  &H\bmod P\ \text{is within }\tau cD_j\text{ of a map killing }
   P\cap(\pi y)^\perp\text{ with image in }G^\perp/P,\\
  &\Delta\ \text{is within }\tau c_{\mathrm r}d\text{ of a map killing }
   D\cap y^\perp .
\end{aligned}
\end{equation}
All spaces in these tests are computed at the source.

\begin{lemma}[Displacement and row forecasts]\label{lem:forecast}
Assume that $J_x$ is discrete, and assume the section hypothesis of
Section~\ref{ss:sections} and the preceding transport bounds. Use the
experiment~\eqref{eq:experiment} with fixed admissible widths
$c,c_{\mathrm r}$. For every $\tau>0$ the tests~\eqref{eq:tests} hold outside
arbitrarily small averaged loss. At $k=2n$ the same is true of
\begin{equation}\label{eq:rowtest}
  \dist(y',\R y+S)\le\tau .
\end{equation}
Omit the relative test if $Q=0$. The coarse patches can be chosen
before~$\tau$.
\end{lemma}

\begin{proof}
We compare the two enlarged conditional measures in three steps. We first
specify what is fixed before sampling a row. We then show that the possible
displacements can be covered by a bounded number of arbitrarily small balls.
Finally we bound the fraction of a section that can realize any one ball if a
forecast fails.

\step{The retained set.} Use Lemma~\ref{lem:localsym} at both terminal points.
We may require a common identity neighborhood in which each ray symmetry fixes
the origin, with arbitrarily small loss. Indeed, failure on a closed ball in
$\cG$ is detected by a symmetry moving the origin at least $1/i$ for some
integer~$i$. For a compact ball each such test is closed on nonzero rays, by
compactness and continuity of push-forward. Shrink the balls to the identity
and use continuity of probability. Take a compact subset inside the graph of
true conditional versions on the retained set of centers. Include the terminal
points, ergodic labels, enlarged centered rays with zero in their supports,
flags, kernel frames and quotient representatives. Their simultaneous retention
costs arbitrarily little, by inner regularity and Lemma~\ref{lem:domination}.
Bound $q_j$ using Corollary~\ref{cor:qj}. All losses refer to the original
experiment, before conditioning on any matrix.

\step{Fixed data and variable scales.} Use $V_j=(a,j,m,a')$ in
Lemma~\ref{lem:cells}. With $\cD_b(h,t,z)=(h,bt,z)$, denote by
$\theta_1,\theta_2$ the two earlier enlarged rays after applying
\[
  (h,t,z)\longmapsto(h,\ e^mt,\ e^jz).
\]
These rays and the maps $H_0=e^mH$, $\Delta_0=\Delta/d$ are functions of~$V_j$.
Indeed, on each old section the marked component, $y$, the containing enlarged
coset and the old coset are fixed. So are the centered coordinates modulo free
volume. The scalar coordinate is pairing with the earlier flat unit $v_j$ in
$F/G$. The pairing is unchanged on changing its lift by $G$ or $\R\pi y$, since
$\pi W^+\subset G^\perp\cap(\pi y)^\perp$. The relative coordinate is the
projection in~\eqref{eq:quotient} in the common label frame. Neither ray is cut
down to the hit. No choice of a first row, return matrix or residual depth has
been used.

Write $\Theta_1,\Theta_2$ for the genuine terminal rays. Then, with $\sim$
denoting proportionality,
\begin{equation}\label{eq:scales}
  \Theta_i\sim(\cD_{\gamma_i})_*\theta_i,\qquad
  \gamma_1=\pm e^{j-m}/b_j,\qquad\gamma_2=\pm e^{j-m}/b_j' .
\end{equation}
In fact, for the terminal quotient representative $v_Y$ we have
$\Ta^{-1}v_Y=\pm q_j/b_j$, so pairing $e^j\Ta\pi w$ with $v_Y$ gives
$\pm e^jb_j^{-1}\Omega(\pi w,v_j)$ for $w\in W^+$. Transport preserves the actual
lifted summand and fixes the labelled kernel, giving the factor $e^j$ on $Q$
without a shear. Centered time is unchanged and free volume contributes just a
constant. The calculation applies to the corrected partner by domination. The
two factors and their inverses are bounded, by the depth choice and
Lemma~\ref{lem:depth}. They need not agree. The prescaled rays lie in a compact
family of nonzero rays, by inverse dilation of the terminal compact set. One
can normalize by integrating a compactly supported bump function positive near
zero, whose integral stays positive by the support condition.

\step{A bounded list of possible displacements.} Put $\kappa=\Omega(x,y')$,
which is uniformly close to one, and consider
\[
  \xi=\bigl(-\log\kappa,\ \Omega(H_0\pi x,q_j),\ \Delta_0x\bigr).
\]
We claim that for every $\zeta>0$, on each fixed data fiber the possible values
of $\xi$ can be covered by at most $M_0$ balls of radius~$\zeta$, where $M_0$
is independent of~$\zeta$. Here we require sufficiently small errors
in~\eqref{eq:terminalpair}, in $v_0$, in $dTy'-\kappa Y_2$, in
$b_j\|\Ta^{-1}|_{G_Y}\|$ and in the lifted-line estimate of
Lemma~\ref{lem:PYT} when applicable. The threshold may depend on~$\zeta$. For
fixed $\zeta$ these requirements cost vanishing averaged mass on the retained
bounds.

To prove the claim, consider limits along witnesses with those errors tending
to zero. Pass to convergent subsequences of all the bounded data just listed,
including the rays, the scaled maps, $\xi$ and both~$\gamma_i$. For a single
witness the limiting terminal points satisfy
\[
  Y'=a_{-\log\kappa}\,H_w\,Y,\qquad w\in W^+ .
\]
Indeed, \eqref{eq:terminalpair} gives the shift and $w\in Y_2^\perp$. Its
pairing with $G_Y$ vanishes, since $\|H\|\ll db_j$ and
$b_j\|\Ta^{-1}|_{G_Y}\|\to0$. Thus the absolute part lies in $G_Y^\perp$, as
required, and the relative kernel is allowed. For $k>n$ use
$G_Y^\perp=\spn(\pi X,\pi Y_2,E_{\ell+1,Y})$. In the source terminal quotient,
the coordinates of $w$ are
\[
  \bigl(\gamma_1\,\Omega(H_0\pi x,q),\ \Delta_0x\bigr),\qquad q=\lim q_j .
\]
The scalar identity follows by the same pairing as in~\eqref{eq:scales}, since
$P_Y$ removes only $TD$. For $Q\ne0$ the contribution of $H$ to the $Q$
coordinate vanishes by the lifted-line estimate, and $P_Y$ fixes~$Q$.

The enlarged chart has room to undo the small diagonal shift. After undoing it,
the convex slice at fixed row puts the centers on the same marked component.
Their labels agree in the limit, by closedness of equality of probability
measures. Both are genuine centers of the same conditional measure, by our
choice of compact set, and Lemma~\ref{lem:secondrow} identifies their projected
flags. The terminal quotient units agree up to sign, since the two second rows
span the same line. Consequently the coordinate change $\mathsf C$
of~\eqref{eq:recenter} between the two terminal centers gives
\[
  \mathsf L=\cD_{\gamma_2}^{-1}\,\mathsf C\,\cD_{\gamma_1}\in\cG,\qquad
  \mathsf L_*\theta_1\sim\theta_2,\qquad\mathsf L\,\xi=0 .
\]
This uses the entire enlarged ray, including the time coordinate.

All possible limiting $\mathsf L$ lie in a fixed compact subset of~$\cG$. On
the second prescaled rays there is a uniform origin-fixing neighborhood, by
conjugating the terminal one by the bounded dilations. Subdivide the compact
parameter range of $(\xi,\gamma_1,\gamma_2)$ into finitely many sets of
sufficiently small diameter, including sign choices for the terminal generator.
For two limits in the same closed piece with the same pair of prescaled rays,
$\mathsf L'\mathsf L^{-1}$ is in that neighborhood and stabilizes~$\theta_2$.
It fixes zero, so $\mathsf L'\xi=0$ and $\xi=\xi'$. For the sign tag at finite
stages take the sign of the Euclidean inner product of the orthogonal projected
units in the common flat chart. In the limit this is precisely the sign of the
frame change. We use these pieces only to cover the set of possible answers.
Their indices are never included in the conditioning data.

If a piece had two witnesses on one data fiber at distance at least $\zeta$ in
$\xi$ for arbitrarily small errors, the two witnesses could be passed to limits
simultaneously. Their two prescaled rays agree across witnesses at every stage,
because $V_j$ agrees. The preceding argument contradicts the separation. Taking
one ball per occupied piece proves the claim, with no measurable choice of
centers required.

\step{Linear strips.} In a fixed section cube with its compact frame bounds, if
a linear map $\mathsf B$ on the plane has norm at least $\sigma$, then the
fraction of the cube where $\|\mathsf Bx\|\le v$ is at most $C\min(1,v/\sigma)$.
To see this, note that the section origin and the direction frame form a basis
with bounded inverse. One coefficient of the affine map on the unit cube has
norm at least $c_0\sigma$. If any directional coefficient has norm at least
$c_0\sigma/(2p+2)$, integrate along that coordinate, projecting onto its unit
direction; here $p$ denotes the dimension of the cube. Otherwise the constant
term dominates and the assertion follows by increasing~$C$. This works in
dimension zero with the constant term alone.

\step{Testing the second row at $k=2n$.} Fix a ball with center
$(r_*,a_0,z_0)$. If~\eqref{eq:rowtest} fails, the linear functional on $D$
\[
  x\longmapsto\Omega(x,y')-e^{-r_*}\Omega(x,y)
\]
has norm bounded below in terms of $\tau$ on late visits. Indeed, $y'\in D'$ is
within $o(1)$ of $D$ by the graph meshes. Here $D=\spn(x,y,S)$ has radical~$S$,
with the induced form uniformly nondegenerate on $D/S$. Vanishing in a compact
limit would give $y'\in\R y+S$. At the witness the functional is $O(\zeta)$,
hence $O(\zeta+N^{-1})$ throughout its cell. The strip estimate bounds the
total fraction for this ball by $O_\tau(\zeta+N^{-1})$.

\step{Testing the graph increments.} For $k=1$ the quotient lift in the fixed
frame is constant and both tests reduce to linear strips, as is clear from the
maps below. The estimates involving exterior powers of degree $k-2$ will only
be used for $k\ge2$. For $k\ge2$ take $\lambda_1-\lambda_k<D_1<2$, then an
integer $L\ge2$ with
\[
  L(\lambda_{k-1}-\lambda_k)>D_1+2,
\]
and choose the slacks as in Proposition~\ref{prop:twointerval}, with
$2\eps L<1/2$. Set $\zeta=e^{-(D_1+2)u}$ and $R=Lu$. Impose the simultaneous
two-interval estimate at the source with loss exponent $D_1$, the prefix bound
for $q_j$, and the degree $k-1$ and $k-2$ exterior upper bounds at~$R$. For
$j\ge R$ their additional joint mass loss is $O(e^{-cu})$ at original scale.
They are imposed on witnesses, never on the distribution conditioned on an
individual value of the data. In this step generic positive constants in
exponential bounds need not equal a mesh parameter.

Fix one alternative $(r_*,a_0,z_0)$ in the cover, and denote the earlier unit
quotient representative by $v_*$ and a flat unit volume wedge of $G$ by~$p_G$.
Let $\omega$ annihilate $G$ with $\omega(v_*)=1$. On $D$ form the linear maps
\[
  \mathsf Bx=\iota_{\,\Omega(H_0\pi x,\cdot)|_F-a_0\Omega(x,y)\omega}\,
  (v_*\wedge p_G),\qquad
  \mathsf B'x=\Delta_0x-\Omega(x,y)\,z_0 .
\]
If either graph test in~\eqref{eq:tests} fails, at least one of these maps has
norm at least $\sigma_\tau>0$, for every alternative. Indeed, the first
identification modulo $P$ with $F^*$ is an isomorphism on compact frames,
contraction is invertible, and $D\to P$ has a bounded right inverse on the
retained graphs. The maps subtracted are allowed maps. Use also
$e^mD_j\ge e^{-2}$. The second identification is immediate. At a witness for
this alternative, $\|\mathsf B'x\|\le\zeta$, and the absolute scalar residual
is at most $\zeta$, since $\Omega(x,y)=1$.

Let $\cT_R(x)$ be the degree $k-1$ forward operator at this row. In the
expansion for $\mathsf Bx$ replace $v_*$ by $q_j$ in the volume wedge. The
prefix bound on the actual representative and the two exterior bounds give
\[
  \|\cT_R(x)\,\mathsf Bx\|\le Ce^{\Lambda_{k-1}R}\Bigl(\zeta e^{\eps R}+
  e^{-(\lambda_{k-1}-\lambda_k-2\eps)R}\Bigr)
\]
if the covector has bounded norm. By the margin in the choice of $L$, the
displayed bound is $o(e^{\Lambda_{k-1}R-(D_1+1)u})$ uniformly. For fixed $u$ the
operator evaluation is continuous in the row and the input, on compact local
bundles. Thus it is at most $c_*e^{\Lambda_{k-1}R-(D_1+1)u}$ throughout a cell
having this witness, for $u$ sufficiently large and then $N$ sufficiently large,
with $c_*>0$ as small as needed in the compact norm comparisons. This uses only
the fixed time $R$, not continuity of $q_j$ at time~$j$. Also
$\|\mathsf B'x\|\le2\zeta$ throughout such a cell.

Here is why the simultaneous length test can be used on neighboring rows. On an
old section, $F$ and $G$ are fixed in flat coordinates. For fixed $R$ the finite
transport norm at $a_Ru_s$ is uniformly continuous for $|s|\le1$ on the compact
chart data and on normalized pairs of inputs. The same holds for the initial
normalization. Consequently, at every point of a sufficiently small cell
containing a good center, the length estimate holds with the threshold
$e^{\Lambda_{k-1}R-D_1u}/2$. Indeed, renormalize the same pair at the original
good center. The new strict test is contained in the original strict test,
simultaneously in the pair. This argument needs no estimate on the growth of
the modulus with~$R$.

If $\|\mathsf B'\|\ge\sigma_\tau$, the strip bound already suffices. Otherwise
$\|\mathsf B\|\ge\sigma_\tau$, and the proportion with
$\|\mathsf Bx\|\le e^{-u}$ is $O_\tau(e^{-u})$. Slice the remaining occupied
cells by chords parallel to~$y$, subdividing into boundedly many intervals of
horocycle length at most one. In each nonempty part choose any remaining center
$x_c$. The pencil $\mathsf B(x_c+sy)$ has initial normalization at least a
compact multiple of $e^{-u}$. Thus all other remaining points in this interval
belong to the reduced strict test at $x_c$, by the preceding transported bound.
Flat identification on the chord is exactly the initial shear in that test.
Their length is $O(e^{-cu})$. Fubini's theorem applies to the finite union of
cells assigned to the alternative, with the linear strip removed. No center
choice is integrated.

\step{Returning to the experiment.} Charge the second-row failures by the strip
estimate above. For the graph failures, at each exact data value assign one
retained failing witness per occupied cell to one ball. The estimates apply to
any assignment. For $k=1$ take $\zeta=e^{-u}$ and use the strip estimate
directly on $\mathsf B,\mathsf B'$, since $G=0$ and $q_j=v_*$.
Lemma~\ref{lem:cells} bounds the averaged failure mass by
\[
  C_\tau(1+M_0)e^{-c'u}+e_N+o_N(1),
\]
in addition to the chosen compact losses. Here $e_N$ is the error
in~\eqref{eq:firstrow}. For fixed $u$, the last term covers early indices, cell
diameters and the geometric errors at the required threshold. Choose the
compact sets first, then $u$, then~$N$. This proves both assertions.
\end{proof}
% ---------- sec09 ----------
\section{Counting return matrices}\label{sec:counting}

We now exclude the discrete case by the counting argument described in
Section~\ref{ss:outline}. We count finite descriptions, using natural
logarithms. The terminal ergodic label is fixed throughout a count. It can be
supplied without cost, since the competing upper bound for the probability of
each matrix holds conditional on that same label.

\subsection{Objects counted}\label{ss:objects}

Condition on one original ergodic label, not on a terminal event.

\begin{definition}\label{def:objects}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item A \emph{source} is a terminal sample together with its actual backward
trajectory.
\item At fixed $N$, a \emph{visit} at index $j$ is a hit in a selected patch
satisfying the source restrictions.
\item A \emph{message} at a visit consists of the following discrete indices:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item the chart and frame patches, including the choice among overlaps, and a
coarse first-row cell of fixed diameter below the continuation margin;
\item the scale index, when present, and the plane and graph cells used by the
matching kernel;
\item a second-row bin, only if it is used in the matching rule; otherwise this
entry is empty.
\end{enumerate}
The time, the terminal chart and the ergodic label are common side
information.
\item A \emph{candidate} is a source with a given message. Its \emph{success
set} in partner-label space consists of the partners for which the correction
of Section~\ref{ss:correction} and all joint tests succeed. The probability of
this set, computed with the prescribed kernel for that candidate's message, is
denoted $q_j^{\mathrm{suc}}(\omega)$.
\item An \emph{outcome}, for a prescribed next visit time, is the ordered pair
of the exact intervening flat matrix and the next message.
\end{enumerate}
\end{definition}

The matching choices at different visits need no coupling. We count distinct
realized outcomes. In particular the test of success is made at the source,
before restricting the list to candidates having a particular successor.

\begin{lemma}[Mass bound conditional on the ergodic label]\label{lem:incidence}
At a retained visit in a prescribed chart pair, the conditional mass of each
prescribed matrix from time $-j$ to time zero is
\[
  O\bigl(\exp(-(D_*+\Lambda-\eps)j)\bigr)
\]
for almost every ergodic label. The bound holds simultaneously for all such
matrices and integer times.
\end{lemma}

\begin{proof}
At a retained hit the determinant of $T$ on $D$ is comparable to
$\Jac(\Ta|_P)$, by bounded graph slopes and the identity on~$S$. Symplectic
duality between $\Va/P$ and $F$ identifies this last volume with
$\Jac(\Ta|_F)$, up to compact constants. For the exact section factor put
$n_y=\Omega(\cdot,y)|_D$ and $n_Y=\Omega(\cdot,Y_2)|_{TD}$. The coarea identity
is
\[
  \Jac\bigl(d^{-1}T|_{D\cap y^\perp}\bigr)=d^{-D_*}\,\Jac(T|_D)\,
  \frac{\|n_Y\|}{\|n_y\|} .
\]
Indeed, $n_Y(Tx)=d\,n_y(x)$, and the outer factor $d^{-1}$ acts in $D_*-1$
section directions. The two covector norms are uniformly comparable, since each
takes the value one on a bounded vector and the endpoints lie in compact boxes.
The map $T$ on the normal coordinate $\Omega(x,y)$ in $D$ has factor $d$, since
$Y_2=dTy$. Hence the first-row Jacobian on the section into the terminal
section is
\begin{equation}\label{eq:sectionjac}
  \Jac\bigl(d^{-1}T|_{D\cap y^\perp}\bigr)\asymp e^{D_*j}\,\Jac(T|_D)\gg
  \exp\bigl((D_*+\Lambda-\eps)j\bigr)
\end{equation}
on retained hits, by Lemma~\ref{lem:growth}. This holds also at $k=2n$, with
$\Lambda=0$.

For each prescribed $j$, $T$ and pair of charts, integrate first over the
earlier section at a fixed plaque label. The terminal first row lies in a
bounded region of its plane. The map using that matrix is linear and injective,
and the Jacobian on the whole section is determined by the label and the
matrix. Thus the probability of these hits is at most a constant times
$\exp(-(D_*+\Lambda-\eps)j)$, uniformly after conditioning on the ergodic label
alone. This applies to all the smaller message classes, without a lower bound
for their volumes. The same reasoning applies to the modified planes of
Sections~\ref{sec:mixed} and~\ref{sec:relative}, with their indicated
determinants.

More explicitly, the section bound on the retained domain is uniform at every
admissible plaque label. Integrate it against the conditional outer-label
subprobability measure given~$\eta$. The mass of this subprobability measure is
at most one, because we began with a restriction of the conditional source
probability measure, before renormalizing any hit. Countability of the marked
matrices and times gives the simultaneous assertion.
\end{proof}

\subsubsection*{Counting at a fixed partner label}
Choose a positive terminal inner patch first, then compact earlier boxes and
the retained bounds, losing arbitrarily little mass in the average. The earlier
boxes can be taken from a fixed finite cover of the retained compact set, with
room for all continuations. Use one box at each retained visit. In
Section~\ref{sec:matching} form the hit processes and the
integers~\eqref{eq:mj} separately in a finite family of cube patches before
selecting among overlaps. Use the associated outer label measure in each one.
Any further choice of patch among hits is a restriction. The number of patches
is fixed before the fine scales are chosen, so arbitrarily small subsequent
errors may be summed over this family. The data defining $\psi_m$
in~\eqref{eq:experiment} are determined by the message and the side
information. At each prescribed index, patch and scale use one Borel version of
the kernel, pulling the conull sets back to the sources before selecting
witnesses. For fixed times and patches the message therefore specifies a single
partner distribution whenever the original label is fixed.

\begin{lemma}[Weighted count with a common partner distribution]\label{lem:weighted}
Fix a message and side information, with common kernel~$\kappa$. For each
realized outcome $o$ let $d_o$ be the supremum of $q_j^{\mathrm{suc}}$ over its
candidates. Suppose that for every finite choice of candidates with distinct
outcomes, at most $M$ of them succeed for $\kappa$-almost every partner. Then
$\sum_od_o\le M$.
\end{lemma}

\begin{proof}
For a nonempty finite set $\mathsf J$ of outcomes choose one candidate for each,
with success set $\cB_o$ and $\kappa(\cB_o)>d_o-\delta/|\mathsf J|$. Then
\[
  \sum_{o\in\mathsf J}d_o\le\delta+\int\sum_{o\in\mathsf J}1_{\cB_o}(a')\,
  d\kappa(a')\le\delta+M .
\]
Let $\delta\downarrow0$ and take the supremum over finite sets. The partner
plane and row are fixed in the integral. The corrected first row can vary with
the candidate. All suprema are at one fixed label and will be used only for
numerical bounds there.
\end{proof}

\subsection{Packing the second rows}\label{ss:packing}

Fix an ordered pair of patches for a backward block of length~$h$. The
successive indices of the description are $j$ and $j+h$, respectively. Write
$(x_i,y_i)$ for candidates in the current patch, with exact flat matrices
$A_i$, so that their next rows are $(e^{-h}A_ix_i,\ e^hA_iy_i)$. Put
$L_i=e^hA_i$ for the second-row map. On the compact patches
\[
  \|e^{-h}A_i\|+\|L_i^{-1}\|\le C,\qquad\|L_i\|\le Ce^{2h}.
\]
Use the same two enlarged conical charts and a fixed coarse first-row cell
throughout. There are two choices of the \emph{bin scale} $\rb$. When full row
bins are used at both ends, let $\rb$ be their common side length, at most one.
When neither is used, set $\rb=1$ and regard the next bin as the empty symbol.

\begin{lemma}[Row packing]\label{lem:rowpacking}
Fix the current message and, where needed, a single partner label. Consider a
finite list of candidates successful with this partner. Suppose that an affine
$m$-plane $b+R$ in the second-row space, common to this list, satisfies
\[
  \|y_i-b\|\le C_0\rb,\qquad\dist(y_i,b+R)\le C_0\rb e^{-4h},\qquad
  \Jac_m(A_i|_R)\le J .
\]
Here $C_0$ is fixed before~$h$. Then for all sufficiently large $h$ the number
of distinct pairs consisting of $A_i$ and the next row bin is at most
$C_1e^{mh}J$. The constant is uniform in $\rb$, the affine plane and the
orientations of its images.
\end{lemma}

\begin{proof}
Keep one representative per distinct pair. Choose a fixed $a_0>0$ small
relative to the chart margins and~$C$. Form
\[
  \cE_i=\bigl\{z\in b+R:\ \|L_i(z-y_i)\|\le a_0\rb\bigr\}.
\]
For $p_i$ the closest point to $y_i$ on $b+R$, we have
$\|L_i(p_i-y_i)\|\le CC_0\rb e^{-2h}\le a_0\rb/2$. Consequently $\cE_i$
contains the ellipsoid with center $p_i$ and radius $a_0\rb/2$ in the $L_i$
norm. It lies in the ball of radius $(C_0+Ca_0)\rb$ about $b$, by the inverse
bound. Writing $v_m$ for the volume of the Euclidean unit ball, we have
\[
  \cH^m(\cE_i)\ge\frac{v_m\,(a_0\rb/2)^m}{e^{mh}\,\Jac_m(A_i|_R)} .
\]
For $m=0$ take counting volume, $v_0=1$, and the empty determinant equal to
one.

We check multiplicity in the input plane. For any $z\in\cE_i$ let $x_c$ be the
common coarse first-row center. The conical point $(x_c,z)$ is in the enlarged
source chart, since $\|z-y_i\|\le Ca_0\rb$ and the first-row cell is small. Its
image computed with $A_i$ differs from the actual next point by at most
$C\|x_c-x_i\|+a_0\rb$. Choose the coarse cells and $a_0$ so that both errors
lie within the margins. The straight segment stays in the positive cone, and
its developed segment stays in the enlarged target chart. By
Convention~\ref{conv:continuation} the actual transport at $(x_c,z)$ in these
fixed frames is~$A_i$. Thus all indices at $z$ have the same matrix~$A$. Their
next rows lie in the ball of radius $a_0\rb$ about $e^hAz$. Use half-open bins
in fixed orthonormal coordinates, with $2a_0<1$. In units of the bin side, two
such rows differ by less than one in each coordinate. Their integer bin indices
differ by at most one coordinatewise, so equal coordinatewise parities imply
equal bins. The multiplicity is at most $2^{\dim V}$, including at grid faces.
With no bin it is one. Integrating the multiplicity over the common ball and
cancelling $v_m\rb^m$ proves the bound.
\end{proof}

\begin{remark}[Changing the reference plane]\label{rem:refplane}
Suppose that the determinant bound is initially known on planes $R_i$ of the
same dimension, with $\gap(R_i,R)\le u$ and $e^{2h}u$ sufficiently small.
Represent $R$ as the graph of $\mathsf B_i\colon R_i\to R_i^\perp$, of norm at
most~$2u$. On $A_iR_i$ the map to $A_iR$ differs from inclusion by
$A_i\mathsf B_i(A_i|_{R_i})^{-1}$, of norm at most $2C^2e^{2h}u$. The input
graph has volume factor at least one. Hence
\[
  \Jac_m(A_i|_R)\le\bigl(1+2C^2e^{2h}u\bigr)^m\,\Jac_m(A_i|_{R_i}).
\]
Thus the change of plane costs only a fixed factor.
\end{remark}

\subsubsection*{The discrete case with $k<2n$}
Require $\Jac(A_i|_{D_i})\ll e^{(-\Lambda+\eps)h}$ at good blocks, using the
backward estimates and compact graph bounds. Set $\rb=1$ and choose one source
as reference, with $b=y_0$ and $R=D_0$. Current row membership gives the radius
bound in the whole patch. The two graph cells give
$\gap(D_i,R)\ll cD_j+c_{\mathrm r}d$, with the second term omitted when absent;
here we use the largest mesh within the common depth bin. For fixed $h$ and
widths, restrict to late visits where this bound is at most $\rb e^{-4h}$, with
arbitrarily small averaged loss. Since $y_i\in D_i$ and $b\in R$, this also
bounds the distance to the packing plane, up to a compact factor.
Remark~\ref{rem:refplane} and Lemma~\ref{lem:rowpacking} give a logarithmic
cost for the matrix of at most
\begin{equation}\label{eq:discretecost}
  (D_*-\Lambda+\eps)h+O(1).
\end{equation}
Section~\ref{sec:mixed} uses this estimate with the enlarged planes and a finer
row partition when $\ell>0$.

\subsubsection*{The first discrete step}
For $k=2n$ we have $\Lambda=0$, so the full plane estimate would give no
saving. Fix one partner $y'$ for a finite list of successful candidates.
By~\eqref{eq:rowtest} with $\tau=e^{-6h}$, each $y_i$ has distance
$O(e^{-6h})$ to the common plane $R=\R y'+S$. Indeed, the coefficient of $y_i$
in an approximation of $y'$ by $\R y_i+S$ is bounded away from zero, by pairing
with $x_i$ in the common patch. Thus $R_i=\R y_i+S$ has gap $O(e^{-6h})$
to~$R$. Since $A_i$ fixes $S$, $e^hA_iy_i$ is bounded and $y_i$ is uniformly
transverse to $S$, we get $\Jac_{s+1}(A_i|_{R_i})\ll e^{-h}$.
Remark~\ref{rem:refplane} gives the same bound on~$R$. Taking $b=y'$, $\rb=1$
and $m=s+1$ in Lemma~\ref{lem:rowpacking} costs at most $sh+O(1)$. This saves
the two units needed at the initial step.

\subsubsection*{Rows predicted modulo a fixed kernel subspace}
If the row forecast gives $\dist(y_i-y',R)\le e^{-4h}$ for a fixed partner row
$y'$ and a subspace $R\subset K$ common to the list, take $b=y'$ and $\rb=1$.
Then $J=1$, since transport fixes the labelled kernel. This costs at most
$(\dim R)h+O(1)$, without sending a coordinate of $y_i$ in~$R$. The estimate is
conditional on success with this partner. To count full outcomes, first
multiply by the bound on the remaining successor cells for one pair, then apply
Lemma~\ref{lem:weighted}. There is no need for a measurable choice of the
reference plane across partners.

\subsection{Successor planes}\label{ss:successor}

\begin{lemma}[Transport of a common comparison plane]\label{lem:transportplane}
Let the forward and inverse norms of the backward block matrix $A$ be
$O(e^h)$, with the symplectic pairing preserved on the absolute projection and
the next row bounded. Let $E$ be the source plane in any of the full or
projected spaces in use, and $E'=(I+H_*)E$ the partner plane, with the graph in
a bounded complement. Write $A$ also for the induced map in that space. Let
$r_*$ be the mesh and suppose that $\|H_*\|\ll r_*$ and that, modulo~$E$,
\[
  [H_*v]=\Omega(v,y)\,[w]+\mathsf Ev,\qquad\|\mathsf E\|\le\eta_*r_* .
\]
(The form descends through all kernel quotients here.) Take $e^{2h}r_*$
sufficiently small, by using late visits. With $y_1=e^hAy$ we have
\[
  \gap(AE,AE')\ll e^{-h}\,\dist(Aw,AE)+e^{2h}\eta_*r_* .
\]
\end{lemma}

\begin{proof}
For $v_1\in AE$ the corresponding vector in $AE'$ is $v_1+AH_*A^{-1}v_1$, of
norm at least $\|v_1\|/2$. Its class modulo $AE$ is
\[
  e^{-h}\,\Omega(v_1,y_1)\,[Aw]+A^{\mathrm{quot}}\,\mathsf E\,A^{-1}v_1 .
\]
Use the bounded next row and the equality of the two directed gaps for
equal-dimensional planes, by singular values of orthogonal projection.
\end{proof}

For a fixed partner label and a fixed block matrix, $AE'$ is a single linear
image. No good block return of the partner itself is required. If the gap bound
is at most a constant times the next mesh, all occupied successor planes are
within twice that bound of one another, for a given next patch and scale bin.
Smooth coordinates with bounded derivatives give boundedly many successor
cells. The constants are uniform, since within a scale bin the meshes have
bounded ratios. This compares each source to the same linear image, without
having to compare the flags of different sources.

\subsubsection*{The absolute plane}
Apply Lemma~\ref{lem:transportplane} first to $E=P$ in absolute coordinates,
with $A=\Aa$ and $r_*=cD_j$. By~\eqref{eq:tests} take $[w]\in G^\perp/P$ of
size $O(cD_j)$ and $\eta_*\ll e^{-10h}$, since $\Omega(\pi x,\pi y)=1$. Write
$a=\|\Aa\colon F/G\to F_{\mathrm{next}}/G_{\mathrm{next}}\|$. By the inverse
dual action on $G^\perp/P$,
\[
  \dist(\Aa w,\Aa P)\ll cD_j/a .
\]
Multiplicativity of the line norm gives $b_j=a\,b_{j+h}$, with compatible norms
at this pair of hits. Thus the main term is $O(cD_{j+h})$. Since $a\ll e^h$,
the next width is at least a compact constant times $e^{-2h}$ times the old
one, so the error fits.

\subsubsection*{The full plane}
Whenever a coarser graph into the kernel is present, apply the estimate also in
the full space to $E=D$, with mesh $t_*=c_{\mathrm r}d$. Take the ratio of fine
to coarse width below $e^{-10h}$, by using late hits at fixed~$h$. The absolute
increment costs $O(cD_j)$ in the full graph. By the second part
of~\eqref{eq:tests}, its relative component modulo $D$ is
$\Omega(v,y)[w_K]$ up to operator error $O(e^{-10h}t_*+cD_j)$, where
$w_K\in Q$ has norm $O(t_*)$: evaluate on the bounded vector $x$ and use the
small error on the kernel of $\Omega(\cdot,y)|_D$. Changing the smooth domain
frame costs $O(cD_j)$. As $A$ fixes $K$, the full gap is $O(e^{-h}t_*)$. The
coarser graph coordinates are smooth functions of the full plane on the chosen
patches. We use the finer estimate separately in the projection, so no coarser
error enters it. The number of possible next integers is $O(h+1)$, by the
compact norm and inverse bounds on the quotient. Across arbitrary gaps we use
\[
  \gap(AE,AE')\le\|A\|\,\|A^{-1}\|\,\gap(E,E'),
\]
by pulling a unit vector back and approximating there, separately in each
space.

\subsubsection*{Ordinary successor count}
Fix the partner label and the next patch. Put
\[
  R_0=D_*-\Lambda\quad(k<2n),\qquad R_0=s\quad(k=2n).
\]
For each matrix allowed by the row estimate there are $O(1+h)$ next scale
indices. Lemma~\ref{lem:transportplane} gives $O(1)$ choices of each next graph
cell per index. The fixed coarse first-row partition contributes a constant.
Lemma~\ref{lem:weighted} therefore applies with
\[
  M=C(1+h)^q\exp\bigl((R_0+\eps)h\bigr).
\]
The candidate realizing a message can change at the next step, because the
bound holds for the entire set of candidates with that message.

\subsubsection*{Gaps and parameters}
For a gap of length $l>h$ put $R=V$ and center the ball at one current
candidate row. Take $\rb=\eps_h$ for a full row bin and $\rb=1$ otherwise. All
current rows are in this ball, up to a compact factor. The distance to the
affine plane is zero. Lemma~\ref{lem:rowpacking}, with $l$ in place of $h$ and
$J\le(Ce^l)^{\dim V}$, bounds the number of matrix and next-row pairs by
$O(e^{2l\dim V})$. This step needs no row forecast at either endpoint of the
gap.

For each matrix and next patch there are $O(1+l)$ scale indices, by the quotient
norm bounds. A fine mesh at the next visit is at least a compact multiple of
$e^{-2l}$ times its present value. A relative mesh changes by $e^{-l}$. Pulling
back a unit vector gives gap expansion at most $C^2e^{2l}$. Thus the projected
planes have diameter at most $O(e^{4l})$ in units of their new mesh. The full
planes have diameter at most $O(e^{3l})$ in units of the new coarser mesh,
whenever it is present, since the fine mesh is then at most the coarser one at
the source. Smooth graph coordinates on the fixed patches give the
corresponding bounds on occupied cells, by covering an ordinary Euclidean ball.
The same estimate works for the single mesh $cd$ in
Section~\ref{sec:relative}. In particular the logarithmic cost is
$O_{\dim V}(l)+O_{\mathrm{patches}}(1)$, and neither constant uses the eventual
fine widths.

At a first visit of index $l$, send the initial cells outright and subdivide
the two terminal rows at scale $O(e^{-2l})$ to specify the first matrix by
continuation. This costs the same linear rate, plus a fixed parameter cost
once. The plane depths are $O(l+1)$ on the compact bounds, including in the
mixed case.

\subsection{From local counts to an averaged contradiction}\label{ss:averaged}

\begin{lemma}[Averaged counting]\label{lem:averaged}
Fix a terminal event $E$ of positive mass $p_0$ in one terminal chart. Let
$l_j$ denote its mass lost to source restrictions at~$j$, and let $r_j$ denote
the joint mass of remaining sources in $E$ and unsuccessful partners, with the
selected patch used at each source. Bars denote arithmetic means over
$1\le j\le N$. Assume the following, uniformly in the ergodic label, for a
mass exponent $I_0$ and a counting exponent $R_0$ on ordinary steps, with
$I_0>R_0\ge0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item At each label, the mass for any specified pair $(j,T)$ on the retained
hits is at most $Ce^{-(I_0-\gamma)j}$. Here and below one of finitely many
patches is included in the description.
\item For any current message, the following bounds hold for the block matrix
and next message jointly. For an ordinary step, the sum of the suprema in
Lemma~\ref{lem:weighted} is at most $C(1+h)^qe^{(R_0+\gamma)h}$, where $h$ is
the length of the step. Across a gap of length $l>h$, the unweighted number of
outcomes is at most $C(1+l)^qe^{Bl}$.
\item For initialization at index $l$ the corresponding bound is
$C_*(1+l)^qe^{Bl}$.
\end{enumerate}
One can increase $B,q$ using dimension alone. The compact and coarse patch
constant $C$ is fixed before~$h$. Only $C_*$ may depend on the eventual fine
widths, and it must be independent of~$N$. Take $0<3\gamma<I_0-R_0$ and write
\[
  i_0=I_0-\gamma,\qquad a=i_0-(R_0+2\gamma)>0,\qquad
  b=\max(0,\ B+\gamma-i_0).
\]
Take $h$ so large that $C(1+l)^q\le e^{\gamma l}$ for $l\ge h$ and
$ah>\log2$. The fine widths may be chosen afterwards. For
$L=\lfloor N/h\rfloor\ge1$, each offset $r=1,\dots,h$ gives $L$ sites
$r,r+h,\dots,r+(L-1)h$; ignore the remaining fewer than $h$ sites. Then, with
$C_h'$ independent of $L,N$ but allowed to depend on the fine choices,
\begin{equation}\label{eq:Wplus}
  p_0\,(ah-\log2)\,L\le2(a+b)\,N\,(\bar l+\bar r)+p_0\log(C_h'/p_0).
\end{equation}
In particular $\liminf_{N\to\infty}(\bar l+\bar r)$ is at least
$p_0\bigl(a-\log(2)/h\bigr)/\bigl(2(a+b)\bigr)$.
\end{lemma}

\begin{proof}
Use one offset at a time. On $E$ let $s_j$ be the pre-draw retention
probability times $q_j^{\mathrm{suc}}$, set to zero on excluded sources. Choose
a single patch at overlaps by a fixed rule before drawing the partner. Then
\[
  \int_E(1-s_j)\,d\rho=l_j+r_j .
\]
For a binary string $\sigma$ on the $L$ sites define its weight
\[
  w_\sigma=\int_E\ \prod_{\sigma_j=1}s_j\ \prod_{\sigma_j=0}(1-s_j)\ d\rho .
\]
These auxiliary weights sum to $p_0$, by expansion. They impose no independence
on the actual return times or matches. Write $m$ for the number of zeros of
$\sigma$, $g$ for the number of adjacent pairs of ones, and $j$ for the last
one, set to zero for the empty hit pattern.

\step{A bound for one pattern.} First fix an ergodic label and a nonempty
pattern. Partition the positive integrand by the histories of messages and
intervening matrices at the ones, including the initial matrix. These are
countably many Borel histories. For every ordinary edge in such a history,
bound the factor at its starting site by the corresponding~$d_o$. All other
factors are at most one. Each site is used at most once. The product of edge
weights therefore bounds the integrand along the history. Matrix composition
fixes the last return matrix, so by the mass bound the conditional mass of that
history is at most $Ce^{-i_0j}$ in the original measure, even if the pattern has later
zeros. We never normalize by the probability of a history.

Sum the products down the tree of histories. At each node, restricting to the
given prefix only removes candidates. Outgoing weights sum to at most the
ordinary bound, or the gap bound with unit weights. Initialization has the
stated separate cost. Induction on the tree depth thus bounds the sum by the
product of the step bounds. This works with countable branching, by positivity.

On a nonempty hit string the ordinary steps have total length~$gh$.
Initialization and all longer steps have total length $j-gh$. Their cost is at
most a fixed factor times $e^{(B+\gamma)(j-gh)}$, since the initialization
polynomial is bounded by a constant times $e^{\gamma l}$ for all $l\ge1$.
Multiply the resulting bound by $Ce^{-i_0j}$ and integrate the conditional
integral over labels. The right side is uniform, so no measurability of
maximizing candidates across labels is needed. With $w=w_\sigma$ we obtain
\[
  w\le C_*'\,e^{-ahg+b(j-gh)} .
\]
Increase $C_*'$ to at least one to include the no-hit string. Each miss
destroys at most two adjacent pairs. Thus $g\ge L-1-2m$, and
$j-gh\le h(1+2m)$ since $j\le hL$. With $t=2(a+b)h$ and
$C_h'=C_*'e^{(a+b)h}$ we obtain
\[
  w\le C_h'\exp(tm-ahL),
\]
also for strings ending in misses.

\step{Averaging over patterns.} Under the probability measure $w_\sigma/p_0$,
Jensen's inequality gives
\[
  \exp\bigl(ahL-t\,\EE m\bigr)\le\EE\exp(ahL-tm)\le2^LC_h'/p_0 .
\]
Moreover $p_0\,\EE m$ equals $\sum_j(l_j+r_j)$ on the sites of this offset, by
expanding the products with one zero prescribed. Take logarithms, multiply by
$p_0$ and average over offsets. The sites are disjoint across offsets and
$t/h=2(a+b)$, giving~\eqref{eq:Wplus}.
\end{proof}

\subsubsection*{Order of choices}
Fix $E$, $p_0$ and the dimensional constants $B,q$. Choose $\gamma$ as above
and set the budget for $\bar l+\bar r$ below $p_0a/(8(a+b))$. Choose the
compact bounds and coarse patches to meet their share of this budget. Next take
$h$ large enough for the fixed-block estimates, the polynomial overhead and
$\log(2)/h<a/2$. Choose the forecasts in Lemma~\ref{lem:forecast} to the
tolerances required by this $h$, and finally take $N$ large. The resulting
budget contradicts~\eqref{eq:Wplus}.

There are two distinct uses of compactness here. Only the charts, frame bounds
and coarse partition enter the per-step constant~$C$. The compact sets of
genuine terminal profiles used for the finite list can be chosen separately for
each of these finitely many patches. Neither a list index nor the test length
is sent. After $h$ is fixed, imposing the required mesh ratios at late indices
costs arbitrarily little mean mass, by the strict exponent gaps. At fixed
widths the starting index can depend on the widths, since deleting a fixed
initial segment costs $o(1)$ as $N\to\infty$.

\begin{proposition}[The discrete case is excluded]\label{prop:discrete}
At every stage $1\le k\le2n$ of Section~\ref{ss:sections}, the group $J_x$
cannot be discrete on a set of exceptional labels of positive mass.
\end{proposition}

\begin{proof}
The estimates above hold separately at each successful source for a given
partner label. By~\eqref{eq:sectionjac} the mass exponent is
$I_0=D_*+\Lambda$. Its excess over $R_0$ is $2\Lambda_k>0$ for $k<2n$, and $2$
for $k=2n$. Lemma~\ref{lem:averaged} and the order of choices give a
contradiction.
\end{proof}

In Sections~\ref{sec:mixed} and~\ref{sec:relative} a single kernel suffices at
each index, so Lemma~\ref{lem:domination} needs no comparison of selected
depths. Again we bound the outcomes for one fixed partner label and apply
Lemma~\ref{lem:weighted} before Lemma~\ref{lem:averaged}. The next partner can
be chosen afresh. Only an ordinary step uses a forecast.
% ---------- sec10 ----------
\section{A mixed absolute and relative direction}\label{sec:mixed}

This section treats the mixed case of Corollary~\ref{cor:trichotomy}, in which
the last scalar and a relative translation occur together. We use
\[
  0\le\ell<n,\qquad k=2n-\ell,\qquad E_i=F_i,\qquad F=F_k,\qquad G=F_{k-1},
  \qquad s=\dim S .
\]
The already free section is determined by
\[
  D=\spn(x,y,\Eh_\ell,S).
\]
Write $Q=K\ominus S$. Assume that the connected group of translations up to
scalar of the centered joint profile, in the last coordinate and $Q$, is a line
with both projections nonzero. The last coordinate is the quotient
$\Eh_{\ell+1}/\Eh_\ell$, identified with the dual of $F/G$ by the intersection
pairing. The whole discussion takes place on the positive invariant restriction
in question. All original ergodic labels $\eta$ are retained exactly.

\subsection{The plane supplied by the translation group}\label{ss:mixedplane}

The projection of the line to $Q$ is $U$-invariant, so we may choose a unit
vector $z_0$ there, with an orientation fixed measurably by~$\eta$. Denote by
$\hat v$ the vector in the last quotient which together with $z_0$ belongs to
this line. Thus the new direction is $\hat v+z_0$, independent modulo $D$ of
the choice of representative. The vector $\hat v$ in the quotient is flat along
the horocycle. It is finite and nonzero, and no moment of its length is
required.

By Lemma~\ref{lem:length} there is genuine volume along the mixed line. The
enlarged plane is
\[
  \Dt=\spn(D,\ \hat v+z_0),\qquad D_*=\dim\Dt=3+\ell+s .
\]
By Lemma~\ref{lem:newsections} there is section volume in $\Dt$ at fixed $y$
and fixed enlarged coset. The lifted positive planes through $\ell+1$ are fixed
on these sections. In fact, their classes modulo $y$ are fixed, by horizontal
comparison (Lemma~\ref{lem:secondrow}). The positive flag is isotropic, so
changing the first row by any of the free directions preserves orthogonality to
the flag, giving the same actual representatives. The same is true of $\hat v$
modulo $\Eh_\ell$, by the joint slice description. Thus these data are
admissible earlier labels. At a fixed $y$ the enlarged plane determines the
local coset, by intersecting with $\{\Omega(x,y)=1\}$.

\subsection{Two graph meshes}\label{ss:twomeshes}

Write $d=e^{-j}$, $T=A(a_j,Z)$, $Z=(x,y)=a_{-j}Y$, $Y=(X,Y_2)$. In the earlier
chart write the flat transport of $\hat v_Y$ as $\alpha\hat p$ modulo
$\Eh_\ell$, using bounded smooth flat sections in flag patches, with
$p=\pi\hat p$ bounded away from~$E_\ell$. These choices are independent of the
earlier first row on its section. We can use smooth sections of the absolute
quotient and their canonical lifts modulo~$\Eh_\ell$. At retained earlier hits
all lifted slopes are bounded. At terminal hits truncate $\hat v_Y$ above, and
its absolute quotient norm away from zero. These bounds lose arbitrarily little
mass. By the nondegenerate pairing between $E_{\ell+1}/E_\ell$ and $F/G$,
\[
  |\alpha|\asymp b_j,\qquad\log|\alpha|=-\lambda_{\ell+1}j+o_{\PP}(j),\qquad
  b_j=\|\Ta\colon F/G\longrightarrow F_Y/G_Y\| .
\]
Pairing constants here and below are uniform on the compact flag patches. We
work at late retained hits, where $|\alpha|$ is arbitrarily small. The limiting
enlarged plane contains the pure $z_0$ direction.

Put
\[
  Q'=Q\ominus\R z_0,\qquad\bar V=V/Q' .
\]
Project $\Dt$ to $\bar D\subset\bar V$ and record the remaining graph into $Q'$
in smooth frames. This projection is injective, since $\Dt\cap K=S$. The inverse
stays bounded at the earlier hits, by the limiting plane description. Choose
the absolute complement $\Na$ in a flat splitting from a patch of $\bar D$
alone. At a limiting patch center, $\bar D$ contains $K/Q'$ and projects onto
the absolute $(\ell+2)$-plane
\[
  P_\ell=\spn(\pi x,\pi y,E_\ell).
\]
Choose $\Na$ transverse to this last plane at the patch center. Then
$\Na\oplus Q'$ is complementary to $\Dt$ throughout a sufficiently small
neighborhood, by openness of transversality. Compactness gives a finite family.
The finite $P_\ell$ is not needed for this choice. Coordinate choices in the
kernel are allowed to depend on~$\eta$, in orthonormal frames.

\subsubsection*{The matching rule}
Record the sign and unit logarithmic bin of $\alpha$, the plane $\bar D$ at
mesh comparable to $cd|\alpha|$ fixed by this bin, and the $Q'$ graph at mesh
$c_{\mathrm r}d$. Use only coarse patches determined by the enlarged section
data in this resampling. In particular the actual normal $F$ can move on that
section. It is used in the transport estimate and is not an extra matching
condition. For $\ell>0$ include a full second-row bin of side $\eps_h$ in the
kernel and in the count. For $\ell=0$ use no such bin in the kernel. Two labels
in the same cells give a graph from the first enlarged plane to the second of
the form
\begin{equation}\label{eq:h0mixed}
  h_0=H+\Delta\colon\Dt\longrightarrow\Na\oplus Q',\qquad
  \|H\|\ll cd|\alpha|,\qquad\|\Delta\|\ll c_{\mathrm r}d+cd|\alpha| .
\end{equation}
The last term arises from changing the smooth domain frame. Resample from the
unweighted outer labels in these cells. The kernel depends on the labels only,
so it preserves their outer distribution, without any depth selection by~$x$.

\subsection{Projection and terminal displacement}\label{ss:mixedproj}

Take the projection $P_Y$ with kernel $T\Dt$, fixing~$Q$, with image
in~$Y_2^\perp$. Such a projection exists, since $T\Dt$ contains a row pairing to
one with $Y_2$, and $Q$ intersects its kernel trivially. Choose its image as
$Q$ plus the flat orthogonal complement of $Q+(T\Dt\cap Y_2^\perp)$ inside
$Y_2^\perp$. It is bounded on the terminal truncations, by compactness and the
bound away from zero on the absolute quotient of~$\hat v_Y$. At fixed
$(T,\Dt,y,\eta)$ it is independent of~$x$. Moreover
$P_YT\hat p=-z_0/\alpha$.

\begin{lemma}\label{lem:mixedPYT}
Let $q_j$ be the pulled-back representative of $F/G$ normalized in the earlier
chart, which has bounded norm by Corollary~\ref{cor:qj}. For any bounded row
$w$, on restrictions of arbitrarily high averaged probability,
\begin{equation}\label{eq:mixedPYT}
  \alpha\,P_YTw=-z_0\,\frac{\Omega(w,q_j)}{\Omega(p,q_j)}+o(1).
\end{equation}
\end{lemma}

From now on we normalize $q_j$ by dividing by $\Omega(p,q_j)$, so that
$\Omega(p,q_j)=1$. This factor and its reciprocal are bounded on the retained
patches, by the quotient pairing. Neither $p$ nor $\alpha$ is changed. No
normalization using the moving $q_j$ enters the selection of cells.

\begin{proof}
We prove a uniform operator estimate. Write $i=\ell+1$ and put
\[
  f_Y(w')=\Omega(w',\Ta q_j/\alpha),\qquad\cP_Y=P_Y+z_0\otimes f_Y .
\]
Although $f_Y$ can depend on the source and on $j$, its norm is bounded, since
$\|\Ta q_j\|\ll b_j\asymp|\alpha|$. By the exact definition of $P_Y$, the
operator
\[
  \alpha\,\cP_YT=\alpha\,P_YT+z_0\otimes\Omega(\,\cdot\,,q_j)
\]
vanishes both on the tautological plane and on $\Eh_i$ at the source. Indeed,
both terms kill $\Eh_\ell$, and on $\hat p$ their values are $-z_0$ and~$z_0$.
The two rows are killed by definition of the projection and because
$q_j\in B_Z$. The splitting off of the rows has bounded norm at the source. On
$\pi^{-1}B_Z$ the remaining quotient map satisfies
\[
  \|\alpha\,\cP_YT\|\ll|\alpha|\,
  \frac{\bigl\|\bw^{i+1}(T|_{\pi^{-1}B_Z})\bigr\|}{\Jac\bigl(T|_{\Eh_i}\bigr)} .
\]
To see this, adjoin each unit input to an orthonormal basis of~$\Eh_i$. Dividing
the transported wedge norm by the transported $i$-volume gives the distance of
the image to $T\Eh_i$, which $\cP_Y$ kills. The estimate therefore holds
simultaneously for all inputs. Since $r=\dim K\ge1$, the numerator has upper
rate $\Lambda_i+\max(\lambda_{i+1},0)$, by Lemma~\ref{lem:extrel}. The
denominator has lower rate $\Lambda_i$, by the absolute flag bound and bounded
lifts. With $\delta_i=\lambda_i-\max(\lambda_{i+1},0)>0$, the right side is at
most $C_\eps e^{-(\delta_i-\eps)j}$ on the retained growth bounds, for any fixed
$\eps>0$ after reducing their slack. For $i=n$ this uses $\delta_n=\lambda_n$.
The truncations of the representatives are only in averaged probability; no
exponentially small loss is asserted for those truncations.
\end{proof}

Put $R_T=T^{-1}P_YT$ and let $\pi_D$ be the projection onto $\Dt$ along the
chosen graph complement. Since $P_Y$ maps into $Y_2^\perp$, the compact
backward estimate $d\,\|T^{-1}|_{Y_2^\perp}\|=o_{\PP}(1)$
and~\eqref{eq:mixedPYT} give $\|R_Th_0\|=o(1)$. Solve
\[
  v_0=R_T\,h_0\,\pi_D(x+v_0),\qquad x'=\frac{x+v_0}{\Omega(x+v_0,y')} .
\]
This is a fixed linear equation before the radial division. It gives
$v_0=o(1)$, $v_0\in y^\perp$, and $x+v_0$ in the partner plane, since $R_T$ is
the identity modulo~$\Dt$. The inverse section Jacobian is bounded, by the
small perturbation and radial projection estimates of
Section~\ref{ss:correction}. The developed terminal displacement before the
radial adjustment is
\begin{equation}\label{eq:mixeddisp}
  d^{-1}Tv_0=-z_0\,\Omega(H_0x,q_j)+\Delta_0x+o(1),\qquad
  H_0=H/(d\alpha),\qquad\Delta_0=\Delta/d .
\end{equation}
Replacing $\pi_D(x+v_0)$ by $x$ here costs $o(1)$, since $d^{-1}P_YTh_0$ is
bounded. Choose the outer margins, the bounds on lifted slopes, the terminal
upper and lower quotient bounds and the cutoff for $\|q_j\|$ first.
Equation~\eqref{eq:mixeddisp} now gives a bound $C(c+c_{\mathrm r})+o(1)$
before division, with $C$ independent of the two mesh constants. Choose these
constants sufficiently small for interpolation. The radial factor is close to
one on small patches, since $v_0=o(1)$ and $y'$ is close to~$y$. Chart
continuation gives the common matrix. At fixed labels, the images for distinct
$T$ do not overlap, because the earlier partner and the terminal chart
determine~$T$. The inverse volume bound and preservation of the outer label
distribution therefore give terminal domination, including the original label,
with no sum over logarithmic bins.

\subsection{Forecast}\label{ss:mixedforecast}

First we make explicit which variables are fixed in a failing sequence. Use
earlier cubes as in Section~\ref{ss:compare}, now on the enlarged sections. At
fixed $j$ the partner label is drawn without reference to the first row.
Include in the data the original $\eta$, $S$, $z_0$, both second rows, the
source section and its frame, the earlier lifted positive flags through
$\ell+1$, the chosen $p,\hat p$, and the two scaled maps $H_0,\Delta_0$. All
these are functions of the two labels at the prescribed integer time. In
particular the transported quotient vector and $\alpha$ are constant on the
enlarged source section, by the mixed translation description. We exclude the
actual normal $F$, the matrix, the terminal points and $q_j$ from these data.

Before restrictions, the cube coordinate is uniform given the two labels.
Charge the terminal compact set and all exceptional transport events to the
original marginals before using the uniform cube coordinate. Indeed, every
displacement in the enlarged section annihilates the positive flag through
$\ell+1$, by isotropy. Its lifted representatives therefore stay fixed, as does
the line of the uncut quotient measure under recentering. Normalizing its
relative projection to $z_0$ fixes $\alpha$ in this frame. The projection used
in the correction is fixed given $(T,\Dt,y,\eta)$, since $Y_2=dTy$. Its
restriction to a mixed representative is determined by
$P_Y(\alpha T\hat p+z_0)=0$. No inverse power of $\alpha$ is applied
to~$\Delta$.

\subsubsection*{The estimates on moving domains}
Let
\[
  r_j=cd|\alpha|,\qquad t_j=c_{\mathrm r}d,\qquad\varphi(v)=\Omega(v,y)
  \ \text{on }\Dt .
\]
Use the bounded inverse of the projection to identify this domain with
$\bar D$ in the first line below. For any fixed $\tau>0$ the two tests, to be
established outside arbitrarily small averaged losses, are
\begin{equation}\label{eq:mixedtests}
\begin{aligned}
  &\bigl\|[H]_{\bar D}-\varphi\otimes[u\hat p]_{\bar D}\bigr\|\le\tau r_j,
   &&|u|\ll r_j,\\
  &\bigl\|\Delta-\varphi\otimes w\bigr\|\le\tau t_j,
   &&w=\Delta x\in Q',\quad\|w\|\ll t_j .
\end{aligned}
\end{equation}
Here brackets in the first line mean projection to $\bar V$ followed by passage
to $\bar V/\bar D$, and $(\varphi\otimes w)(v)=\varphi(v)w$. Omit the second
line when $Q'=0$. For $\ell=0$ include also the row test
\begin{equation}\label{eq:mixedrow}
  \dist(y'-y,\ S+\R z_0)\le\tau .
\end{equation}

The generator $[\hat p]_{\bar D}$ has norm bounded below. Indeed, the limiting
plane contains $K/Q'$ and projects to $P_\ell$, to which $p$ is uniformly
transverse. We may take $u$ by projecting $[Hx]_{\bar D}$ orthogonally onto that
generator. Replacing a proposed coefficient by this one, or $w$ by $\Delta x$,
costs only a bounded factor in the tolerance, since $\varphi(x)=1$.

\begin{lemma}[Mixed forecast]\label{lem:mixedforecast}
For every $\tau>0$ the tests \eqref{eq:mixedtests}, and for $\ell=0$ also
\eqref{eq:mixedrow}, hold outside arbitrarily small averaged loss.
\end{lemma}

\begin{proof}
\step{Testing a moving normal.} Apply Lemma~\ref{lem:finite-list} to the
terminal comparison. For fixed labels the alternatives are vectors
$az_0+z'$ with $z'\in Q'$, and a vanishing limiting time. The formulas for this
application are \eqref{eq:mixeddisp} and $dTy'=\Omega(x,y')Y_2+o(1)$. The
errors can be made smaller than any prescribed fixed threshold outside
arbitrarily small mass, using sufficiently narrow full row bins first when
$\ell>0$.

For $\ell=0$ the time conclusion gives $|\Omega(x,y'-y)|\ll\zeta$ at all
retained rows. The graph comparison gives $\dist(y',\Dt)\ll r_j+t_j$. The
radical of the form on $\Dt$ is then $S+\R(\alpha\hat p+z_0)$, at distance
$O(|\alpha|)$ from $S+\R z_0$. In fact, the mixed vector is perpendicular to
both rows and the restricted form has rank two. The linear strip argument in
the proof of Lemma~\ref{lem:forecast}, applied to $\Omega(\cdot,y'-y)$, gives
the row forecast up to a fraction $O_\tau(\zeta)$ once $|\alpha|+r_j+t_j$ is
sufficiently small.

For the other two tests put
\[
  \mathsf B_a=\bigl[H_0+a\,\varphi\otimes\hat p\bigr]_{\bar D},\qquad
  \mathsf B'_{z'}=\Delta_0-\varphi\otimes z' .
\]
Here $H_0$ in the first formula is lifted by the fixed complement $\Na$ used
for the graph, with the same domain identification as above. On rows assigned
to the alternative,
\[
  |\Omega(H_0x+ap,\ q_j)|\le\zeta,\qquad\|\mathsf B'_{z'}x\|\le\zeta .
\]
The plus sign in the first test comes from the minus sign
in~\eqref{eq:mixeddisp}. A failure at fixed tolerance implies a fixed positive
lower bound for at least one of the two operator norms for each alternative, at
late visits. Indeed, the factors returning them to the graph meshes are
$d\alpha$ and $d$, and $|a|\ll c+O(\zeta)$, $\|z'\|\ll c_{\mathrm r}+O(\zeta)$,
by choosing centers from actual displacements. Evaluating at $x$ changes the
proposed constant in the second test to $\Delta x$ at cost at most $d\zeta$.
The same evaluation and bounded projection onto $[\hat p]_{\bar D}$ give the
prescribed choice of $u$ if the first operator norm is small.

\step{The length test.} Use a test length $R=Lu$ and resolution $\zeta$ as in
the proof of Lemma~\ref{lem:forecast}, with $u$ now an integer. The second
operator is handled by a linear strip. If the first norm is bounded below,
discard the strip $\{\|\mathsf B_ax\|\le e^{-u}\}$, of fraction
$O_\tau(e^{-u})$. At every remaining row the absolute covector
$\Omega(H_0x+ap,\cdot)|_{F(x)}$ has norm $\gg e^{-u}$, once $|\alpha|$ is
sufficiently small compared with $e^{-u}$. In fact, for bounded $v$,
\[
  \|[v]_{\bar D}\|\ll\dist\bigl(\pi v,P_\ell(x)\bigr)+|\alpha|,\qquad
  P_\ell(x)=\spn(\pi x,\pi y,E_\ell).
\]
To see this, subtract a bounded lift of the projection to $P_\ell(x)$, using
$x,y,\Eh_\ell$. The remaining kernel component modulo $Q'$ is in $S+\R z_0$,
where $z_0$ represents $-\alpha\hat p$ modulo~$\bar D$. A fixed bounded
splitting lifts the absolute remainder. Finally $F(x)=P_\ell(x)^\perp$, with
compact norm comparisons.

Along each chord parallel to $y$, both $F(x)$ and $G(x)$ are fixed. Use the
cofactor pencil on this chord, with quotient generator paired to one with~$p$.
Its initial normalization at any remaining center is $\gg e^{-u}$, by the
preceding bound. The prefix estimate and the simultaneous test of
Section~\ref{ss:compare} apply exactly on that chord, giving length
$O(e^{-\delta u})$ for some $\delta>0$. Here $k=2n-\ell\ge2$. No extension from
a center to a neighboring cell is needed, since the section is exactly flat
before restrictions. Fubini's theorem and summation over the bounded list
finish the finite estimate. The order is to fix the compact bounds, take $u$
large, and then make the comparison errors and $|\alpha|$ small. This gives no
uniform rate in the late visit index.
\end{proof}

\subsection{The two exponents}\label{ss:mixedcosts}

On compact endpoint patches the volume of $T$ on $\Dt$ is comparable to its
volume on~$\Eh_\ell$. Indeed, use the frame
$x,\ y,\ \Eh_\ell,\ S,\ \alpha\hat p+z_0$, with bounded bases for the
intermediate spaces. The first two scalings cancel, and the last vector maps to
the terminal mixed vector modulo $T\Eh_\ell$. All these frames are uniformly
transverse on our restrictions; at the earlier end this is because the last
vector tends to~$z_0$. Thus the mass exponent is $D_*+\Lambda_\ell$, by
the first-row section Jacobian~\eqref{eq:sectionjac}, with $\Lambda_0=0$.

\subsubsection*{Matrices and rows}
Fix the two patches, the current message and one partner label. For $\ell>0$
take $\rb=\eps_h$ and one successful source as reference, with $b=y_0$ and
$R=\Dt_0$. The two meshes give a gap $O(r_j+t_j)$ to $R$, using the largest
widths in the common logarithmic bin. At fixed $h$ and $\eps_h$, restrict to
visits with $r_j+t_j\le\eps_he^{-4h}$. The distance and radius assumptions of
Lemma~\ref{lem:rowpacking} follow, since $y_i\in\Dt_i$ and all the rows are in
one bin. The same frame determinant as above at a backward block, now with both
ends in earlier patches, gives $\Jac(A_i|_{\Dt_i})\ll e^{(-\Lambda_\ell+\eps)h}$
on good blocks. Here the mixed vector maps to the next mixed vector modulo the
new lifted $\ell$-plane. Changing the reference plane as in
Remark~\ref{rem:refplane} costs a bounded factor. Thus the number of matrix and
next-row pairs is at most $Ce^{(D_*-\Lambda_\ell+\eps)h}$.

For $\ell=0$ use $\rb=1$, $b=y'$ and $R=S+\R z_0$. Both $S$ and $z_0$ are fixed
at the original ergodic label. Use the row prediction \eqref{eq:mixedrow} at
tolerance $e^{-12h}$ and $J=1$. There are at most $Ce^{(s+1)h}$ matrices and no
second-row bins. The mass exponent is $s+3$.

\subsubsection*{Two simultaneous successor estimates}
Fix one of the matrices $A$ just counted, with induced map $\bar A$
modulo~$Q'$. The subscript $1$ denotes the next visit, at $j+h$. Since $A$ fixes
$z_0$ and carries the actual mixed vector to its next representative modulo
$\Eh_{\ell,1}$, we have
\[
  A\hat p\equiv(\alpha_1/\alpha)\,\hat p_1\pmod{\Eh_{\ell,1}},\qquad
  e^{-h}\ll|\alpha_1/\alpha|\ll e^h .
\]
For the inequalities, take the absolute quotient by $E_\ell$ at the two ends,
and use bounded frames and both compact norm bounds. Thus
\[
  r_{j+h}=e^{-h}|\alpha_1/\alpha|\,r_j\gg e^{-2h}r_j,\qquad t_{j+h}=e^{-h}t_j .
\]

Take $\tau=e^{-12h}$ and, if $Q'\ne0$, require $r_j/t_j\le e^{-10h}$ on late
visits. Apply Lemma~\ref{lem:transportplane} first in $\bar V$ to the projected
graph, with main vector $u\hat p$, then in $V$ to the full graph, with main
vector $w$ alone. In the latter quotient the entire $H$ term has norm $O(r_j)$,
and $Aw=w$. This gives
\begin{align*}
  \gap(\bar A\bar D,\ \bar A\bar D')&\ll e^{-h}r_j|\alpha_1/\alpha|+
    e^{2h}\tau r_j\ll r_{j+h},\\
  \gap(A\Dt,\ A\Dt')&\ll e^{-h}t_j+e^{2h}(\tau t_j+r_j)\ll t_{j+h} .
\end{align*}
The second comparison is needed only for $Q'\ne0$. Both estimates use
$\Omega(A^{-1}v_1,y)=e^{-h}\Omega(v_1,y_1)$. In particular no error of size
$t_j$ is divided by~$r_j$.

The graph into $Q'$ depends Lipschitz continuously on the full plane on these
patches: choose a nonsingular square minor of the projected frame and multiply
the $Q'$ rows by its inverse. This gives the coarse mesh for the graph when its
domain also varies, without a bound on $t_j/r_j$.

Both partner images are fixed for this matrix, even though the projected inputs
used to produce terminal partners may vary. This gives boundedly many successor
graph cells per patch and logarithmic bin. There are $O(1+h)$ choices of sign
and logarithmic bin. Apply Lemma~\ref{lem:weighted} to the common label
distribution and use the gap estimate of Section~\ref{ss:successor}, retaining
$r_j\le t_j$ when both meshes are present.

\begin{proposition}[The mixed case is excluded]\label{prop:mixed}
At every positive stage $0\le\ell<n$, the mixed alternative of
Corollary~\ref{cor:trichotomy} cannot hold on a set of exceptional labels of
positive mass.
\end{proposition}

\begin{proof}
The strict differences between the mass and counting exponents before
losses are $2\Lambda_\ell$ for $\ell>0$, and $2$ for $\ell=0$. Apply
Lemma~\ref{lem:averaged}.
\end{proof}
% ---------- sec11 ----------
\section{The relative directions at exponent zero}\label{sec:relative}

This section treats the step between the absolute directions of positive
exponent and those of negative exponent. We use the standing height,
backward-average, lift and comparison hypotheses. Work on an exceptional
restriction with the exact ergodic label~$\eta$, let $S\subset K$ be the
connected stabilizer for translations of the first row by kernel vectors
(Definition~\ref{def:S}), and put $s=\dim S$, $Q=K\ominus S$. Use one dimension
$s$ at a time, supplying measurable orthonormal frames with the label. The
allowed relative translations modulo $S$ form a countable subgroup. By
Lemma~\ref{lem:genericpair}, two generic points of this label related by
$a_qR_z$ have $q=0$, and $R_z$ stabilizes the label.

\begin{proposition}[Relative directions]\label{prop:relative}
Suppose that there is section volume at the stage
\[
  D=\spn(x,y,\Eh_n,S),\qquad x\in D,\quad\Omega(x,y)=1,
\]
given $y$, $D$, $\eta$, with the corresponding transported section volume at
earlier indices. Here $E_n$ is the positive Lagrangian in the balanced space
and $\Eh_n$ its backward contracting lift; both are absent when $n=0$. Then
$S=K$ almost surely.
\end{proposition}

The proof occupies the rest of this section. We assume $Q\ne0$ and derive a
contradiction.

\subsection{Finite complementary planes}\label{ss:complementary}

At $Z=a_{-j}Y=(x,y)$ write $Y=(X,Y_2)$, $T=A(a_j,Z)$ and $d=e^{-j}$. In the
terminal chart choose an $n$-plane $C_Y\subset Y_2^\perp$ pairing nonsingularly
with the terminal $E_n$, depending only on $Y_2$ and $E_n$ in flat frames; for
example, use the minimum flat norm right inverse of the pairing map
to~$E_n^*$. On compact terminal hits these pairings are uniformly conditioned.
The pullback
\[
  C_j=T^{-1}C_Y
\]
is determined by the two charts and $T$, $y$, $D$, since
$(\pi D)^\perp=E_n(Z)$ and $\Ta E_n(Z)=E_n(Y)$. When $n=0$ set $C_Y=C_j=0$ and
omit the following growth argument.

On compact hits $C_j$ is the image of the relative splitting of
Section~\ref{ss:prefix}. Taking $R=j$ in~\eqref{eq:prefix} gives
$\|T|_{C_j}\|=o_{\PP}(1)$. Here the quotient map on $C_j$ is bounded, and the
two endpoint norm comparisons are uniform on compact sets.

\subsection{Transversality at the neutral exponent}\label{ss:neutral}

Assume $n>0$ and $r=\dim K>0$, and put
\[
  \cB=\pi^{-1}B\ \text{in }V,\qquad d_0=n+r .
\]
On affine regular points let $N=\Eh^-$ be the lifted forward contracting
balanced Lagrangian. Consider the essential linear span
\[
  \cW_Z=\spn_{\mathrm{ess}}\Bigl\{\bw^n\bigl(A(g,Z)^{-1}N_{gZ}\bigr):\
  g\in\SL\Bigr\}\subset\bw^nV_Z .
\]
Each entry in braces denotes a line. This is the smallest subspace containing
the lines for almost every $g$ in Haar measure. It is measurable, for example
as the range of the integral of the orthogonal projections onto these lines
against an equivalent probability measure. Right translation makes it
equivariant. Its dimension is constant almost everywhere, and the determinant
line of this subspace is an invariant tensor line, by exterior alternation.
Extend by positive scaling on the cone.
By~\cite[Definition~2.2 and Theorem~1.2(1)]{EFW18}, its stabilizer contains
every shear
\begin{equation}\label{eq:shears}
  v\longmapsto v+f(\pi v),\qquad f\colon B_Z\to K,
\end{equation}
where $f$ is extended by zero on the absolute tautological plane. These shears
preserve the relative tautological plane, act identically on~$K$ and induce the
identity on absolute cohomology. Stabilizing the determinant line preserves
$\cW_Z$. This use of the hull concerns the full relative tangent bundle. No hull
computation on a moving complement is needed.

The same span is obtained for $g=u_s$. Indeed, $N$ is equivariant under the
lower triangular group by its forward characterization, and multiplication of a
lower triangular element by $u_s$ gives the open Haar-conull cell, with the
central sign included. Fubini's theorem gives this assertion before
fixing~$Z$.

\begin{lemma}[Transversality in degree $d_0$]\label{lem:neutral}
At an affine regular point the unique fastest $d_0$-wedge in $\cB$ has exponent
$\Lambda_n$, and the lower space consists of the wedges whose exterior product
with the volume line of $N=\Eh^-$ vanishes. For almost every affine center
there is no nonzero simple wedge in the common lower space along the horocycle.
\end{lemma}

\begin{proof}
The top plane is $\Eh^++K$, and the other exterior components each contain a
factor from~$N$. This gives the first assertion.

Let $P$ be any $d_0$-plane in $\cB$, and put $b=\dim(P\cap K)$, $U_0=\pi P$.
Then $\dim U_0=n+r-b$. We claim that the essential span $\cW_Z$ contains a
volume line transverse to~$P$.

The absolute projection of the essential span contains the volume lines of all
Lagrangians. (This follows also by forming the essential span of the projected
lines directly.) Indeed, it is equivariant on $B$, hence symplectically
invariant, by the determinant-line argument in the proof of
Lemma~\ref{lem:nowedge}. It contains a Lagrangian volume line, and the
symplectic group is transitive on Lagrangians. There exists a Lagrangian
$\mathsf L$ with $\mathsf L+U_0=B$: apply the isotropic pairing construction in
the proof of Lemma~\ref{lem:nowedge} to $U_0^{\perp_B}$, of dimension $n-r+b$,
and extend the testing isotropic plane to a Lagrangian. This includes dimension
zero. The condition of failing to span $B$ with $U_0$ is linear on the volume
wedge of an $n$-plane, in the sense of a system of linear equations: contract
it by a basis wedge of the annihilator of $U_0$ and test for zero.
Consequently some actual pulled-back plane $N'$ whose volume line is in
$\cW_Z$ projects injectively to a Lagrangian with
$\dim(\pi N'\cap U_0)=r-b$. Otherwise all projected lines in the essential span
would satisfy the vanishing equations.

On this last intersection take the difference of the lifts in $N'$ and $P$,
modulo $P\cap K$. By a shear $B\to K$ as in~\eqref{eq:shears} one can change
this map to any isomorphism onto $K/(P\cap K)$, since the dimensions agree. The
resulting sheared $N'$ meets $P$ trivially, and its wedge belongs to $\cW_Z$ by
the full relative shear invariance proved above. This gives the claim.

Since $\cW_Z$ is also the essential span over the horocycle, a volume wedge of
$P$ cannot annihilate it. The conull condition is on the center, before $P$ is
chosen.
\end{proof}

\begin{remark}[Which measure supplies transversality]\label{rem:whichlaw}
The invariant line used here is formed on the affine base, before any
stationary extension or choice of a test plane. The decaying space $N$ is
intrinsic. For a fixed lower triangular element $h$, $a_tha_{-t}$ stays bounded
for $t\ge0$. Distortion in the relative bundle along this comparison is
subexponential for almost every affine base point, by the polynomial systole
bound of Lemma~\ref{lem:shear}, the affine systole moment and summability at
integer times. Thus forward exponential decay characterizes the same
transported subspace at both points, for almost every pair by Fubini's
theorem. This justifies the reduction of the essential span from Haar measure
to the horocycle, including the central sign. Formation of the span commutes
with projection. Indeed, the annihilator of its image consists of exactly the
linear forms whose pullbacks kill the generating lines almost everywhere.

The subspace and its determinant line descend without choosing an ordering of
the zeros. The full relative tangent hull preserves that line after extension
to the cone. Indeed, a map $I+f\pi$ with $f$ zero on the tautological plane
fixes the kernel pointwise and induces the identity on absolute cohomology. It
thus satisfies all three stabilizer conditions
of~\cite[Theorem~1.2(1)]{EFW18}. Projecting a stationary measure on a finite
labelled cover to the affine measure downstairs suffices to pull back the conull
assertion. There is no use of a hull theorem for the stationary lift. Since the
annihilator assertion holds for all simple wedges at each such base point,
there is no need to intersect plane-dependent conull sets.
\end{remark}

\subsubsection*{Bounded increments for relative volumes}
Here is a norm that allows the walk argument of Section~\ref{sec:uniform}
despite the one-step relative shear. In degree $d_0$ let
\[
  \|w\|_{*,Z}=\sup_{g\in\SL}\frac{\|\bw^{d_0}A(g,Z)\,w\|_{J,gZ}}{\|g\|^{4d_0}},
\]
where the denominator uses the ordinary matrix operator norm. By
Lemma~\ref{lem:shear}, $r_{gZ}\ge r_Z/\|g\|$ and the $J$-operator norm of
$A(g,Z)$ is at most $Cr_Z^{-2}\|g\|^3$. Thus the supremum is continuous, by
locally uniform decay at infinity, and
\[
  \|w\|_J\le\|w\|_*\le C^{d_0}\,r_Z^{-2d_0}\,\|w\|_J .
\]
The logarithmic distortion for $h\in\SL$ is at most $4d_0\log\|h\|$ in absolute
value, by changing $g$ to $gh$ and using $\|h^{-1}\|=\|h\|$. The norm is on the
exterior space itself; it need not come from an inner product. Its logarithmic
ratio to the $J$ norm is sublinear along typical affine integer orbits, by the
systole moment and summability.

\begin{lemma}[Forward growth in degree $d_0$]\label{lem:Rgrowth}
For every initial distribution of $d_0$-planes in $\cB$ over $\rho_{i+N}$,
chosen before an independent shear $s$ uniform on $[-1,1]$, and for a nonzero
volume wedge $w$ of that plane,
\begin{equation}\label{eq:Rgrowth}
  \Bigl|\log\frac{\|\bw^{d_0}A(a_Nu_s,Z)\,w\|_J}{\|w\|_J}-\Lambda_nN\Bigr|
  \le\eps N
\end{equation}
off mass $C_\eps e^{-c_\eps N}$.
\end{lemma}

\begin{proof}
Run the forward walk on $d_0$-planes in $\cB$ with the logarithmic increment of
the norm $\|\cdot\|_*$ on the determinant line, and follow the proof of
Lemma~\ref{lem:growth}. In detail, the plane fibers are compact, the increment
in the new norm is continuous and uniformly bounded on the step set, and the
base occupation bound is unchanged. Any stationary limit obtained from a
subexponential deviation projects to the affine measure downstairs and is
invariant under $U$ and $a_1$, by the same convolution calculation. The
indicator of the lower space is $a_1$-invariant, and therefore $U$-invariant
modulo this limit, by the $L^2$ argument in the proof of
Lemma~\ref{lem:growth}. Positive lower mass would contradict
Lemma~\ref{lem:neutral}. The mean diagonal increment is consequently
$\Lambda_n$, by bounded convergence. The shear increment has mean zero, by
symmetry. This gives exponential concentration in the star norm, first for the
walk and then for the single shear by density domination. The two base
marginals before restrictions are $\rho_{i+N}$ and $\rho_i$, so the displayed
comparison of norms and the uniform systole moment allow the switch to the $J$
norm, after reducing the slack. No estimate of $J^{-1}$ outside compact sets is
used.
\end{proof}

\begin{lemma}[Two intervals with a common subplane]\label{lem:Ntwo}
At an earlier center put $P_+=\Eh_n$. Let $K_0$ range over all hyperplanes of
$K$, and choose any volume wedge $p_0$ of $P_++K_0$. Take affine pencils
$W(s)=v+sw$ with $v,w\in p_0\wedge\cB$ and $\|v\|_J+\|w\|_J=1$; in particular
every nonzero input is simple. Let $1<D_{\mathrm{loss}}<2$, let $L\ge2$ be a
fixed integer, and let $R=Lm\le j$. Outside mass $Ce^{-cm}$ under $\rho_j$,
simultaneously for all these pencils and hyperplanes,
\begin{equation}\label{eq:Ntwo}
  \Bigl|\bigl\{s\in[-1,1]:\ \|(\bw^{d_0}A(a_Ru_s,Z))\,W(s)\|_J<
  e^{\Lambda_nR-D_{\mathrm{loss}}m}\bigr\}\Bigr|\le Ce^{-cm}.
\end{equation}
\end{lemma}

\begin{proof}
We follow the proof of Proposition~\ref{prop:twointerval} and verify the
changed first-interval estimate. In the notation $b,t,s$ of that proof, write
$A'=A(a_mu_b,Z)$. Outside exponentially small mass, uniformly over $K_0$,
\[
  \Jac_J\bigl(A'|_{P_++K_0}\bigr)\gg e^{(\Lambda_n-2\eps)m},\qquad
  \|(A')^{-1}\|_J\ll e^{(1+\eps)m}.
\]
For the first bound take an orthonormal absolute frame in $E_n$, lift it into
$P_+$, and adjoin an orthonormal frame in~$K_0$. Its initial volume is at most
$e^{\eps m}$ up to a constant, and its final volume is at least the absolute
$n$-volume, by the component with all $n$ absolute slots. The absolute bound
follows as in Section~\ref{sec:twointerval}. For the initial volume, the lift
series~\eqref{eq:liftseries} has slope at most $e^{\eps m/n}$ up to a constant,
outside exponentially small mass, by the lift estimate in the proof of
Proposition~\ref{prop:flags}. The second inequality follows from the explicit
bound~\eqref{eq:shear} at the two endpoints and the systole moment there. These
bounds concern the original measure, before any pencil test.

On adjoining one direction to $P_++K_0$ the additional volume ratio is at least
$\|(A')^{-1}\|_J^{-1}$, by the distance formula. Thus the first-interval loss
exponent is $1$ in place of $\gamma$, with arbitrarily small slack. The
second-interval estimate is~\eqref{eq:Rgrowth} applied to the transported simple
wedge at the intermediate base point, before drawing~$t$. The change of input
costs $O(e^{(\Lambda_n+\eps)R-2m})$, by the degree $d_0$ bound of
Lemma~\ref{lem:extrel} and the bounded-time shear at the start, allowing
$e^{\eps R}$ distortion for the latter by the systole moment and reducing the
two slacks first. Choosing all slacks small compared with
$(D_{\mathrm{loss}}-1)/L$ and $(2-D_{\mathrm{loss}})/L$ proves the integrated
estimate.

The parameters form a compact family, locally trivialized using orthonormal
frames for $K$ and $P_+$ and projection to the complement of $P_++K_0$. The
latter has constant dimension when $P_+\cap K=0$. The finite-maximum and
closedness arguments of Proposition~\ref{prop:twointerval} now
give~\eqref{eq:Ntwo}, including transfer at limits where this transversality
holds.
\end{proof}

\subsubsection*{Transport of the actual complement}
The prefix estimate~\eqref{eq:prefix} shortens the last-slot argument. Use
$S^{[j]}$ with image $C_j$ and the fixed terminal cutoff. A uniform moment
controls its norm at the earlier center. In particular this gives
transversality on compact earlier hits after a further fixed cutoff. In fact,
the quotient map kills $D+Q$ and is a left inverse on the chosen
representatives. For $1\le R\le j$ we have
\[
  \|T_RS^{[j]}\|_J\le e^{-(\lambda_n-\eps)R}
\]
off exponentially small original mass in~$R$. Removing the actual $y$
coordinate by the projection $\cP$ to $\cB$ commutes with transport between
fibers and does not increase the $J$ norm. Indeed, $y$ is harmonic, and its
absolute direction is orthogonal to~$B$. We need only the tangent degree
$d_0-1$ upper bound of Lemma~\ref{lem:extrel}. No estimate of the ambient
inverse of $J$ at time $R$ is needed.

For clarity, let $\xi$ be a unit covector on $K$ killing $S$, and
$K_0=\ker\xi$. Write $\Gamma_j$ for the projection to $Q$ along $D+C_j$. At a
source row let $w$ be a bounded input, and write $w_\cB$ for its projection
along $x,y$ onto~$\cB$. The norm is bounded on the compact earlier chart. If
$|\xi\,\Gamma_jw|\le v$, decompose
\[
  w_\cB=e+z+\cP S^{[j]}\theta+uz_*,\qquad e\in P_+,\quad z\in K_0,\quad
  \|\theta\|\ll1,\quad|u|\le v,
\]
where $z_*$ is a unit kernel vector with $\xi(z_*)=1$. Indeed,
$\theta=\Omega(\pi w,\cdot)|_{E_n}$, and subtracting the splitting leaves a
vector in $P_++K$. This uses only the Lagrangian property. The kernel component
agrees with $\Gamma_jw$ modulo~$S$. For any bounded volume wedge $p_0$ of
$P_++K_0$, wedging and using the identity on the kernel now gives
\begin{equation}\label{eq:Uupper}
  \bigl\|(\bw^{d_0}T_R)(p_0\wedge w_\cB)\bigr\|_J\ll
  e^{(\Lambda_n+\eps)R}\bigl(e^{-(\lambda_n-\eps)R}+v\bigr).
\end{equation}
All the bounds precede conditioning on a row or label. In particular the
quotient input need not have been fixed before the trajectory. The small-norm
test~\eqref{eq:Ntwo} is simultaneous, and the upper bound here uses operator
norms.

\subsection{Relative matching and the counting bound}\label{ss:relmatching}

At a fixed exact label and fixed patches, resample from the outer plaque
measure in the same cell of $D$ of side $cd$, with no random depth. Choose
compact transverse bounds before a sufficiently small fixed~$c$. Write $D'$ as
the graph of $H\colon D\to V/D$, using a smooth complement containing~$Q$. The
graph kills $S$ exactly. With $C_j$ as above, project $x$ to $D'$ along
$C_j\oplus Q$ and divide by the pairing with~$y'$. Before that division the
correction is $v_0=v_C+v_Q$ with $v_C\in C_j$, $v_Q\in Q$, both $O(cd)$, and
\[
  v_Q=\Gamma_j(Hx)+O\bigl((cd)^2\bigr),\qquad
  \Gamma_j\colon V\longrightarrow Q\ \text{ the identity on }Q
  \text{ and zero on }D+C_j .
\]
This is the graph equation, since the projected input in $D$ changes by
$O(cd)$. For fixed labels and matrix the projection is linear and differs from
inclusion by $O(cd)$. The radial change of sections has bounded inverse
Jacobian on the chosen small patches. Also $d^{-1}Tv_C=o(1)$ and $Tv_Q=v_Q$.
The computed terminal points belong to a common enlarged chart, by
interpolation, using $dTy'=\Omega(x,y')Y_2+o(1)$ from subunit balanced growth
with its relative shears. For the second marginal apply the fixed-matrix inverse
volume rule of Lemma~\ref{lem:domination}, since different matrices have
disjoint earlier output images in the two specified trivializations, and the
label kernel preserves the outer measure. Thus both terminal labels are genuine
in joint limits. Before endpoint restrictions the source row is volume on the
plaque given all earlier labels and the graph difference, as the match uses no
first-row data. In fixed source cubes keep $H/d$, $y$, $y'$, $D$, $S$, $\eta$
with the labels. The varying $C_j$, the matrix and the endpoints are excluded.
By the correction formula, in any limit where the parameters converge, the
terminal points are related by the limit of
$a_{-\log\Omega(x,y')}\,R_{\Gamma_j(Hx/d)}$.

\begin{lemma}[Relative forecast]\label{lem:relforecast}
For every $\tau>0$, outside arbitrarily small averaged loss there is $w\in Q$
with $\|w\|\ll cd$ such that, with $\varphi=\Omega(\cdot,y)|_D$,
\begin{equation}\label{eq:relforecast}
  \bigl\|[H]_{V/D}-\varphi\otimes[w]_{V/D}\bigr\|\le\tau cd,\qquad
  \dist\bigl(y'-y,\ \Eh_n+S\bigr)\le\tau .
\end{equation}
\end{lemma}

\begin{proof}
Include $S$, $Q$, $\eta$ and the generic points in the compact terminal graph.
By Lemma~\ref{lem:finite-list}, at each fixed label the possible pairs
\[
  \bigl(-\log\Omega(x,y'),\ \Gamma_j(Hx/d)\bigr)
\]
are within $\zeta$ of at most $M_0$ pairs $(0,z_i)$ with $z_i\in Q$, once the
comparison errors are small enough. Here the terminal points and $\Gamma_j$ can
vary.

Fix a pair of section labels. For an alternative $z_i$ define
\[
  \mathsf B_i=H/d-\varphi\otimes z_i,\qquad\beta=\Omega(\cdot,y'-y)|_D .
\]
If the graph forecast fails at a fixed relative tolerance, then
$\|[\mathsf B_i]_{V/D}\|\ge\sigma>0$ for every $i$, with $\sigma$ depending on
the fixed mesh constant and the tolerance. Indeed, $\|z_i\|=O(c)$ up to
$O(\zeta)$ for centers chosen among the actual displacements, and only late
visits are used. If the row forecast fails, then $\|\beta\|\ge\sigma'$ at late
visits. To see this, note that $\dist(y',D)=O(cd)$, and that on $D$ the
restriction of the form has a uniformly bounded inverse modulo its radical, by
the nondegenerate pair of rows. The time bound implies $|\beta(x)|\ll\zeta$ at
the considered rows. The linear strip estimate therefore handles row failure.

For the graph test assume $n>0$. Use an orthonormal basis
$\xi_1,\dots,\xi_{\dim Q}$ of $Q^*$, extended by zero on~$S$. Take
\[
  R=Lm,\qquad L\lambda_n>D_{\mathrm{loss}}+2,\qquad
  \zeta=e^{-(D_{\mathrm{loss}}+2)m},
\]
where $D_{\mathrm{loss}}\in(1,2)$ is the test loss in~\eqref{eq:Ntwo}. The
common intersection of the spaces $D+\ker\xi_i$ is $D$, and
\[
  \dist(w,D)\le C\max_i\dist(w,\ D+\ker\xi_i).
\]
Here the kernel is in~$K$. This follows in the bounded direct sum of $D$, $Q$
and an absolute complement, using compact lift slopes. Fix one alternative,
denoted $z_a$ to distinguish it from a coordinate index. The rows with
$\dist(\mathsf B_ax,D)\le e^{-m}$ have fraction $O_\sigma(e^{-m})$. For each
remaining row some coordinate has
$\dist(\mathsf B_ax,\ D+\ker\xi_i)\gg e^{-m}$. Slice this set by chords parallel
to~$y$, working on intervals of horocycle length at most one. At one retained
center of a nonempty slice take a unit wedge $p_0$ of $P_++\ker\xi_i$. Then
\[
  p_0\wedge\bigl(\mathsf B_a(x+ty)\bigr)_\cB
\]
has pencil normalization at least a compact multiple of $e^{-m}$, by the
distance formula at $t=0$. All other rows of the slice assigned to this
alternative satisfy $|\xi_i\,\Gamma_j\mathsf B_a(x+ty)|\le\zeta$, with their own
$\Gamma_j$. The wedge $p_0$ is the same in flat coordinates and is bounded in
the chart along the interval. Hence~\eqref{eq:Uupper} places every such
retained row in the strict test at the chosen center, for large~$m$; use
$2\eps L<1/2$. The length is $O(e^{-c_1m})$. Integrate over the other
coordinates and sum over the finitely many coordinates and alternatives. For
$n=0$ one has $V=D+Q$, so that $[\mathsf B_ax]_{V/D}$ is already $O(\zeta)$, and
there is only a strip test.

After the indicated tests, the failing fraction on this pair of labels is
\[
  O_\sigma\bigl(M_0e^{-c_2m}\bigr)\qquad\text{for some }c_2>0 .
\]
The tests themselves cost $O(e^{-c_3m})$ in the unrestricted experiment, for
$j\ge Lm$. Fixed compact
losses and the geometric approximation errors at the chosen $\zeta$ are
separate. First choose the compact bounds, then $m$, then sufficiently late
visits. The conditional first row before restrictions is exactly flat. The
bound integrates over the labels without a measurable choice of centers, since
only the measurable failure mass is integrated. This proves the two forecasts
directly, with $w=dz_a$. The argument gives no speed for the terminal
compactness modulus.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:relative}]
If $Q=0$ there is nothing to prove, so assume $Q\ne0$.

\step{The counting bound.} Fixing the reference plane in the count below does not enter
the label resampling. Fix the partner label and the pair of patches as in
Section~\ref{sec:counting}. Take the row and graph tolerances
in~\eqref{eq:relforecast} below $e^{-12h}$ at block length $h$, and take
$cd\le e^{-6h}$ at late visits. Let $R$ be the radical of the form on one
reference source plane $D_0$ in the message. It has dimension $m=n+s$. For each
successful source $i$, its corresponding radical $R_i=\Eh_{n,i}+S$ is within
$O(cd)$ of~$R$. Indeed, the rank of the restricted form is two, with a uniformly
nondegenerate pair $x_i,y_i$, so the radical depends smoothly on this
constant-rank set on the compact patches. With $y'$ the fixed partner row, the
row estimate gives
\[
  \dist(y_i,\ y'+R)\ll e^{-12h}+cd .
\]
For a good block the adapted frame on $R_i$ gives
$\Jac(A_i|_{R_i})\ll e^{(-\Lambda_n+\eps)h}$ for the source block matrix $A_i$,
by the backward flag volume estimate, bounded lift slopes and the fixed action
on~$S$. This upper bound transfers to $R$: a graph of norm $O(cd)$ over $R_i$
changes the image map on $A_iR_i$ by at most $O(e^{2h}cd)$ relative to the
identity.

Use Lemma~\ref{lem:rowpacking} with $b=y'$, $\rb=1$ and this reference~$R$. The
radius bound follows from compactness, and the distance bound from
$cd\le e^{-6h}$. Consequently there are at most
$Ce^{(n+s-\Lambda_n+\eps)h}$ matrices, including when $R=0$. For each such
matrix apply Lemma~\ref{lem:transportplane} to $D$ with width~$cd$. The
prediction gives $w\in Q$, $\|w\|\ll cd$, up to relative operator error
$O(e^{-10h})$. Since $A_i$ fixes $Q$, the gap is $O(cde^{-h})$. In detail, the
graph error in units of the successor mesh is at most a constant times
\[
  e^{2h}\,e^{-10h}\,cd/(cde^{-h})=e^{-7h}.
\]
The change of radical above costs $O(e^{2h}cd)=O(e^{-4h})$ before taking its
fixed-dimensional determinant. For $R=0$ the determinant is one. There are
boundedly many successor cells for this matrix. Only the original coarse
patches and graph and row messages are counted. The list of alternatives and
the test length are used to bound failure mass after fixing $h$ and~$\tau$;
neither is included in a message. The necessary late starting time affects only
initialization and discarded visits. Integrating over the partner label and
using the usual gap and initialization rules of Section~\ref{ss:successor}
gives upper rate $n+s-\Lambda_n$, up to small losses.

\step{The mass bound.} At a long return the two row scalings on $D$ cancel, the
kernel is fixed, and the lifted $n$-plane has volume growth at least
$\exp((\Lambda_n-\eps)j)$ up to bounded factors, by the backward flag estimate
and the compact frame bounds. Use~\eqref{eq:sectionjac} with $\dim D=2+n+s$ to
get mass exponent at least $2+n+s+\Lambda_n$.

\step{Conclusion.} The gap is $2+2\Lambda_n$, including for $n=0$ with
$\Lambda_0=0$. Lemma~\ref{lem:averaged} gives a contradiction.
\end{proof}

\begin{remark}[Rank one]\label{rem:rankone}
When $n=0$ the comparison complement is $Q$ and $v_C=0$. Only the linear strip
estimate and packing in $S$ are needed, with rates $s$ and $s+2$ if $S\ne K$.
There is no absolute matching step.
\end{remark}
% ---------- sec12 ----------
\section{Closing the induction}\label{sec:closing}

We now assemble the proof of Theorem~\ref{thm:R}.

\subsection{The induction}\label{ss:induction}

Start with a positive restriction to ergodic labels whose projections differ
from~$\mu$. At $\ell=0$ there is flat volume along $\spn(y,S)$, by
Lemma~\ref{lem:genuine}. At each $0\le\ell<n$ the group of translations up to
scalar has one of the three types of Corollary~\ref{cor:trichotomy}.
Proposition~\ref{prop:discrete} excludes a discrete group on any positive set
of labels; the gap is $2$ initially and $2\Lambda_\ell$ thereafter. The mixed
line is excluded by Proposition~\ref{prop:mixed}. The only remaining
possibility is pure translation volume along the next lifted direction, so the
section hypothesis passes to $\ell+1$, by Lemmas~\ref{lem:length}
and~\ref{lem:newsections}. All restrictions here are by whole ergodic labels,
and the transported earlier volume is automatic, by the component
disintegration.

At $\ell=n$, Proposition~\ref{prop:relative} forces $S=K$. This also deals with
$n=0$, where no spectral step is needed. For $k=n,\dots,1$ the only
alternatives are a discrete group and the scalar line.
Proposition~\ref{prop:discrete} excludes the former, since $\Lambda_k>0$. Thus
the final plane of first rows is all of~$V$, and the conditional measure at
fixed $y$ is flat volume on $\{\Omega(x,y)=1\}$.

\subsection{A direct conclusion from one box}\label{ss:onebox}

We give the last implication without a classification of measures on
horizontal leaves. Write $\bar\rho$ for the projected exceptional probability
measure and $\bar\rho_j$ for its backward translates. By the section conclusion
and transport, on any regular product box their first-row conditional measures
are the normalized flat volumes on the entire local sections. Indeed, in a
lifted chart the whole connected slice at a fixed $y$ lies in one complete
component whenever it meets the conull set. The counting lift restricts there
to the given local measure. Integrating out the labels and summing sheets
preserves the same normalized conditional measure.

Choose such a small box over a regular open subset of the intrinsic branch, of
positive affine measure. Take a lift away from distinct branch intersections
and from any nontrivial action on the branch by a chart stabilizer, as in
Section~\ref{ss:setup}. Use product coordinates
\[
  Z(p,y)=\bigl(p/\Omega(p,y),\ y\bigr),\qquad
  p\in O\subset\{\Omega(p,y_0)=1\},\qquad y\in I,
\]
where $O$ and $I$ are small bounded open convex sets with compact closures
inside a larger chart, and the denominator stays positive. Write $dL_y(p)$ for
normalized section volume. Its density in $p$ is proportional to
$\Omega(p,y)^{-\dim V}$, by the radial Jacobian, hence is smooth, uniformly
continuous and positive up to the boundary. The affine measure has the same
conditional measures, since slicing the coned Lebesgue measure at area one
contributes a factor depending only on~$y$. Its transverse marginal has full
support on~$I$.

Let $f$ be continuous of compact support downstairs.

\begin{lemma}\label{lem:equicont}
The functions
\[
  F_t(y)=\int_Of\bigl(a_tZ(p,y)\bigr)\,dL_y(p),\qquad t\ge0,
\]
form an equicontinuous family on~$I$, and $F_t\to\mu(f)$ uniformly on each
compact subset of $I$ as $t\to\infty$.
\end{lemma}

\begin{proof}
\step{Equicontinuity.} Compare $y,y'$ at the same $p$. If one terminal point is
in $\supp f$, start at that endpoint. By the compact endpoint bound of
Lemma~\ref{lem:shear}, the change of the terminal second row in its chart is at
most $Ce^{-t}e^{t}\|y-y'\|$. The first row merely changes by a scalar
$1+O(\|y-y'\|)$ multiplying a bounded terminal row. These estimates hold on the
entire interpolating path with the initial flat matrix. Thus continuation in a
finite collection of enlarged terminal charts justifies the comparison
uniformly. If both test values vanish, no comparison is needed. Integrate, and
use the uniform continuity of the densities as well. For the terminal charts
use the finite cover above $\supp f$, which is compact by properness. This
remains valid if the support meets orbifold points.

\step{Mixing.} Mixing of $a_t$ for $\mu$ follows directly from $U$-ergodicity.
For any $g\in L^2(\mu)$, a weak limit of $g\circ a_{-t}$ as $t\to\infty$ is
$U$-invariant, since $a_{-t}u_sa_t\to1$ and the representation is strongly
continuous. Hence the limit is the constant~$\mu(g)$. Taking as $g$ the
indicator of each fixed subbox $O\times I'$ shows that $F_t$ converges to
$\mu(f)$ when integrated against the normalized affine transverse measure on
any open ball $I'\Subset I$.

\step{Uniform convergence.} Equicontinuity and full transverse support give
uniform convergence on each compact subset of~$I$. Otherwise a subsequence and
a fixed ball around a limiting point of discrepancy would contradict those
averages, using real test functions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:R}]
Choose a smaller transverse ball $I_0\Subset I$. By~\eqref{eq:backavg} there
are arbitrarily large integers $j$ with
$\bar\rho_j(O\times I_0)\ge c_0>0$. For each nonnegative $f$ as above,
\[
  \bar\rho(f)=\bar\rho_j(f\circ a_j)\ \ge\ c_0\inf_{y\in I_0}F_j(y)\
  \longrightarrow\ c_0\,\mu(f)
\]
along these integers, by Lemma~\ref{lem:equicont}. Thus $\bar\rho$ dominates
$c_0\mu$. Since both probability measures are $U$-invariant and $\mu$ is
$U$-ergodic, the ergodic component $\mu$ must occur in $\bar\rho$ with positive
mass. This contradicts the choice of the projected labels. Thus almost every
projected label is $\mu$, and integration gives $\nu=\mu$.
\end{proof}

Together with Section~\ref{ss:circles}, this completes the proofs of
Theorem~\ref{thm:circle} and Corollary~\ref{cor:arcs}.
% ---------- sec13 ----------
\section{Marked points and ordinary strata}\label{sec:vertices}

Theorem~\ref{thm:circle} concerns surfaces in ordinary strata, in which every
marked point is a zero. In this section we reduce surfaces with regular marked
points to that case, and we construct the measure $\mu_X$ that appears in
Theorem~\ref{thm:cylinders}.

Throughout, $X$ is a marked translation surface in the sense of
Section~\ref{ss:results}: it has area one and a nonempty finite set $\Sigma$ of
marked points containing all the zeros. We call the points of $\Sigma$
\emph{obstacles}. Let $\kappa$ be the list of the orders of the obstacles, a
regular marked point having order zero, and let $\cH_1(\kappa)$ be the
corresponding stratum of unit-area marked surfaces, with unordered obstacles.
Like an ordinary stratum, it is an orbifold with period coordinates in
$H^1(S,\Sigma;\C)$ and an action of~$\SL$. In this section we assume that
\[
  |\Sigma|\ge2 .
\]
This includes the marked unfolding $X_Q$ of a polygon, which has at least three
obstacles because the gluings only identify copies of the same vertex. A
surface with a single obstacle is either a surface of genus at least two marked
at its only zero, to which Theorem~\ref{thm:circle} applies directly, or a
torus with one marked point, which is treated in Section~\ref{ss:cylproof}.

\subsection{The cyclic cover}\label{ss:cover}

Take a cyclic cover $\widetilde X\to X$ of degree three, totally ramified at
each obstacle and unramified elsewhere. Such a cover exists: for the punctured
surface send the handle generators to zero in $\Z/3$, and the puncture loops to
$1,-1$ in pairs, with one triple $1,1,1$ if $|\Sigma|$ is odd. The relation
holds and the homomorphism is surjective. Complete the cover, pull back the
differential and divide lengths by~$\sqrt3$, so that $\widetilde X$ has area
one. A point above an obstacle of order $a$ is a zero of order $3a+2$, and
there are no other zeros. Thus all the marked points of $\widetilde X$ are
genuine zeros, and $\widetilde X$ belongs to an ordinary stratum. By the
Riemann--Hurwitz formula its genus is
\[
  3\,g(X)-2+|\Sigma|\ \ge\ 3 ,
\]
where $g(X)\ge1$ is the genus of~$X$. In particular Theorem~\ref{thm:circle}
applies to~$\widetilde X$. We write $\widetilde\cM$ for the orbit closure of
$\widetilde X$, regarded as the source of its proper immersion in the stratum
as in Section~\ref{ss:notation}, and $\widetilde\mu$ for the affine
probability measure on~$\widetilde\cM$.

\subsection{Remembering the quotient}\label{ss:quotient}

\begin{lemma}[The quotient]\label{lem:quotient}
The deck group of $\widetilde X\to X$ is the unique group of order three of
translation automorphisms of $\widetilde X$ fixing each zero. Every surface
$\widetilde Y\in\widetilde\cM$ has a unique such group. The quotient of
$\widetilde Y$ by this group, with lengths multiplied by $\sqrt3$ and with the
images of the zeros as unordered obstacles, is a marked surface
$q(\widetilde Y)\in\cH_1(\kappa)$, and the map
\[
  q\colon\widetilde\cM\longrightarrow\cH_1(\kappa),\qquad q(\widetilde X)=X,
\]
is continuous and $\SL$-equivariant.
\end{lemma}

\begin{proof}
\step{Uniqueness.} The deck group consists of translation automorphisms and
fixes each zero individually. On any surface there is at most one such subgroup
of order three. Indeed, the group of translation automorphisms fixing a
specified zero of order $a$ embeds, by its germ, into the cyclic group of
rotations of order $a+1$ in a local coordinate with form $w^a\,dw$. This germ
is faithful, by analytic continuation.

\step{Persistence.} In a convergent sequence in the upstairs stratum the
actions persist. To check this, choose local markings in a compact neighborhood
of a lift of the limit in Teichm\"uller space, with the zeros labelled. Proper
discontinuity leaves only finitely many stabilizing mapping classes, so take a
constant subsequence of the subgroups. Their fixed loci are closed and locally
linear in periods, and a nonidentity finite-order automorphism of a surface of
genus at least two cannot be isotopic to the identity. The topological action
persists on this fixed locus. One way to see the latter directly is to average
a horizontal distribution in the local smooth marked family over the finite
group and transport along a short path in the fixed locus. Since the action of
$\SL$ preserves translation automorphisms, the surfaces with such a group form
a closed invariant set containing $\widetilde X$, hence
containing~$\widetilde\cM$.

\step{The quotient.} No nontrivial translation automorphism fixes a regular
point. The quotient has the genus and the obstacle orders of $X$: a zero of
order $a$ upstairs has an image of cone order $(a+1)/3-1$. Its periods are
obtained by projecting invariant periods and rescaling. Thus the quotient with
its unordered obstacles is continuous on $\widetilde\cM$. Subsequence
independence follows from uniqueness of the subgroup, and equivariance is
clear.
\end{proof}

\subsection{The quotient map}\label{ss:factor}

\begin{lemma}[Properties of the quotient map]\label{lem:qmap}
The map $q$ of Lemma~\ref{lem:quotient} has the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item\label{q:linear} In period charts, $q$ is the restriction of a linear
isomorphism between the part of relative cohomology upstairs that is invariant
under the deck group and $H^1(S,\Sigma;\C)$. In particular $q$ is linear and
injective on each branch of the cone over~$\widetilde\cM$.
\item\label{q:proper} $q$ is proper and has finite fibres.
\item\label{q:image} $q(\widetilde\cM)$ is the orbit closure
$\overline{\SL\cdot X}$ of $X$ in $\cH_1(\kappa)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{q:linear} In the fixed locus the invariant part of relative cohomology is
identified with the downstairs cohomology relative to the entire obstacle set.
Indeed, triangulate downstairs with the branch values among the vertices, lift
the triangulation and use invariant cochains over the reals. The upstairs
tangent space lies in this fixed space, by the local uniqueness of the deck
subgroup. Include the constant factor $\sqrt3$ in the inverse of pullback to
recover unit area. Thus $q$ is linear in the coned period charts of the orbit
closure, and it is injective on each branch because it is the restriction of
an isomorphism.

\ref{q:proper} The surface underlying a point $\widetilde Y\in\widetilde\cM$
is, up to the scaling by~$\sqrt3$, a cyclic triple cover of
$Y=q(\widetilde Y)$, totally ramified over the obstacles and unramified
elsewhere. A marked surface has only finitely many such covers, since there
are finitely many homomorphisms from the fundamental group of the punctured
surface to $\Z/3$, and the immersion of $\widetilde\cM$ in its stratum is
proper, hence has finite fibres. So the fibres of $q$ are finite. For
properness, let $\widetilde Y_i\in\widetilde\cM$ with
$q(\widetilde Y_i)\to Y$ in $\cH_1(\kappa)$. Over a small marked chart at $Y$
there are only finitely many monodromies of the punctured surface into $\Z/3$,
and for each fixed monodromy the cover varies continuously, by lifting a local
triangulation. Passing to a subsequence with constant monodromy, the surfaces
underlying the $\widetilde Y_i$ converge in the upstairs stratum. Since the
immersion is proper, a further subsequence converges in~$\widetilde\cM$.

\ref{q:image} By continuity and equivariance,
$q(\widetilde\cM)\subset\overline{q(\SL\cdot\widetilde X)}=
\overline{\SL\cdot X}$. Conversely, $q(\widetilde\cM)$ is closed because $q$ is
proper, and it contains the orbit of~$X$.
\end{proof}

\subsection{The measure of a marked surface}\label{ss:muX}

\begin{definition}\label{def:muX}
For a marked surface $X$ with at least two obstacles we put
\[
  \mu_X=q_*\widetilde\mu ,
\]
a Borel probability measure on $\cH_1(\kappa)$.
\end{definition}

\begin{proposition}[The measure $\mu_X$]\label{prop:muX}
Let $X$ be a marked surface with at least two obstacles.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item\label{mu:affine} The measure $\mu_X$ is $\SL$-invariant and ergodic, and
its support is the orbit closure of $X$ in $\cH_1(\kappa)$. It is affine in the
following sense: every point of the support has a neighborhood on which the
cone over $\mu_X$ is, in period coordinates, a finite sum of multiples of
Lebesgue measures on linear subspaces.
\item\label{mu:circle} For every bounded continuous function $\varphi$ on
$\cH_1(\kappa)$,
\begin{equation}\label{eq:markedcircle}
  \lim_{t\to\infty}\frac1{2\pi}\int_0^{2\pi}\varphi(a_tr_\theta X)\,d\theta
  =\int\varphi\,d\mu_X .
\end{equation}
In particular $\mu_X$ does not depend on the choice of the cover~$\widetilde X$.
\item\label{mu:ordinary} If every obstacle of $X$ is a zero and $X$ has genus
at least two, then $\mu_X$ is the image in the stratum of the affine measure
on the orbit closure of~$X$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{mu:affine} Invariance and ergodicity pass to the image under the
equivariant map~$q$. Since $\widetilde\mu$ has full support on $\widetilde\cM$,
an open set $O$ has positive measure for $\mu_X$ exactly when $q^{-1}(O)$ is
nonempty. So the support is the closure of $q(\widetilde\cM)$, which is the
orbit closure of $X$ by Lemma~\ref{lem:qmap}\ref{q:image}. Let $Y$ be a point of the support. By
Lemma~\ref{lem:qmap}\ref{q:proper} its fibre is finite, and a sufficiently small
neighborhood of $Y$ has preimage contained in a union of small charts around
the points of the fibre. On each of these charts the cone over $\widetilde\mu$
is a finite sum of Lebesgue measures on the linear branches of the orbit
closure, and $q$ is linear and injective on each branch by
Lemma~\ref{lem:qmap}\ref{q:linear}. The image of Lebesgue measure under an
injective linear map is a multiple of Lebesgue measure on the image subspace.

\ref{mu:circle} The function $\varphi\circ q$ is bounded and continuous on
$\widetilde\cM$, and $a_tr_\theta X=q(a_tr_\theta\widetilde X)$ by equivariance.
Theorem~\ref{thm:circle}, applied to $\widetilde X$, gives
\[
  \frac1{2\pi}\int_0^{2\pi}\varphi(a_tr_\theta X)\,d\theta=
  \frac1{2\pi}\int_0^{2\pi}(\varphi\circ q)(a_tr_\theta\widetilde X)\,d\theta
  \longrightarrow\int\varphi\circ q\,d\widetilde\mu=\int\varphi\,d\mu_X .
\]
The left side does not involve the cover.

\ref{mu:ordinary} In this case Theorem~\ref{thm:circle} also applies to $X$
itself, and identifies the limit in~\eqref{eq:markedcircle} with the integral
of $\varphi$ against the affine measure on the orbit closure of~$X$.
\end{proof}

\begin{remark}\label{rem:upstairs}
We do not claim that $q$ is injective, and the images of distinct branches of
$\widetilde\cM$ may meet. For this reason the counting argument of
Section~\ref{sec:billiards} is carried out upstairs, on the intrinsic orbit
closure of~$\widetilde X$, for functions of the form
$\widetilde Y\mapsto F(q(\widetilde Y))$.
\end{remark}
% ---------- sec14 ----------
\section{From circle limits to cylinders and billiards}\label{sec:billiards}

In this section we deduce Theorem~\ref{thm:cylinders} from
Theorem~\ref{thm:circle}, and Theorem~\ref{thm:billiards} from
Theorem~\ref{thm:cylinders}. Regular marked points are allowed throughout.

\subsection{Cylinders on marked surfaces}\label{ss:cylinders}

Let $X$ be a marked surface with obstacle set~$\Sigma$. We use the counting
convention of Section~\ref{ss:results}: a \emph{cylinder} is a maximal open
band of parallel regular closed geodesics missing~$\Sigma$, it is counted once,
without orientation, by its primitive circumference, and $N_X(L)$ is the number
of cylinders of circumference at most~$L$. For a cylinder $\mathcal C$ let
$v_{\mathcal C}$ be either primitive core vector, and put
\[
  \xi_X=\frac12\sum_{\mathcal C}\bigl(\delta_{v_{\mathcal C}}+
  \delta_{-v_{\mathcal C}}\bigr).
\]
Different cylinders with the same vector are counted separately, so that
\begin{equation}\label{eq:xiN}
  \xi_X\bigl(\overline B(0,L)\bigr)=N_X(L)\qquad(L>0),
\end{equation}
where $\overline B(0,L)$ is the closed disk of radius~$L$.

\begin{proposition}[Counting from circle limits]\label{prop:counting}
Let $X$ be a marked surface, in one of the following two situations.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{sit:a} Every obstacle of $X$ is a zero and $X$ has genus at least
two. Put $Z=X$, let $\mathcal Z$ be the intrinsic orbit closure of $X$ with its
affine probability measure~$m$, and let $\varpi$ be the immersion of
$\mathcal Z$ in the stratum.
\item\label{sit:b} $X$ has at least two obstacles. Let $Z=\widetilde X$ be a
cover as in Section~\ref{ss:cover}, let $\mathcal Z$ be the intrinsic orbit
closure of $\widetilde X$ with its affine probability measure
$m=\widetilde\mu$, and let $\varpi=q$ be the quotient map of
Lemma~\ref{lem:quotient}.
\end{enumerate}
Suppose that the conclusion of Theorem~\ref{thm:circle} holds for~$Z$: the
distributions of $a_tkZ$, for uniform rotations $k$, converge to~$m$. Then the
measure $\mu=\varpi_*m$ satisfies
\[
  \int\xi_Y\,d\mu(Y)=c\,dv\quad\text{for a constant }0<c<\infty,
  \qquad\text{and}\qquad N_X(L)\sim\pi c\,L^2,
\]
where $dv$ denotes ordinary plane area.
\end{proposition}

In both situations $\mu$ is the measure $\mu_X$ of Section~\ref{ss:results}; in
situation~\ref{sit:b} this is Definition~\ref{def:muX}. By~\eqref{eq:xiN}, the
first assertion says that $\int N_Y(L)\,d\mu_X(Y)=\pi cL^2$ for all $L>0$.
Thus $c=\ccyl(\mu_X)$, and the first assertion is the Siegel--Veech
formula~\eqref{eq:SVcyl}.

\begin{proof}
\step{Local finiteness.} The boundary circles in the metric completion of a
cylinder map to chains of saddle connections relative to~$\Sigma$. Indeed, they
continue straight until an obstacle, and a boundary circle without an obstacle
would allow further continuation. (The case of a whole torus without obstacles
is excluded.) A cylinder of circumference at most $B$ can therefore be charged
to a saddle connection of length at most $B$ and one of its two sides. There is
at most one cylinder on each side in that direction. This gives local
finiteness, and a positive lower bound on circumference in a small marked
chart, using discreteness of saddle connections and the local bilipschitz
identifications obtained by deforming a saddle triangulation. For the uniform
lower bound, a sufficiently short arc between obstacles in such a chart would
have to be a loop in a small cone neighborhood of one obstacle, where no
straight saddle loop exists.

\step{Continuity.} For any bounded polygonal window $W$, the function
$z\mapsto\xi_{\varpi(z)}(W)$ on $\mathcal Z$ is continuous at $m$-almost every
point. In the rest of this step $Y$ denotes a surface of the form
$\varpi(z)$, and convergence of surfaces means convergence of the
corresponding points of~$\mathcal Z$, on one local branch. First exclude
vectors on~$\partial W$. This costs
zero measure, by rotation invariance, countability and the fact that a circle
of positive radius meets finitely many line segments in a null set of angles.
We now describe the other exceptional set.

Suppose that cylinders of bounded circumference on surfaces converging in a
chart have heights tending to zero. Take the core class $\gamma$ and a
transverse arc $\beta$ between obstacles on the two boundary circles, choosing
longitudinal displacement at most half the circumference in absolute value.
Both lengths are bounded, since height is at most the reciprocal of
circumference. There are only finitely many possibilities for the two integral
relative homology classes under the local identifications. Indeed, one can
integrate against a basis of smooth relative closed forms chosen to vanish near
the obstacles, by subtracting local primitives normalized to zero there. These
have uniformly bounded norms after transport by the bilipschitz
identifications. On a subsequence the classes are fixed. The absolute value of
\[
  \det\bigl(\hol_Y(\gamma),\ \hol_Y(\beta)\bigr)
\]
is the cylinder area along this subsequence. The determinant vanishes at the
limit but is nonzero at the approximating points on the same local branch. Its
zero set is thus null for the affine volume, by homogeneity on the cone and
polynomiality in periods. In situation~\ref{sit:b} the argument applies to the
pullback of the polynomial by~$q$, which is linear on each branch. Countably
many charts and pairs of classes suffice.

Here are details verifying that the remaining configurations converge with
multiplicity. For a regular simple closed geodesic, a compact inner annulus
with some extra width on both sides persists under small changes of periods.
In the annular cover, continue a compact fundamental strip with an overlap at
its ends in a finite chain of flat charts. The gluing at the ends is by the new
core period. Straight segments from nearby points to their translates by this
period still lie in the continued strip with its extra margin. They give the
required embedded annulus, since the original compact subannulus is embedded
and the continued charts are locally injective and converge on the overlaps. In
particular, existence of a cylinder in a given unoriented simple free homotopy
class in the punctured surface is an open condition. Two different maximal
cylinders cannot represent that same class. Their core periods would agree up
to sign, so their disjoint parallel core curves would bound an annulus avoiding
the punctures, by the annulus criterion for homotopic simple curves on a
surface. Its flat metric with geodesic boundary makes it a Euclidean cylinder,
as seen by doubling to a flat torus. Thus distinct limiting cylinders persist
distinctly. This also shows measurability of the count, by enumerating classes
locally.

Conversely, take central trajectories of any sequence of bounded-circumference
cylinders. After the exclusions above their heights are bounded below, so the
trajectories stay a uniform distance from every obstacle. By compactness and
local flat convergence, a subsequence tends to a regular closed geodesic of
positive length, possibly traversed repeatedly. Its image is a simple periodic
orbit. The approximating trajectories eventually lie inside a persisting inner
annulus about this orbit. Every closed geodesic there is parallel to the core,
and its primitive length is the length of the new core period. This rules out a
multiple traversal in the limit. Two different approximating cylinders cannot
tend to the same maximal cylinder, since both limiting central orbits would lie
in a common compact inner annulus with room to spare. These facts prove the
claimed continuity, taking $B$ strictly larger than the radii in the window.

\step{Integrability.} We bound the cylinders of $a_tkX$ through the saddle
connections of the ordinary surface $a_tkZ$. In situation~\ref{sit:a} the two
surfaces coincide. In situation~\ref{sit:b}, $a_tkZ$ is the cyclic triple cover
of $a_tkX$ obtained by transporting the chosen cover, so no global choice of
cover on moduli space is needed; each marked saddle connection of $a_tkX$ lifts
to a genuine saddle connection of length divided by $\sqrt3$, and its
projection recovers the original segment.

On the ordinary surface $a_tkZ$ let $\ell$ be its shortest saddle connection
length. Theorems~2.2 and~2.3 of~\cite{NRW20} give a bound $O_B(\ell^{-5/4})$
for the bounded-length saddle connection count, and a uniform bound on the
circular means of $\ell^{-3/2}$ for this fixed starting surface. If one counts
holonomies without multiplicity, the number of segments with one vector is
bounded by the number of outgoing prongs in its direction. Charging to boundary
sides as above gives
\[
  \sup_{t\ge0}\int\xi_{a_tkX}(W)^{6/5}\,dk<\infty
\]
for the Haar probability measure $dk$. By bounded truncation and the
almost-everywhere continuity just proved, the limit has the same moment bound,
and the first moments converge:
\[
  \int\xi_{a_tkX}(W)\,dk\longrightarrow\int\xi_{\varpi(z)}(W)\,dm(z)=
  \int\xi_Y(W)\,d\mu(Y).
\]
Applying this to arbitrarily large squares gives local finiteness of the mean
measure $\int\xi_Y\,d\mu(Y)$. Equivariance and invariance of $\mu$ make that
measure invariant under~$\SL$. It has no atom at zero, so uniqueness of the
invariant measure on the punctured plane shows that it is a multiple
$c\,dv$ of plane area. Positivity follows from the existence of a
periodic cylinder on every compact translation
surface~\cite[Theorem~1.3]{Vo03}, since finitely many further marks leave a
subband. For a torus one can simply use any primitive lattice direction.

\step{Exact squeeze.} Use the window
$W=\{0<v_2\le1,\ |v_1|\le v_2\}$, of area one. Its circular mean $I(L)$ at time
$\log L$ tends to~$c$. A vector of length $s$ at angle $\theta$ from the
upward vertical, after rotation, contributes exactly when
$|\theta|\le\alpha_L=\arctan(L^{-2})$ and $s\cos\theta\le L$. The two
orientations each have weight $1/2$. Consequently
\[
  \frac{\alpha_L}{\pi}\,N_X(L)\ \le\ I(L)\ \le\
  \frac{\alpha_L}{\pi}\,N_X\bigl(L/\cos\alpha_L\bigr).
\]
Use the left inequality at $L$ and the right one at $(1-\eps)L$, for fixed
$0<\eps<1$. Since $L^2\alpha_L\to1$, the upper limit of $N_X(L)/L^2$ is at most
$\pi c$ and the lower limit is at least $(1-\eps)^2\pi c$. Let $\eps$
tend to zero.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:cylinders}}\label{ss:cylproof}

The only marked surfaces to which Proposition~\ref{prop:counting} does not
apply are the tori with one marked point. For these the count is classical.
The space of such tori is the space $\SL/\mathrm{SL}_2(\Z)$ of lattices of
covolume one in the plane, the orbit of each of them is the whole space, and
$\mu_X$ is the $\SL$-invariant probability measure on it.

\begin{lemma}[Tori with one marked point]\label{lem:torus}
Let $\Lambda\subset\R^2$ be a lattice of covolume one and let $X=\R^2/\Lambda$,
marked at the origin. Then, for $L\ge1$,
\[
  N_X(L)=\tfrac12\,\#\bigl\{v\in\Lambda\ \text{primitive}:\ |v|\le L\bigr\}
  =\frac{\pi}{2\zeta(2)}\,L^2+O_\Lambda\bigl(L\log(2L)\bigr).
\]
Moreover \eqref{eq:SVcyl} holds for $\mu_X$, with
$\ccyl(\mu_X)=1/(2\zeta(2))=3/\pi^2$.
\end{lemma}

\begin{proof}
In the direction of a primitive vector $v\in\Lambda$, the closed geodesics
parallel to $v$ foliate the torus. Removing the leaf through the marked point
leaves a single cylinder, of circumference~$|v|$, and every cylinder arises in
this way from exactly one pair $\pm v$. This gives the first equality. The
number of points of $\Lambda$ in the disk of radius $L$ is
$\pi L^2+O_\Lambda(L+1)$, and M\"obius inversion gives the second.

For the mean we need a bound that is uniform over the lattices. Let $Y$ be the
marked torus of a lattice $\Lambda'$ of covolume one, let $u$ be a shortest
nonzero vector of $\Lambda'$, and let $L\ge1$. If all the vectors of $\Lambda'$
of length at most $L$ are multiples of $u$, at most two of them are primitive.
Otherwise there is a vector $w\in\Lambda'$ of length at most $L$ independent
of~$u$, and $1\le|\det(u,w)|\le|u|L$ gives $1/L\le|u|\le L$. The lattice lines
parallel to $u$ are spaced $1/|u|$ apart, so the disk of radius $L$ meets at
most $1+2L|u|$ of them, each in at most $1+2L/|u|$ lattice points. Hence
\[
  N_Y(L)\le(1+2L|u|)(1+2L/|u|)\le9L^2
\]
in the second case, and $N_Y(L)\le1$ in the first. Consequently the mean
measure $\int\xi_Y\,d\mu_X(Y)$ is locally finite. It is invariant under $\SL$, by equivariance of $\xi$ and invariance of $\mu_X$, and
it has no atom at the origin, so it is a multiple $c\,dv$ of plane area.
By~\eqref{eq:xiN} this means that $\int N_Y(L)\,d\mu_X(Y)=\pi cL^2$ for all
$L>0$, so that $c=\ccyl(\mu_X)$ and~\eqref{eq:SVcyl} holds. Divide by $L^2$
and let $L\to\infty$. By the first part of the lemma and dominated
convergence, $\pi c=\pi/(2\zeta(2))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cylinders}]
Let $X$ be a marked surface with obstacle set~$\Sigma$. If $|\Sigma|\ge2$, we
are in situation~\ref{sit:b} of Proposition~\ref{prop:counting}. The cover
$\widetilde X$ lies in an ordinary stratum and has genus at least three, so
Theorem~\ref{thm:circle} applies to it, and $\mu=q_*\widetilde\mu$ is $\mu_X$
by Definition~\ref{def:muX}. If $|\Sigma|=1$ and $X$ has genus at least two,
the obstacle is the only zero of~$X$. We are then in situation~\ref{sit:a}, and
Theorem~\ref{thm:circle} applies to $X$ itself. In both cases
Proposition~\ref{prop:counting} gives the assertions, with
$c=\ccyl(\mu_X)$. The remaining case is a torus with one marked point, which
is Lemma~\ref{lem:torus}.
\end{proof}

\subsection{Unfolding}\label{ss:unfolding}

\begin{proposition}[Unfolding identity]\label{prop:unfolding}
Let $Q$ be a rational polygon, $G_Q$ the finite group generated by the linear
reflections parallel to its sides, and $A=|G_Q|\,\area(Q)$. Let $X_Q$ be the
standard unfolding of~$Q$, normalized to area one, with every vertex image
marked. Then the number $N_Q(R)$ of maximal periodic billiard families of
primitive length at most $R$, modulo time shift and reversal, satisfies
\begin{equation}\label{eq:transfer}
  N_Q(R)=|G_Q|^{-1}\,N_{X_Q}\bigl(R/\sqrt A\bigr)+O_Q(1).
\end{equation}
\end{proposition}

\begin{proof}
\step{The completion.} First use the intrinsic path-metric completion of the
interior. Subdivide the finite boundary segments at their intersections. In a
sufficiently small punctured disk at a vertex, each incident interior sector
completes to its own corner. Points tending to the vertex in two distinct
sectors must leave this disk to pass from one sector to the other, so their
completion points are distinct. Similarly each bank of an interior slit is a
separate side. This convention makes no change for simple polygons and
preserves the vertex-avoiding flow in general. It prevents identifying
different links when two boundary components touch. Use the original vertex
obstacles, including prescribed straight corners and boundary junctions. No new
absorbing points are inserted in open reflecting sides.

\step{The unfolding.} Index copies of this completion by $g\in G_Q$, with
linear placement~$g$. For a side $e$ with linear reflection $r_e$, identify its
copies in $g$ and $gr_e$ by the translation matching corresponding points. This
gives a connected closed translation surface. At an angle $m\pi/n$ in lowest
terms, $2n$ sectors meet to give cone angle $2m\pi$. Even when $m=1$, reaching
that vertex terminates the billiard trajectory. All such points are therefore
obstacles. Left multiplication by $G_Q$ acts on the surface with the indicated
linear parts. Straight continuation through open edges projects exactly to
specular reflection.

\step{Families and cylinders.} Exclude the finitely many lines fixed as
unoriented lines by some reflection in~$G_Q$. In the remaining directions a
return to a billiard state based in the interior forces return to the same
copy, since the oriented velocity has trivial stabilizer. Thus primitive
lengths are preserved, before area normalization. A band of nonsingular
trajectories lifts locally by choosing a copy and continuing along its
successive open edges. The choice can be continued throughout a transverse
interval, with endpoints at trajectories through obstacles. Conversely a
cylinder gives just such a band. To see maximality and the identification of
bands, note that on interior states two lifts of the same trajectory differ by
the choice of initial copy and possibly reversal. This relation continues
across each transverse edge hit. Any extension of the projected band would thus
locally extend a lift, and a maximal band corresponds to one $G_Q$-orbit of
unoriented maximal cylinders.

The only possible nonidentity stabilizer of such a cylinder is~$-I$. On an
invariant annulus this would act in flat coordinates by
$(s,y)\mapsto(b-s,h-y)$, with $s$ modulo the circumference and $h$ the height.
It would fix points on the central circle. This is impossible away from
vertices, since interior points have trivial stabilizer and open edge points
have only a reflection as possible nontrivial stabilizer. Each orbit therefore
has size $|G_Q|$.

\step{Excluded directions.} The excluded directions contribute only boundedly
many families. A periodic state lifts to a closed trajectory after at most
$|G_Q|$ repetitions, by the finite action on the choices of copy. In a fixed
direction only finitely many cylinders occur, by the finitely many outgoing
obstacle prongs and choices of side. Projection of each such band gives at most
finitely many bands, even if the primitive length drops on a special leaf.
Indeed, any identification of its leaves comes from its finite stabilizer,
acting on the transverse interval by the identity or a reflection, with at most
the central leaf exceptional.

\step{Conclusion.} Outside the excluded directions, the periodic families of
$Q$ correspond to the $G_Q$-orbits of cylinders of the unfolding, each orbit
has $|G_Q|$ elements, and primitive lengths are preserved. Normalizing the
area divides lengths by~$\sqrt A$. With the bounded contribution of the
excluded directions, this proves~\eqref{eq:transfer}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:billiards}]
Apply Theorem~\ref{thm:cylinders} to $X_Q$ at $L=R/\sqrt A$
in~\eqref{eq:transfer}. Dividing by $R^2$ gives
\[
  \lim_{R\to\infty}\frac{N_Q(R)}{R^2}=\frac{\pi\,\ccyl(\mu_{X_Q})}{|G_Q|\,A}=
  \frac{\pi\,\ccyl(\mu_{X_Q})}{|G_Q|^2\,\area(Q)} ,
\]
which is positive and finite.
\end{proof}

\begin{example}[A rectangle]\label{ex:rectangle}
For sides $a,b$ the unfolding is the $2a\times2b$ torus, with its four points
of order dividing two as obstacles, and $|G_Q|=4$. Each primitive integer
direction has exactly two marked leaves (the transverse coordinate modulo one on these four
points has image $\{0,1/2\}$), hence two bands. In unit area the oriented
primitive vector density is $6/\pi^2$, by M\"obius inversion. The two bands and
the half weight per orientation cancel, giving $\ccyl(\mu_{X_Q})=6/\pi^2$,
twice the value for a torus with one marked point (Lemma~\ref{lem:torus}).
Theorem~\ref{thm:billiards} yields $N_Q(R)\sim\frac{3}{8\pi ab}R^2$, which is
also obtained by counting the positive coprime pairs $(m,n)$ with
$(2am)^2+(2bn)^2\le R^2$.
\end{example}
% ---------- sec15 ----------
\section{An L-shaped table with no power saving}\label{sec:Lshape}

The count in Section~\ref{sec:billiards} assigns the same weight to a thin
cylinder and to a wide one. For the table below this prevents a power saving.
The argument uses the folding convention of that section and a known weak
asymptotic. It does not require the individual circle limit. In
Section~\ref{ss:rates} we show, in the same way, that no rate of convergence
can be prescribed, for tables or for translation surfaces of any genus at
least two.

For $0<a,b<1$ let $Q(a,b)$ be the interior of
\[
  \bigl([0,1]\times[0,b]\bigr)\cup\bigl([0,a]\times[b,1]\bigr),
\]
rescaled by $1/\sqrt A$, where $A=b+a(1-b)$; see Figure~\ref{fig:L}. We restate
Theorem~\ref{thm:nopower}.

\begin{theorem}[Theorem~\ref{thm:nopower}]\label{thm:nopower2}
There are Liouville numbers $a,b$ with $a-3/8\in(0,2^{-44})$ and
$b-5/16\in(0,2^{-44})$ such that any limit of $N_{Q(a,b)}(R)/R^2$ equals
$5/(4\pi)$ and, for infinitely many positive integers $m$,
\begin{equation}\label{eq:excess}
  \frac{N_{Q(a,b)}(2^m)}{4^m}>\frac5{4\pi}+\frac1m .
\end{equation}
For this single polygon no constants $C$ and $\delta>0$ give
$N_{Q(a,b)}(R)=CR^2+O(R^{2-\delta})$.
\end{theorem}

Figure~\ref{fig:L} uses $3/8$ and $5/16$ at drawing precision. The exact
parameters are the limits specified in Section~\ref{ss:select}. The rational
pair itself gives a different billiard.

The construction has three parts. First we show how a perturbation of a
square-tiled surface creates new cylinders. We then find models where these
cylinders more than compensate for any deficit in the old count. Finally we
preserve a finite excess at each of a sequence of larger radii, by nesting the
permitted intervals of side lengths.

\subsection{The coefficient and the birth of thin cylinders}\label{ss:birth}

Unfold the area-one billiard in four copies, forget the five regular vertex
marks and divide lengths by two. The resulting area-one surface $X$ lies
in~$\cH(2)$, and its only marked point is its zero. Thus $N_X$ counts the
cylinders of $X$ before the five regular vertex images are restored. For each
pair of
distinct convex vertices $i,j$ let $D_{ij}$ count the generalized diagonals
joining them in the billiard, with no intermediate vertex.

\begin{lemma}\label{lem:diagonals}
Off the horizontal and vertical directions,
\begin{equation}\label{eq:diagonals}
  N_Q(R)=\tfrac12\,N_X(R/2)=\sum_{i<j}D_{ij}(R/2).
\end{equation}
The excluded directions have bounded counts.
\end{lemma}

\begin{proof}
The half-turn of the unfolding fixes the zero and the five regular vertices.
Its quotient is a sphere, by the Riemann--Hurwitz formula, so it acts by $-1$
on homology. It preserves each cylinder. Otherwise the core of a cylinder and
the image core are disjoint curves, homologous up to sign, and nonseparating by
their nonzero periods. Cutting a genus-two surface along such a pair gives an
annulus on one side. The Gauss--Bonnet formula excludes a zero in that annulus,
so the two cores lie in the same flat cylinder. On each cylinder the half-turn
sends $(s,t)$ to $(c-s,H-t)$, with $s$ modulo the circumference and $H$ the
height. Its two fixed points cut the middle circle into halves that fold to
the same diagonal. Restoring the marks splits the cylinder into two bands, and
the four sign changes act freely on the bands off the axes. This gives the
first equality. Conversely, lift a diagonal and continue through the second
endpoint by half-turn and reversal. This closes a regular geodesic. Its two
endpoints on the middle circle are consecutive fixed points, since the diagonal
has no interior vertex. The choice of lift changes the cylinder only by a sign
change, proving the second equality.
\end{proof}

For the Liouville parameters constructed below, the side ratios
in~\cite[Theorem~1.7(ii)]{AEZ16} lie outside the rational and quadratic
exceptions. More explicitly, for each of the ten pairs,
\[
  \lim_{T\to\infty}\frac1T\int_0^Te^{-2t}D_{ij}(e^t)\,dt=\frac1{2\pi} .
\]
Apply~\eqref{eq:diagonals} at $R=2e^t$. Any ordinary limit of $N_Q(R)/R^2$ must
equal its logarithmic average, hence $10/(8\pi)=5/(4\pi)$. The corresponding
target for $N_X(L)/L^2$ is $10/\pi$.

\subsubsection*{A perturbation at a fixed cutoff}
Consider a square-tiled model, possibly rescaled in the two coordinate
directions.

\begin{definition}[Augmented count]\label{def:augmented}
The \emph{augmented count} at cutoff $L$ is the number of nonaxial cylinders of
length strictly below $L$, plus the following contributions: in every direction
with a single cylinder, take its three saddle loops and count each unordered
pair of combined length below $L$ with weight $1/2$, again excluding the axes.
\end{definition}

This list is finite, since the holonomies belong to a lattice.

\begin{lemma}[Birth of cylinders]\label{lem:birth}
For each fixed $L$, L-shaped tables arbitrarily close to the square-tiled model
realize at least its augmented count in actual nonaxial cylinders of length
strictly below~$L$.
\end{lemma}

\begin{proof}
Rotate one one-cylinder direction to the right. Its loops occur once on each
rim, in opposite cyclic orders~\cite{HL06,LR06}. Order a selected pair $U,V$
consecutively on the lower rim. Thus one passes from $U$ to $V$ above the edges
and from $V$ to $U$ below. Continue the loops in a saddle triangulation under a
small deformation, rotating their sum to the right. If their vectors are
$(u,-d)$ and $(v,d)$ with $u,v,d>0$, the three successive junctions have
heights $0,-d,0$. Horizontal lines at heights between $-2d/3$ and $-d/3$ pass
above the middle junction and below the outer ones, closing by translation
through $(u+v,0)$.

To see that the lines use the intended sheets of the cone, take narrow tubes on
the open edges outside a small cone disk. At each junction lift the indicated
half-plane sector to the original $6\pi$ cone and extend it by a small angle at
each end. The two edge rays move continuously. Relative to the apex, the chords
above have arguments in $[0,\pi]$ and those below in $[-\pi,0]$, in the
respective developments. Hence the enlarged sectors still contain the chords
joining the prescribed tubes. The two outer sectors agree by the total
translation. Shrinking the detours gives the core class $[U]+[V]$. The three
loops belong to an integral basis, since cutting the cylinder on a transverse
arc between rim vertices gives a cell structure with one vertex, four edges and
one face of zero cellular boundary. Thus the pair classes are primitive,
distinct up to sign and different from the old core, which is the sum of all
three. Different directions already have nonparallel limiting periods.

Temporarily allow bottom width $w$, top width $p$, bottom height $h$ and added
height~$k$. Up to common scale the unfolding has horizontal core widths $p,w$
and vertical core heights $h,h+k$, as is seen by reflection in the two outside
axes~\cite[Section~5.4]{HL06}. These four classes give a basis over $\R$, since
the intersection matrix between the two systems is, up to signs and ordering,
$\begin{psmallmatrix}1&0\\1&1\end{psmallmatrix}$. For a nonaxial vector $z$,
taking $\det(z,\cdot)$ on period derivatives therefore realizes every real
linear functional on homology. If the original periods are $u_0z$ and $v_0z$,
the derivative of their determinant evaluates this functional on
$u_0[V]-v_0[U]\ne0$. Restoring the square bounding box and normalizing area
multiplies the determinant by a positive factor. Choose a velocity avoiding the
finitely many zero derivatives. Each pair has $d>0$ for one sign, so one common
sign realizes at least half of them. All old cylinders persist, by retaining a
compact inner strip and matching its ends along the deformed period. The
diagonal change restoring the bounding square tends to the identity, so strict
length inequalities survive.
\end{proof}

\subsection{Finding models with a positive excess}\label{ss:excess}

For a finite $\mathrm{SL}_2(\Z)$-orbit $\cO$ of $n$-square surfaces in
$\cH(2)$, let $S(Y)$ be the sum of $w^{-2}$ over the horizontal cylinder
circumferences $w$ on $Y$, measured in tile units. In the one-cylinder case let
$P(Y)$ be the sum of $(u+v)^{-2}$ over the three pairs of loop lengths, and
otherwise put $P(Y)=0$.

\begin{lemma}\label{lem:BO}
For any area-one representative of $\cO$, also after a fixed determinant-one
diagonal map, the augmented count is
\begin{equation}\label{eq:BO}
  \frac3\pi\,B(\cO)\,L^2+o(L^2),\qquad
  B(\cO)=\frac{n}{|\cO|}\sum_{Y\in\cO}\Bigl(S(Y)+\frac{P(Y)}2\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Send a primitive lattice direction to the horizontal by an integral unimodular
matrix. Each width or pair sum $r$ imposes the cutoff $\sqrt n\,L/r$ on the
primitive vector. The lattice orbit formula of Veech, as in~\cite[Lemma~2 and
its proof]{Le06}, gives unoriented density $3/\pi$ per squared radius, split
among cusps in proportion to cusp width. These widths count the horizontal
twist orbits by their sizes. The same formula for a conjugated stabilizer
handles the diagonal map. Omitting the axes costs $O(1)$, and squeezing gives
strict cutoffs.
\end{proof}

We seek arbitrarily large odd $n$ with $B(\cO)>10/3$ on some \emph{primitive}
orbit, meaning that the period lattice before normalization is~$\Z^2$.

\subsubsection*{Sums over all $n$-square surfaces}
First sum over all $n$-square surfaces up to translation equivalence. Write
$D_n$ for their number and $S_n,P_n$ for the two sums. Set
$\sigma_j(n)=\sum_{d\mid n}d^j$, $\tau=\sigma_0$ and
$T_n=\sum_{l+r=n}\sigma_{-1}(l)\sigma_{-1}(r)$, with positive indices.

\begin{lemma}\label{lem:sums}
\begin{equation}\label{eq:sums}
\begin{aligned}
  D_n&=\frac38\Bigl(\sigma_3(n)-(2n-1)\sigma_1(n)\Bigr),\\
  S_n&=\frac n2\,T_n-\frac56\,\sigma_1(n)+\frac12\,\tau(n)+\frac13\,\sigma_{-1}(n),\\
  P_n&=\sum_{w\mid n}w\sum_{j=2}^{w-1}\frac{j-1}{j^2} .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
By the diagrams in~\cite[Sections~2--3]{LR06}, each ordered positive triple of
sum $w\mid n$ has twist weight $w/3$, including equal parts. This gives
$w(w-1)(w-2)/6$ surfaces, with weight $1/w^2$ in~$S_n$. Summing over the three
pairs gives the formula for~$P_n$. Two cylinders have widths $u<v$ and heights
$r,s$ with $ur+vs=n$, and $uv$ twists. Their contribution to $D_n$ is half the
additive convolution of $\sigma_1$ with itself, minus
$\frac12\sum_{w\mid n}w^2(n/w-1)$. Use Ramanujan's identity
\[
  \sum_{l+r=n}\sigma_1(l)\sigma_1(r)=\frac5{12}\,\sigma_3(n)+
  \Bigl(\frac1{12}-\frac n2\Bigr)\sigma_1(n).
\]
For $S_n$ sum $v/u$ over ordered widths. This gives the convolution of
$\sigma_{-1}$ with $\sigma_1$, equal by symmetry to $nT_n/2$, from which the
equal widths contribute $\sum_{w\mid n}(n/w-1)$ to be subtracted.
\end{proof}

\subsubsection*{The cancellation}
Set
\[
  F_n=n\Bigl(S_n+\frac{P_n}2\Bigr)-\frac{10}3\,D_n .
\]
The inner sum for $P_n$ is $\log w+\gamma-\zeta(2)+O(1/w)$, with Euler's
constant~$\gamma$. Thus
\begin{equation}\label{eq:Fn}
  \frac{F_n}n=\frac n2\,T_n-\frac54\,\frac{\sigma_3(n)}n+\frac53\,\sigma_1(n)+
  \frac12\sum_{w\mid n}w\bigl(\log w+\gamma-\zeta(2)\bigr)+O(\tau(n)).
\end{equation}
For reduced $h/k$ put
\[
  z=\exp(2\pi ih/k-t),\quad t>0,\qquad A_k=\frac{\zeta(2)}{k^2},\qquad
  s(h,k)=\sum_{r=1}^{k-1}\Bigl(\frac rk-\frac12\Bigr)
  \Bigl(\Bigl\{\frac{hr}k\Bigr\}-\frac12\Bigr).
\]

\begin{lemma}\label{lem:ft}
As $t\downarrow0$,
\begin{equation}\label{eq:ft}
  f(t)=\sum_{n\ge1}\sigma_{-1}(n)z^n=\frac{A_k}t+\frac12\log\frac{kt}{2\pi}+
  \pi i\,s(h,k)+O_k(t^{1/2}),
\end{equation}
and
\begin{equation}\label{eq:Flimit}
  \lim_{t\downarrow0}t^2\sum_n\frac{F_n}n\,z^n=A_k\bigl(K+\pi i\,s(h,k)\bigr),
  \qquad
  K=\frac53-\frac{\log(2\pi)}2+\frac{\zeta'(2)}{2\zeta(2)}-\frac{\zeta(2)}2 .
\end{equation}
\end{lemma}

\begin{proof}
The Mellin factor before $\Gamma(s)t^{-s}$ in $f$ is
\[
  k^{-s}\sum_{r=1}^k\zeta(s,r/k)\,\Li_{s+1}\bigl(\exp(2\pi ihr/k)\bigr),
\]
by summing $z^{rl}/l$ over positive $r,l$ and grouping $r$ modulo~$k$. The pole
at one gives $A_k/t$. At zero the term $r=k$ gives the displayed logarithm, by
$\zeta(0)=-1/2$ and $\zeta'(0)=-\frac12\log(2\pi)$. For the rest use
$\zeta(0,x)=1/2-x$ and $\Li_1(e^{2\pi ix})=-\log(1-e^{2\pi ix})$. The real
parts cancel in pairs, and $\arg(1-e^{2\pi ix})=\pi(x-1/2)$ for $0<x<1$.
Shifting to $\Re s=-1/2$ gives the stated error, and $O_k(t^{-1/2})$ after
differentiation. All shifts use exponential decay of the Gamma function and
polynomial growth on vertical strips, since the polylogarithms at roots of
unity are finite combinations of Hurwitz zeta functions. This
proves~\eqref{eq:ft}.

We have $\sum(n/2)T_nz^n=-f'f$ and $\sum\sigma_1(n)z^n=-f'$. For
$\sum(\sigma_3(n)/n)z^n$ the Mellin factor is
$\sum_{d\ge1}d^{-s-1}\Li_{s-2}(e^{2\pi ihd/k})$. Shifting to $\Re s=3/2$ crosses
just the pole at three, from $k\mid d$, giving
$2\zeta(4)/(k^4t^3)+O_k(t^{-3/2})$. Likewise $\sum_{d,w\ge1}w^{\mathsf u}z^{dw}$
has leading term
$\Gamma(1+\mathsf u)\,\zeta(1+\mathsf u)\,(kt)^{-1-\mathsf u}$ from $k\mid d$,
with the same error uniformly on a small complex disk about $\mathsf u=1$.
Differentiate there at $\mathsf u=1$, using $\Gamma'(2)=1-\gamma$. The cubic
terms cancel, by $\zeta(2)^2=5\zeta(4)/2$. The $t^{-2}\log t$ term in $-f'f$
cancels the one from the new cylinders. Since
$\sum\tau(n)e^{-nt}\ll t^{-1}\log(2/t)$ as $t\downarrow0$,
\eqref{eq:Fn} and~\eqref{eq:ft} give~\eqref{eq:Flimit}.
\end{proof}

\subsubsection*{A positive progression}
Filter $n\equiv1\pmod{120}$ by roots of unity. The real weight is
$\prod_{p\mid120}(1-p^{-2})=16/25$. Pairing conjugates with the filter phase
$e^{-2\pi ih/k}$ gives
\begin{equation}\label{eq:progression}
  \lim_{t\downarrow0}\frac{120\,t^2}{\zeta(2)}\sum_{n\equiv1\ (120)}
  \frac{F_n}n\,e^{-nt}=\frac{16}{25}\,K+\sum_{k\mid120}B_k,\qquad
  B_k=\frac\pi{k^2}\ \sideset{}{^*}\sum_{h\bmod k}s(h,k)\sin(2\pi h/k),
\end{equation}
where the star denotes reduced residues.

\begin{lemma}\label{lem:positive}
The right side of~\eqref{eq:progression} exceeds $0.038$.
\end{lemma}

\begin{proof}
We have $K>-2/5$, by $1.64<\zeta(2)<1.65$, $\log(2\pi)<1.85$ and
$-\zeta'(2)<1$; for the last bound keep the terms at two and three, then
integrate $(\log x)/x^2$ from three. The integer lower bounds in
Table~\ref{tab:Bk} sum to $294$. Thus the right side
of~\eqref{eq:progression} exceeds $0.294-0.256=0.038$.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l*{16}{c}@{}}
\toprule
$k$ & 1&2&3&4&5&6&8&10&12&15&20&24&30&40&60&120\\
\midrule
$10^3B_k\ge$ & 0&0&33&48&47&41&34&22&16&22&15&9&4&2&0&1\\
\bottomrule
\end{tabular}
\caption{Lower bounds for the constants $B_k$ in \eqref{eq:progression}.}
\label{tab:Bk}
\end{table}

For a rational check of the table, pair $h$ with $k-h$. For $0<h<k/2$ put
\[
  p=3.14,\qquad x=p\min(2h/k,\ 1-2h/k),\qquad s=s(h,k).
\]
Each pair contributes at least
\[
  2k^{-2}\Bigl\{sp\Bigl(x-\frac{x^3}6+\frac{x^5}{120}-\frac{x^7}{5040}\Bigr)-
  \frac{|s|}{100}\Bigr\}
\]
to~$B_k$. Summing these rationals and rounding down after multiplication by
$10^3$ gives the table. Indeed, $0<\pi-p<0.002$, the derivative of
$r\sin(rx/p)$ in $r$ has modulus below three on $[p,\pi]$, and
$px^9/9!<0.001$.
\end{proof}

\subsubsection*{Primitive orbits}
Write $F_d^*$ for the excess on primitive surfaces alone. Then
\[
  F_n=\sum_{ld=n}\sigma_1(l)\,F_d^* .
\]
In fact, the period lattice of index $l$ has a Hermite basis matrix
$\begin{psmallmatrix}u&v\\0&w\end{psmallmatrix}$ with $uw=l$ and $0\le v<u$.
Applying its inverse gives a primitive surface~\cite{LR06}. The $\sigma_1(l)$
choices multiply horizontal lengths by $u$ in the forward direction, giving
total weight $\sum_{u\mid l}u\cdot l/u^2=\sigma_1(l)$ for the weighted terms as
well.

\begin{proposition}\label{prop:favorable}
For arbitrarily large odd degrees $n$, some primitive orbit $\cO$ of $n$-square
surfaces in $\cH(2)$ has $B(\cO)>10/3$.
\end{proposition}

\begin{proof}
If only finitely many odd $d$ had $F_d^*>0$, the bound
$\sigma_1(l)/l\le1+\log l$ would give $F_n/n\le C\log(2n)$ on the progression
$n\equiv1\pmod{120}$. The scaled sum in~\eqref{eq:progression} would then have
upper limit at most zero, contradicting Lemma~\ref{lem:positive}.
\end{proof}

\subsection{Selecting one table}\label{ss:select}

For odd $n\ge5$ there are two primitive orbits, distinguished by one or three
integral Weierstrass points including the zero (McMullen's theorem;
see~\cite[Section~2]{LR06}).

\begin{lemma}\label{lem:realize}
For either type and all sufficiently large odd $n$, an area-one representative,
after diagonal scaling, comes from an L-shaped table in any prescribed open
parameter box.
\end{lemma}

\begin{proof}
Prescribe intervals for $p/w=a$ and $k/h=(1-b)/b$, in the notation of the proof
of Lemma~\ref{lem:birth}. Fix coprime $h,k$ with $h$ odd, and $k$ odd for the
first type or even for the second, taking $h$ a sufficiently large prime.
Solutions to $hw+kp=n$ with $p/w$ in the interval run over $\gg n$ consecutive
steps $(k,-h)$ in $(w,p)$. For the first type the widths have opposite parity.
For the second, $w$ is odd and we retain one parity of the parameter to make
$p$ odd. For every prime dividing $n$, exactly one residue class of the
remaining parameter makes both widths vanish modulo that prime, since the step
spans the solution line and $n$ is odd. Inclusion--exclusion leaves at least
$c\varphi(n)-O(2^{\omega(n)})>0$ choices for large~$n$. Thus the widths can be
coprime, so the four core periods generate~$\Z^2$. For the integer translation
surface the five regular Weierstrass points have offsets from the zero equal,
modulo $\Z^2$, to half the vectors
\[
  (-p,-h),\quad(w-p,-h),\quad(w-p,0),\quad(0,k),\quad(-p,k),
\]
by folding the half-size billiard. None is integral in the first case, and
exactly two are in the second.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nopower}]
\step{A favorable model.} By Proposition~\ref{prop:favorable} and
Lemma~\ref{lem:realize}, fix a favorable model in the box. By~\eqref{eq:BO} its
augmented count exceeds $(10/\pi+\eta)L^2$ for some $\eta>0$ and all large~$L$.
At each $L=2^{m-1}$ separately, Lemma~\ref{lem:birth}
and~\eqref{eq:diagonals} therefore give more than
\[
  4^m\Bigl(\frac5{4\pi}+\frac\eta8\Bigr)
\]
nonaxial diagonals of length strictly below $2^{m-1}$. A finite list persists
on an open subbox, by transversality of the open-side hits. The gain $\eta$ is
fixed before choosing~$m$.

\step{The search.} Here is a rule specifying the two parameters. Start with
\[
  \cB_0=(3/8,5/16)+[0,2^{-44}]^2,\qquad d_0=4,\qquad m_0=0 .
\]
At stage $j\ge1$ scan $H=1,2,\dots$, and at each $H$ test integer tuples
$(d,p,q,m)$ in lexicographic order with
\[
  d_{j-1}<d\le H,\qquad0\le p,q<2^d,\qquad m_{j-1}<m\le H .
\]
Require
\[
  \cB=(p/2^d,\ q/2^d)+[0,2^{-(j+2)d}]^2\subset\operatorname{int}\cB_{j-1}.
\]
Count the nonaxial diagonals between distinct convex corners that are valid
throughout $\cB$, with length strictly below $2^{m-1}$ and at most $H$
reflections. Specify each by its endpoints in a fixed increasing order and its
word of open sides hit, allowing the empty word. A word determines the segment
uniquely, by unfolding. The test is finite, by real quantifier elimination:
check ordered interior hits, open flights inside their copies, and squared
length below $A4^m/4$ before rescaling. Accept when the count exceeds
$4^m(5/(4\pi)+1/m)$, which is decidable by rational enclosures of~$\pi$. Take
the first success as $\cB_j,d_j,m_j$ and restart the scan.

\step{Termination and conclusion.} The open subbox of the first step exists for
$m$ large enough that $1/m<\eta/8$, contains a candidate square for large~$d$,
and uses a finite list of words. Thus every search terminates. The unique point
$(a,b)$ in all the squares satisfies~\eqref{eq:excess}. Each coordinate is
strictly above its dyadic lower approximant, by less than $2^{-(j+2)d_j}$, so
both are Liouville numbers. The forced coefficient $5/(4\pi)$ of
Section~\ref{ss:birth} and $2^{-m\delta}=o(1/m)$ exclude every power saving. No
uniform positive gain as $j\to\infty$ was used, so these excesses are
compatible with a quadratic limit.
\end{proof}

\subsection{No prescribed rate}\label{ss:rates}

The order of the choices in Section~\ref{ss:select} allows the excess $1/m$ to
be replaced by any prescribed quantity tending to zero, and an average over
cyclic covers transfers the resulting obstruction to higher genus. We prove
Theorem~\ref{thm:rates} in the following more precise form.

\begin{theorem}[Theorem~\ref{thm:rates}]\label{thm:rates2}
Let $\rho\colon[1,\infty)\to(0,1]$ tend to zero at infinity. There is an
L-shaped table $Q=Q(a,b)$ such that, for every $c\in\R$,
\begin{equation}\label{eq:norate}
  \limsup_{R\to\infty}\frac{|N_Q(R)/R^2-c|}{\rho(R)}=\infty .
\end{equation}
For each $g\ge2$ the same holds, for every $c\in\R$, with $N_Q$ replaced by the
cylinder count $N_Y$ of an area-one translation surface $Y$ of genus~$g$ with
$g-1$ double zeros and no other marked points. All these surfaces can be
obtained from the unfolding of the single table $Q$ by forgetting the regular
marked points, taking an unbranched cover and rescaling.
\end{theorem}

\subsubsection*{Rates}
Let $\Phi$ be a real function on $(0,\infty)$ and $r$ a positive function. We
say that $\Phi$ \emph{converges at rate $r$} if there is $c\in\R$ such that
$\Phi(R)=c+O(r(R))$ as $R\to\infty$. For a table $Q$ put $\Phi_Q(R)=N_Q(R)/R^2$. For
a translation surface $Z$ marked only at its zeros, of any area, put
$\Phi_Z(R)=N_Z(R)/R^2$, where $N_Z$ counts the cylinders of $Z$ by their actual
circumference.

\begin{lemma}[A regular majorant]\label{lem:majorant}
Let $\rho\colon[1,\infty)\to(0,1]$ tend to zero at infinity, and put
\[
  r(R)=\sup_{t\ge1}\ \rho(t)\min(1,t/R)\qquad(R>0).
\]
Then
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item\label{maj:mono} $r$ is nonincreasing, $0<r\le1$, and $r\ge\rho$ on
$[1,\infty)$;
\item\label{maj:zero} $r(R)\to0$ as $R\to\infty$;
\item\label{maj:scale} $r(R/a)\le a\,r(R)$ for all $a\ge1$ and $R>0$;
\item\label{maj:lower} $r(R)\ge\rho(1)/R$ for $R\ge1$.
\end{enumerate}
In particular $r(\lambda R)\asymp_\lambda r(R)$ for each fixed $\lambda>0$, and
$R^{-1}=O(r(R))$.
\end{lemma}

\begin{proof}
The function $R\mapsto\min(1,t/R)$ is nonincreasing, and so is~$r$. Taking
$t=R$ gives $r(R)\ge\rho(R)$ for $R\ge1$, and taking $t=1$
gives~\ref{maj:lower} and the positivity of~$r$; also $r\le1$ because
$\rho\le1$. For~\ref{maj:zero}, the terms with $t\le\sqrt R$ are at most
$R^{-1/2}$, and those with $t\ge\sqrt R$ are at most
$\sup_{t\ge\sqrt R}\rho(t)$. For~\ref{maj:scale} use
$\min(1,at/R)\le a\min(1,t/R)$. Finally, for $\lambda\ge1$
we have $r(\lambda R)\le r(R)\le\lambda\,r(\lambda R)$ by~\ref{maj:mono}
and~\ref{maj:scale}, and the case $\lambda<1$ follows by exchanging the roles
of $R$ and~$\lambda R$.
\end{proof}

\begin{lemma}[Scaling]\label{lem:scaling}
For $\lambda>0$ let $\lambda Z$ denote the surface $Z$ with all lengths
multiplied by~$\lambda$. Then $\Phi_{\lambda Z}(R)=\lambda^{-2}\Phi_Z(R/\lambda)$.
Consequently, for $r$ as in Lemma~\ref{lem:majorant}, $\Phi_{\lambda Z}$
converges at rate $r$ if and only if $\Phi_Z$ does.
\end{lemma}

\begin{proof}
The cylinders of $\lambda Z$ are those of $Z$, with circumferences multiplied
by~$\lambda$, so $N_{\lambda Z}(R)=N_Z(R/\lambda)$. The second assertion
follows from $r(R/\lambda)\asymp_\lambda r(R)$.
\end{proof}

\begin{lemma}[Cyclic covers]\label{lem:cycliccover}
Let $Z$ be a translation surface of genus $h\ge2$ marked only at its zeros, and
let $p$ be a prime. For a nonzero class $\chi\in H^1(Z;\FF_p)$ let
$Z_\chi\to Z$ be the associated connected unbranched cyclic cover of
degree~$p$, with the pulled-back translation structure and marked at its
zeros. If $\chi$ is chosen uniformly among the nonzero classes, then
\begin{equation}\label{eq:cyclic-average}
  \EE_\chi \Phi_{Z_\chi}(R)=p\beta\,\Phi_Z(R)+\frac{1-\beta}{p^2}\,\Phi_Z(R/p),\qquad
  \beta=\frac{p^{2h-1}-1}{p^{2h}-1} .
\end{equation}
Consequently, for $r$ as in Lemma~\ref{lem:majorant}, if $\Phi_{Z_\chi}$ converges
at rate $r$ for every~$\chi$, then $\Phi_Z$ converges at rate~$r$.
\end{lemma}

\begin{proof}
\step{Lifting cylinders.} Let $\mathcal C$ be a cylinder of $Z$ with core
curve~$\gamma$. The curve $\gamma$ is simple and has nonzero period, hence is
nonseparating. A closed curve crossing it once shows that its class is nonzero
in $H_1(Z;\FF_p)$. The classes $\chi$ with $\chi(\gamma)=0$ therefore form a
hyperplane of $H^1(Z;\FF_p)\cong\FF_p^{2h}$, and the probability that
$\chi(\gamma)=0$ is~$\beta$, for every cylinder.

If $\chi(\gamma)=0$, the preimage of $\mathcal C$ in $Z_\chi$ consists of $p$
cylinders of the same circumference. Otherwise it is a single cylinder, of $p$
times the circumference. These bands are maximal, because the zeros on the
boundary of $\mathcal C$ lift to zeros. Every periodic leaf of $Z_\chi$
projects to a periodic leaf of $Z$, so the list is exhaustive. Hence
\[
  N_{Z_\chi}(R)=\sum_{\mathcal C}\Bigl(p\,1_{\{\chi(\gamma_{\mathcal C})=0\}}\,
  1_{\{|\gamma_{\mathcal C}|\le R\}}+1_{\{\chi(\gamma_{\mathcal C})\ne0\}}\,
  1_{\{p|\gamma_{\mathcal C}|\le R\}}\Bigr),
\]
where $|\gamma_{\mathcal C}|$ is the circumference of~$\mathcal C$. Averaging
over $\chi$ gives
$\EE_\chi N_{Z_\chi}(R)=p\beta\,N_Z(R)+(1-\beta)\,N_Z(R/p)$, which
is~\eqref{eq:cyclic-average} after division by~$R^2$.

\step{A contraction.} Suppose that $\Phi_{Z_\chi}=c_\chi+O(r)$ for every~$\chi$.
There are finitely many classes, so the left side
of~\eqref{eq:cyclic-average} is $\EE_\chi c_\chi+O(r(R))$. Put
\[
  c=\frac{\EE_\chi c_\chi}{p\beta+(1-\beta)/p^2},\qquad
  \Delta(R)=\frac{|\Phi_Z(R)-c|}{r(R)} .
\]
Subtracting the constant term in~\eqref{eq:cyclic-average} gives
\[
  p\beta\,\bigl(\Phi_Z(R)-c\bigr)+\frac{1-\beta}{p^2}\,\bigl(\Phi_Z(R/p)-c\bigr)=O(r(R)).
\]
Since $r(R/p)\le p\,r(R)$ by Lemma~\ref{lem:majorant}\ref{maj:scale}, there are
$K<\infty$ and $R_0\ge p$ such that
\[
  \Delta(R)\le K+\theta\,\Delta(R/p)\quad(R\ge R_0),\qquad
  \theta=\frac{1-\beta}{p^2\beta} .
\]
Now $\beta>1/(p+1)$, because
$(p+1)(p^{2h-1}-1)-(p^{2h}-1)=p^{2h-1}-p>0$ for $h\ge2$. Thus $1-\beta<p\beta$
and $\theta<1/p<1$. The function $\Delta$ is bounded on $[R_0/p,R_0]$, since
$N_Z$ is bounded there and $r$ is bounded below. Iterating the inequality down
to this interval gives
\[
  \Delta(R)\le\frac K{1-\theta}+\sup_{[R_0/p,\,R_0]}\Delta\qquad(R\ge R_0/p),
\]
that is, $\Phi_Z=c+O(r)$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:rates} and~\ref{thm:rates2}]
Let $r$ be the majorant of $\rho$ given by Lemma~\ref{lem:majorant}. Since
$\rho\le r$, if the upper limit in~\eqref{eq:norate} is finite for some $c$,
then the corresponding function $\Phi$ converges at rate~$r$. It therefore
suffices to produce a table and surfaces whose functions $\Phi$ do not converge
at rate~$r$.

\step{The table.} We repeat the nested construction in the proof of
Theorem~\ref{thm:nopower}, with one change. At stage $j\ge1$, the square
$\cB_{j-1}$ and the integers $d_{j-1},m_{j-1}$ being given, fix a favorable
model in the interior of $\cB_{j-1}$, with its gain $\eta>0$, as in that proof.
Then choose $m>m_{j-1}$ so large that
\[
  \frac1m+\sqrt{r(2^m)}<\frac\eta8 ,
\]
which is possible by Lemma~\ref{lem:majorant}\ref{maj:zero}, and that the
augmented count of the model at the cutoff $L=2^{m-1}$ exceeds
$(10/\pi+\eta)L^2$. As in the first step of that proof,
Lemma~\ref{lem:birth} and~\eqref{eq:diagonals} give an open subbox of
$\cB_{j-1}$ on which there are more than $4^m(5/(4\pi)+\eta/8)$ nonaxial
diagonals of length strictly below~$2^{m-1}$.
Choose $d>d_{j-1}$ and a dyadic square
\[
  \cB_j=(u/2^d,\ v/2^d)+[0,2^{-(j+2)d}]^2,\qquad u,v\in\Z,
\]
contained in this subbox and in the interior of $\cB_{j-1}$, and put $d_j=d$,
$m_j=m$. Only existence matters here, so no search rule is needed, and the
choices may depend on~$\rho$. Let $(a,b)$ be the common point of the squares
and $Q=Q(a,b)$. As in the proof of Theorem~\ref{thm:nopower}, $a$ and $b$ are
Liouville numbers. By~\eqref{eq:diagonals} and the choice of the
integers~$m_j$,
\begin{equation}\label{eq:rate-excess}
  \Phi_Q(2^{m_j})>\frac5{4\pi}+\frac1{m_j}+\sqrt{r(2^{m_j})}
  \qquad\text{for every }j\ge1 .
\end{equation}
Suppose that $\Phi_Q=c+O(r)$. Then $\Phi_Q(R)\to c$, and $c=5/(4\pi)$ by the weak
asymptotic of Section~\ref{ss:birth}. By~\eqref{eq:rate-excess} there is $K$
with $\sqrt{r(2^{m_j})}<K\,r(2^{m_j})$ for all large~$j$, that is,
$K\sqrt{r(2^{m_j})}>1$. This contradicts $r\to0$. Hence $\Phi_Q$ does not converge
at rate~$r$.

\step{Genus two.} Let $X$ be the unfolding of $Q$ with only its zero marked, as
in Section~\ref{ss:birth}. It has area one, genus two and one double zero. By
Lemma~\ref{lem:diagonals},
\[
  \Phi_Q(R)=\frac18\,\Phi_X(R/2)+O(R^{-2}).
\]
If $\Phi_X$ converged at rate $r$, then so would $\Phi_Q$, because $r(R/2)\le2r(R)$
and $R^{-2}=O(r(R))$ by Lemma~\ref{lem:majorant}. Hence $\Phi_X$ does not converge
at rate~$r$. This is the case $g=2$, with $Y=X$.

\step{Higher genus.} Let $g\ge3$ and write $g-1=p_1\cdots p_k$ as a product of
primes. Put $Z_0=X$. Applying Lemma~\ref{lem:cycliccover} successively with the
primes $p_1,\dots,p_k$, we obtain connected unbranched cyclic covers
$Z_i\to Z_{i-1}$ of degree $p_i$ such that no $\Phi_{Z_i}$ converges at rate~$r$.
By the Riemann--Hurwitz formula the genus $h_i$ of $Z_i$ satisfies
$h_i-1=p_i(h_{i-1}-1)$, so that $h_i\ge2$ at each step and $Z_k$ has
genus~$g$. Each double zero of $Z_{i-1}$ has $p_i$ preimages, all double zeros.
Thus $Z_k$ has $g-1$ double zeros and no other marked points. Let $Y$ be $Z_k$
rescaled to area one. By Lemma~\ref{lem:scaling}, $\Phi_Y$ does not converge at
rate~$r$.
\end{proof}

The table depends on~$\rho$. The assertion in higher genus concerns translation
surfaces and does not require the covers to be unfoldings of planar billiard
tables. Neither assertion uses Theorem~\ref{thm:circle}.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
% ---------- bib ----------

\end{document}